\documentclass[a4paper,11pt]{article}
\usepackage{graphicx}
\usepackage[top=24mm,bottom=25mm,left=25mm,right=25mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{amsmath,amsthm,mathtools,amssymb}
\usepackage{needspace}
\usepackage{booktabs,tabularx,array,fancyhdr,enumitem,xcolor,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{163446}
\definecolor{link}{HTML}{12596A}
\definecolor{hot}{HTML}{99451E}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,
 pdfsubject={Analytic number theory, preprint},pdfkeywords={multiplicative functions, Dirichlet characters, Gauss sums, stability, extremal counting},pdftitle={Approximate dilation symmetry of multiplicative functions and sharp approximation by Dirichlet characters}]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={\unichar{26446}\unichar{24800}\unichar{27665}}}

\makeatletter
\DeclareRobustCommand{\HanAccessible}[2]{\leavevmode\pdfliteral direct{/Span <</ActualText <FEFF#2>>> BDC}\rlap{\pdfliteral direct{3 Tr}x\pdfliteral direct{0 Tr}}\pdfliteral direct{EMC}\HanGlyph{#1}}
\newcommand{\HanText}[3]{\texorpdfstring{\HanAccessible{#1}{#3}}{\unichar{#2}}}
\DeclareRobustCommand{\HanGlyph}[1]{%
  \leavevmode
  \ifcsname hc@im@#1\endcsname\else
    \immediate\pdfximage page #1 {han.pdf}%
    \expandafter\xdef\csname hc@im@#1\endcsname{\the\pdflastximage}%
  \fi
  \ifcsname hc@stop@#1\endcsname\unskip\nobreak\fi
  \raisebox{-.13em}[.87em][.13em]{\resizebox{1em}{1em}{\pdfrefximage\csname hc@im@#1\endcsname}}%
  \ifcsname hc@start@#1\endcsname\nobreak\else\hskip0pt plus .08em\relax\fi}
\expandafter\def\csname hc@start@1\endcsname{}
\DeclareUnicodeCharacter{201C}{\HanText{1}{8220}{201C}}
\expandafter\def\csname hc@stop@2\endcsname{}
\DeclareUnicodeCharacter{201D}{\HanText{2}{8221}{201D}}
\expandafter\def\csname hc@stop@3\endcsname{}
\DeclareUnicodeCharacter{3001}{\HanText{3}{12289}{3001}}
\expandafter\def\csname hc@stop@4\endcsname{}
\DeclareUnicodeCharacter{3002}{\HanText{4}{12290}{3002}}
\DeclareUnicodeCharacter{4E00}{\HanText{5}{19968}{4E00}}
\DeclareUnicodeCharacter{4E09}{\HanText{6}{19977}{4E09}}
\DeclareUnicodeCharacter{4E0A}{\HanText{7}{19978}{4E0A}}
\DeclareUnicodeCharacter{4E0B}{\HanText{8}{19979}{4E0B}}
\DeclareUnicodeCharacter{4E0D}{\HanText{9}{19981}{4E0D}}
\DeclareUnicodeCharacter{4E0E}{\HanText{10}{19982}{4E0E}}
\DeclareUnicodeCharacter{4E14}{\HanText{11}{19988}{4E14}}
\DeclareUnicodeCharacter{4E24}{\HanText{12}{20004}{4E24}}
\DeclareUnicodeCharacter{4E25}{\HanText{13}{20005}{4E25}}
\DeclareUnicodeCharacter{4E2A}{\HanText{14}{20010}{4E2A}}
\DeclareUnicodeCharacter{4E2D}{\HanText{15}{20013}{4E2D}}
\DeclareUnicodeCharacter{4E34}{\HanText{16}{20020}{4E34}}
\DeclareUnicodeCharacter{4E3A}{\HanText{17}{20026}{4E3A}}
\DeclareUnicodeCharacter{4E3B}{\HanText{18}{20027}{4E3B}}
\DeclareUnicodeCharacter{4E3E}{\HanText{19}{20030}{4E3E}}
\DeclareUnicodeCharacter{4E48}{\HanText{20}{20040}{4E48}}
\DeclareUnicodeCharacter{4E49}{\HanText{21}{20041}{4E49}}
\DeclareUnicodeCharacter{4E4B}{\HanText{22}{20043}{4E4B}}
\DeclareUnicodeCharacter{4E58}{\HanText{23}{20056}{4E58}}
\DeclareUnicodeCharacter{4E5D}{\HanText{24}{20061}{4E5D}}
\DeclareUnicodeCharacter{4E5F}{\HanText{25}{20063}{4E5F}}
\DeclareUnicodeCharacter{4E86}{\HanText{26}{20102}{4E86}}
\DeclareUnicodeCharacter{4E8B}{\HanText{27}{20107}{4E8B}}
\DeclareUnicodeCharacter{4E8C}{\HanText{28}{20108}{4E8C}}
\DeclareUnicodeCharacter{4E8E}{\HanText{29}{20110}{4E8E}}
\DeclareUnicodeCharacter{4E92}{\HanText{30}{20114}{4E92}}
\DeclareUnicodeCharacter{4E94}{\HanText{31}{20116}{4E94}}
\DeclareUnicodeCharacter{4E9B}{\HanText{32}{20123}{4E9B}}
\DeclareUnicodeCharacter{4EA4}{\HanText{33}{20132}{4EA4}}
\DeclareUnicodeCharacter{4EA6}{\HanText{34}{20134}{4EA6}}
\DeclareUnicodeCharacter{4EA7}{\HanText{35}{20135}{4EA7}}
\DeclareUnicodeCharacter{4EBA}{\HanText{36}{20154}{4EBA}}
\DeclareUnicodeCharacter{4EC0}{\HanText{37}{20160}{4EC0}}
\DeclareUnicodeCharacter{4EC5}{\HanText{38}{20165}{4EC5}}
\DeclareUnicodeCharacter{4ECB}{\HanText{39}{20171}{4ECB}}
\DeclareUnicodeCharacter{4ECD}{\HanText{40}{20173}{4ECD}}
\DeclareUnicodeCharacter{4ECE}{\HanText{41}{20174}{4ECE}}
\DeclareUnicodeCharacter{4ED6}{\HanText{42}{20182}{4ED6}}
\DeclareUnicodeCharacter{4ED8}{\HanText{43}{20184}{4ED8}}
\DeclareUnicodeCharacter{4EE3}{\HanText{44}{20195}{4EE3}}
\DeclareUnicodeCharacter{4EE4}{\HanText{45}{20196}{4EE4}}
\DeclareUnicodeCharacter{4EE5}{\HanText{46}{20197}{4EE5}}
\DeclareUnicodeCharacter{4EEC}{\HanText{47}{20204}{4EEC}}
\DeclareUnicodeCharacter{4EF6}{\HanText{48}{20214}{4EF6}}
\DeclareUnicodeCharacter{4EF7}{\HanText{49}{20215}{4EF7}}
\DeclareUnicodeCharacter{4EFB}{\HanText{50}{20219}{4EFB}}
\DeclareUnicodeCharacter{4EFD}{\HanText{51}{20221}{4EFD}}
\DeclareUnicodeCharacter{4F17}{\HanText{52}{20247}{4F17}}
\DeclareUnicodeCharacter{4F18}{\HanText{53}{20248}{4F18}}
\DeclareUnicodeCharacter{4F1A}{\HanText{54}{20250}{4F1A}}
\DeclareUnicodeCharacter{4F20}{\HanText{55}{20256}{4F20}}
\DeclareUnicodeCharacter{4F30}{\HanText{56}{20272}{4F30}}
\DeclareUnicodeCharacter{4F3C}{\HanText{57}{20284}{4F3C}}
\DeclareUnicodeCharacter{4F46}{\HanText{58}{20294}{4F46}}
\DeclareUnicodeCharacter{4F4D}{\HanText{59}{20301}{4F4D}}
\DeclareUnicodeCharacter{4F4E}{\HanText{60}{20302}{4F4E}}
\DeclareUnicodeCharacter{4F4F}{\HanText{61}{20303}{4F4F}}
\DeclareUnicodeCharacter{4F53}{\HanText{62}{20307}{4F53}}
\DeclareUnicodeCharacter{4F55}{\HanText{63}{20309}{4F55}}
\DeclareUnicodeCharacter{4F59}{\HanText{64}{20313}{4F59}}
\DeclareUnicodeCharacter{4F5C}{\HanText{65}{20316}{4F5C}}
\DeclareUnicodeCharacter{4F73}{\HanText{66}{20339}{4F73}}
\DeclareUnicodeCharacter{4F7F}{\HanText{67}{20351}{4F7F}}
\DeclareUnicodeCharacter{4F8B}{\HanText{68}{20363}{4F8B}}
\DeclareUnicodeCharacter{4F9B}{\HanText{69}{20379}{4F9B}}
\DeclareUnicodeCharacter{4F9D}{\HanText{70}{20381}{4F9D}}
\DeclareUnicodeCharacter{4FA7}{\HanText{71}{20391}{4FA7}}
\DeclareUnicodeCharacter{4FBF}{\HanText{72}{20415}{4FBF}}
\DeclareUnicodeCharacter{4FDD}{\HanText{73}{20445}{4FDD}}
\DeclareUnicodeCharacter{4FEE}{\HanText{74}{20462}{4FEE}}
\DeclareUnicodeCharacter{500D}{\HanText{75}{20493}{500D}}
\DeclareUnicodeCharacter{5012}{\HanText{76}{20498}{5012}}
\DeclareUnicodeCharacter{5019}{\HanText{77}{20505}{5019}}
\DeclareUnicodeCharacter{501F}{\HanText{78}{20511}{501F}}
\DeclareUnicodeCharacter{503C}{\HanText{79}{20540}{503C}}
\DeclareUnicodeCharacter{5047}{\HanText{80}{20551}{5047}}
\DeclareUnicodeCharacter{504F}{\HanText{81}{20559}{504F}}
\DeclareUnicodeCharacter{5076}{\HanText{82}{20598}{5076}}
\DeclareUnicodeCharacter{50CF}{\HanText{83}{20687}{50CF}}
\DeclareUnicodeCharacter{5141}{\HanText{84}{20801}{5141}}
\DeclareUnicodeCharacter{5143}{\HanText{85}{20803}{5143}}
\DeclareUnicodeCharacter{5145}{\HanText{86}{20805}{5145}}
\DeclareUnicodeCharacter{5148}{\HanText{87}{20808}{5148}}
\DeclareUnicodeCharacter{514D}{\HanText{88}{20813}{514D}}
\DeclareUnicodeCharacter{5165}{\HanText{89}{20837}{5165}}
\DeclareUnicodeCharacter{5168}{\HanText{90}{20840}{5168}}
\DeclareUnicodeCharacter{516C}{\HanText{91}{20844}{516C}}
\DeclareUnicodeCharacter{5171}{\HanText{92}{20849}{5171}}
\DeclareUnicodeCharacter{5173}{\HanText{93}{20851}{5173}}
\DeclareUnicodeCharacter{5176}{\HanText{94}{20854}{5176}}
\DeclareUnicodeCharacter{5177}{\HanText{95}{20855}{5177}}
\DeclareUnicodeCharacter{5178}{\HanText{96}{20856}{5178}}
\DeclareUnicodeCharacter{5185}{\HanText{97}{20869}{5185}}
\DeclareUnicodeCharacter{518D}{\HanText{98}{20877}{518D}}
\DeclareUnicodeCharacter{5199}{\HanText{99}{20889}{5199}}
\DeclareUnicodeCharacter{51B3}{\HanText{100}{20915}{51B3}}
\DeclareUnicodeCharacter{51C6}{\HanText{101}{20934}{51C6}}
\DeclareUnicodeCharacter{51CF}{\HanText{102}{20943}{51CF}}
\DeclareUnicodeCharacter{51E1}{\HanText{103}{20961}{51E1}}
\DeclareUnicodeCharacter{51F8}{\HanText{104}{20984}{51F8}}
\DeclareUnicodeCharacter{51FA}{\HanText{105}{20986}{51FA}}
\DeclareUnicodeCharacter{51FB}{\HanText{106}{20987}{51FB}}
\DeclareUnicodeCharacter{51FD}{\HanText{107}{20989}{51FD}}
\DeclareUnicodeCharacter{5206}{\HanText{108}{20998}{5206}}
\DeclareUnicodeCharacter{5207}{\HanText{109}{20999}{5207}}
\DeclareUnicodeCharacter{5217}{\HanText{110}{21015}{5217}}
\DeclareUnicodeCharacter{5219}{\HanText{111}{21017}{5219}}
\DeclareUnicodeCharacter{521A}{\HanText{112}{21018}{521A}}
\DeclareUnicodeCharacter{521D}{\HanText{113}{21021}{521D}}
\DeclareUnicodeCharacter{5220}{\HanText{114}{21024}{5220}}
\DeclareUnicodeCharacter{5224}{\HanText{115}{21028}{5224}}
\DeclareUnicodeCharacter{5229}{\HanText{116}{21033}{5229}}
\DeclareUnicodeCharacter{522B}{\HanText{117}{21035}{522B}}
\DeclareUnicodeCharacter{5230}{\HanText{118}{21040}{5230}}
\DeclareUnicodeCharacter{5236}{\HanText{119}{21046}{5236}}
\DeclareUnicodeCharacter{524D}{\HanText{120}{21069}{524D}}
\DeclareUnicodeCharacter{5254}{\HanText{121}{21076}{5254}}
\DeclareUnicodeCharacter{5269}{\HanText{122}{21097}{5269}}
\DeclareUnicodeCharacter{529F}{\HanText{123}{21151}{529F}}
\DeclareUnicodeCharacter{52A0}{\HanText{124}{21152}{52A0}}
\DeclareUnicodeCharacter{52A8}{\HanText{125}{21160}{52A8}}
\DeclareUnicodeCharacter{52A9}{\HanText{126}{21161}{52A9}}
\DeclareUnicodeCharacter{5300}{\HanText{127}{21248}{5300}}
\DeclareUnicodeCharacter{5305}{\HanText{128}{21253}{5305}}
\DeclareUnicodeCharacter{5316}{\HanText{129}{21270}{5316}}
\DeclareUnicodeCharacter{533A}{\HanText{130}{21306}{533A}}
\DeclareUnicodeCharacter{5341}{\HanText{131}{21313}{5341}}
\DeclareUnicodeCharacter{5347}{\HanText{132}{21319}{5347}}
\DeclareUnicodeCharacter{5355}{\HanText{133}{21333}{5355}}
\DeclareUnicodeCharacter{5360}{\HanText{134}{21344}{5360}}
\DeclareUnicodeCharacter{5370}{\HanText{135}{21360}{5370}}
\DeclareUnicodeCharacter{5373}{\HanText{136}{21363}{5373}}
\DeclareUnicodeCharacter{5374}{\HanText{137}{21364}{5374}}
\DeclareUnicodeCharacter{5386}{\HanText{138}{21382}{5386}}
\DeclareUnicodeCharacter{539F}{\HanText{139}{21407}{539F}}
\DeclareUnicodeCharacter{53BB}{\HanText{140}{21435}{53BB}}
\DeclareUnicodeCharacter{53C2}{\HanText{141}{21442}{53C2}}
\DeclareUnicodeCharacter{53C8}{\HanText{142}{21448}{53C8}}
\DeclareUnicodeCharacter{53C9}{\HanText{143}{21449}{53C9}}
\DeclareUnicodeCharacter{53CA}{\HanText{144}{21450}{53CA}}
\DeclareUnicodeCharacter{53CC}{\HanText{145}{21452}{53CC}}
\DeclareUnicodeCharacter{53CD}{\HanText{146}{21453}{53CD}}
\DeclareUnicodeCharacter{53D1}{\HanText{147}{21457}{53D1}}
\DeclareUnicodeCharacter{53D6}{\HanText{148}{21462}{53D6}}
\DeclareUnicodeCharacter{53D7}{\HanText{149}{21463}{53D7}}
\DeclareUnicodeCharacter{53D8}{\HanText{150}{21464}{53D8}}
\DeclareUnicodeCharacter{53E3}{\HanText{151}{21475}{53E3}}
\DeclareUnicodeCharacter{53E6}{\HanText{152}{21478}{53E6}}
\DeclareUnicodeCharacter{53EA}{\HanText{153}{21482}{53EA}}
\DeclareUnicodeCharacter{53EF}{\HanText{154}{21487}{53EF}}
\DeclareUnicodeCharacter{53F3}{\HanText{155}{21491}{53F3}}
\DeclareUnicodeCharacter{53F7}{\HanText{156}{21495}{53F7}}
\DeclareUnicodeCharacter{5404}{\HanText{157}{21508}{5404}}
\DeclareUnicodeCharacter{5408}{\HanText{158}{21512}{5408}}
\DeclareUnicodeCharacter{540C}{\HanText{159}{21516}{540C}}
\DeclareUnicodeCharacter{540E}{\HanText{160}{21518}{540E}}
\DeclareUnicodeCharacter{5411}{\HanText{161}{21521}{5411}}
\DeclareUnicodeCharacter{5426}{\HanText{162}{21542}{5426}}
\DeclareUnicodeCharacter{542B}{\HanText{163}{21547}{542B}}
\DeclareUnicodeCharacter{5438}{\HanText{164}{21560}{5438}}
\DeclareUnicodeCharacter{5468}{\HanText{165}{21608}{5468}}
\DeclareUnicodeCharacter{547D}{\HanText{166}{21629}{547D}}
\DeclareUnicodeCharacter{548C}{\HanText{167}{21644}{548C}}
\DeclareUnicodeCharacter{54CD}{\HanText{168}{21709}{54CD}}
\DeclareUnicodeCharacter{552F}{\HanText{169}{21807}{552F}}
\DeclareUnicodeCharacter{5546}{\HanText{170}{21830}{5546}}
\DeclareUnicodeCharacter{56DB}{\HanText{171}{22235}{56DB}}
\DeclareUnicodeCharacter{56DE}{\HanText{172}{22238}{56DE}}
\DeclareUnicodeCharacter{56E0}{\HanText{173}{22240}{56E0}}
\DeclareUnicodeCharacter{56F4}{\HanText{174}{22260}{56F4}}
\DeclareUnicodeCharacter{56FA}{\HanText{175}{22266}{56FA}}
\DeclareUnicodeCharacter{56FD}{\HanText{176}{22269}{56FD}}
\DeclareUnicodeCharacter{56FE}{\HanText{177}{22270}{56FE}}
\DeclareUnicodeCharacter{5706}{\HanText{178}{22278}{5706}}
\DeclareUnicodeCharacter{5708}{\HanText{179}{22280}{5708}}
\DeclareUnicodeCharacter{5728}{\HanText{180}{22312}{5728}}
\DeclareUnicodeCharacter{5730}{\HanText{181}{22320}{5730}}
\DeclareUnicodeCharacter{5747}{\HanText{182}{22343}{5747}}
\DeclareUnicodeCharacter{574F}{\HanText{183}{22351}{574F}}
\DeclareUnicodeCharacter{5750}{\HanText{184}{22352}{5750}}
\DeclareUnicodeCharacter{5757}{\HanText{185}{22359}{5757}}
\DeclareUnicodeCharacter{578B}{\HanText{186}{22411}{578B}}
\DeclareUnicodeCharacter{57DF}{\HanText{187}{22495}{57DF}}
\DeclareUnicodeCharacter{589E}{\HanText{188}{22686}{589E}}
\DeclareUnicodeCharacter{58F0}{\HanText{189}{22768}{58F0}}
\DeclareUnicodeCharacter{5904}{\HanText{190}{22788}{5904}}
\DeclareUnicodeCharacter{590D}{\HanText{191}{22797}{590D}}
\DeclareUnicodeCharacter{5916}{\HanText{192}{22806}{5916}}
\DeclareUnicodeCharacter{591A}{\HanText{193}{22810}{591A}}
\DeclareUnicodeCharacter{591F}{\HanText{194}{22815}{591F}}
\DeclareUnicodeCharacter{5927}{\HanText{195}{22823}{5927}}
\DeclareUnicodeCharacter{5931}{\HanText{196}{22833}{5931}}
\DeclareUnicodeCharacter{5939}{\HanText{197}{22841}{5939}}
\DeclareUnicodeCharacter{5947}{\HanText{198}{22855}{5947}}
\DeclareUnicodeCharacter{5982}{\HanText{199}{22914}{5982}}
\DeclareUnicodeCharacter{59CB}{\HanText{200}{22987}{59CB}}
\DeclareUnicodeCharacter{5B50}{\HanText{201}{23376}{5B50}}
\DeclareUnicodeCharacter{5B57}{\HanText{202}{23383}{5B57}}
\DeclareUnicodeCharacter{5B58}{\HanText{203}{23384}{5B58}}
\DeclareUnicodeCharacter{5B66}{\HanText{204}{23398}{5B66}}
\DeclareUnicodeCharacter{5B83}{\HanText{205}{23427}{5B83}}
\DeclareUnicodeCharacter{5B89}{\HanText{206}{23433}{5B89}}
\DeclareUnicodeCharacter{5B8C}{\HanText{207}{23436}{5B8C}}
\DeclareUnicodeCharacter{5B9A}{\HanText{208}{23450}{5B9A}}
\DeclareUnicodeCharacter{5B9E}{\HanText{209}{23454}{5B9E}}
\DeclareUnicodeCharacter{5BA1}{\HanText{210}{23457}{5BA1}}
\DeclareUnicodeCharacter{5BB9}{\HanText{211}{23481}{5BB9}}
\DeclareUnicodeCharacter{5BBD}{\HanText{212}{23485}{5BBD}}
\DeclareUnicodeCharacter{5BDF}{\HanText{213}{23519}{5BDF}}
\DeclareUnicodeCharacter{5BF9}{\HanText{214}{23545}{5BF9}}
\DeclareUnicodeCharacter{5BFB}{\HanText{215}{23547}{5BFB}}
\DeclareUnicodeCharacter{5BFC}{\HanText{216}{23548}{5BFC}}
\DeclareUnicodeCharacter{5C04}{\HanText{217}{23556}{5C04}}
\DeclareUnicodeCharacter{5C06}{\HanText{218}{23558}{5C06}}
\DeclareUnicodeCharacter{5C0F}{\HanText{219}{23567}{5C0F}}
\DeclareUnicodeCharacter{5C11}{\HanText{220}{23569}{5C11}}
\DeclareUnicodeCharacter{5C1A}{\HanText{221}{23578}{5C1A}}
\DeclareUnicodeCharacter{5C31}{\HanText{222}{23601}{5C31}}
\DeclareUnicodeCharacter{5C40}{\HanText{223}{23616}{5C40}}
\DeclareUnicodeCharacter{5C42}{\HanText{224}{23618}{5C42}}
\DeclareUnicodeCharacter{5C55}{\HanText{225}{23637}{5C55}}
\DeclareUnicodeCharacter{5C5E}{\HanText{226}{23646}{5C5E}}
\DeclareUnicodeCharacter{5CF0}{\HanText{227}{23792}{5CF0}}
\DeclareUnicodeCharacter{5DE5}{\HanText{228}{24037}{5DE5}}
\DeclareUnicodeCharacter{5DE6}{\HanText{229}{24038}{5DE6}}
\DeclareUnicodeCharacter{5DEE}{\HanText{230}{24046}{5DEE}}
\DeclareUnicodeCharacter{5DF2}{\HanText{231}{24050}{5DF2}}
\DeclareUnicodeCharacter{5E03}{\HanText{232}{24067}{5E03}}
\DeclareUnicodeCharacter{5E26}{\HanText{233}{24102}{5E26}}
\DeclareUnicodeCharacter{5E38}{\HanText{234}{24120}{5E38}}
\DeclareUnicodeCharacter{5E42}{\HanText{235}{24130}{5E42}}
\DeclareUnicodeCharacter{5E45}{\HanText{236}{24133}{5E45}}
\DeclareUnicodeCharacter{5E72}{\HanText{237}{24178}{5E72}}
\DeclareUnicodeCharacter{5E73}{\HanText{238}{24179}{5E73}}
\DeclareUnicodeCharacter{5E74}{\HanText{239}{24180}{5E74}}
\DeclareUnicodeCharacter{5E76}{\HanText{240}{24182}{5E76}}
\DeclareUnicodeCharacter{5E7F}{\HanText{241}{24191}{5E7F}}
\DeclareUnicodeCharacter{5E8F}{\HanText{242}{24207}{5E8F}}
\DeclareUnicodeCharacter{5E94}{\HanText{243}{24212}{5E94}}
\DeclareUnicodeCharacter{5E95}{\HanText{244}{24213}{5E95}}
\DeclareUnicodeCharacter{5EA6}{\HanText{245}{24230}{5EA6}}
\DeclareUnicodeCharacter{5EF6}{\HanText{246}{24310}{5EF6}}
\DeclareUnicodeCharacter{5F00}{\HanText{247}{24320}{5F00}}
\DeclareUnicodeCharacter{5F02}{\HanText{248}{24322}{5F02}}
\DeclareUnicodeCharacter{5F0F}{\HanText{249}{24335}{5F0F}}
\DeclareUnicodeCharacter{5F15}{\HanText{250}{24341}{5F15}}
\DeclareUnicodeCharacter{5F20}{\HanText{251}{24352}{5F20}}
\DeclareUnicodeCharacter{5F26}{\HanText{252}{24358}{5F26}}
\DeclareUnicodeCharacter{5F27}{\HanText{253}{24359}{5F27}}
\DeclareUnicodeCharacter{5F3A}{\HanText{254}{24378}{5F3A}}
\DeclareUnicodeCharacter{5F52}{\HanText{255}{24402}{5F52}}
\DeclareUnicodeCharacter{5F53}{\HanText{256}{24403}{5F53}}
\DeclareUnicodeCharacter{5F55}{\HanText{257}{24405}{5F55}}
\DeclareUnicodeCharacter{5F62}{\HanText{258}{24418}{5F62}}
\DeclareUnicodeCharacter{5F71}{\HanText{259}{24433}{5F71}}
\DeclareUnicodeCharacter{5F81}{\HanText{260}{24449}{5F81}}
\DeclareUnicodeCharacter{5F84}{\HanText{261}{24452}{5F84}}
\DeclareUnicodeCharacter{5F85}{\HanText{262}{24453}{5F85}}
\DeclareUnicodeCharacter{5F97}{\HanText{263}{24471}{5F97}}
\DeclareUnicodeCharacter{5FAA}{\HanText{264}{24490}{5FAA}}
\DeclareUnicodeCharacter{5FBD}{\HanText{265}{24509}{5FBD}}
\DeclareUnicodeCharacter{5FC3}{\HanText{266}{24515}{5FC3}}
\DeclareUnicodeCharacter{5FC5}{\HanText{267}{24517}{5FC5}}
\DeclareUnicodeCharacter{5FFD}{\HanText{268}{24573}{5FFD}}
\DeclareUnicodeCharacter{6001}{\HanText{269}{24577}{6001}}
\DeclareUnicodeCharacter{601D}{\HanText{270}{24605}{601D}}
\DeclareUnicodeCharacter{6027}{\HanText{271}{24615}{6027}}
\DeclareUnicodeCharacter{603B}{\HanText{272}{24635}{603B}}
\DeclareUnicodeCharacter{6052}{\HanText{273}{24658}{6052}}
\DeclareUnicodeCharacter{6062}{\HanText{274}{24674}{6062}}
\DeclareUnicodeCharacter{6070}{\HanText{275}{24688}{6070}}
\DeclareUnicodeCharacter{60C5}{\HanText{276}{24773}{60C5}}
\DeclareUnicodeCharacter{60E0}{\HanText{277}{24800}{60E0}}
\DeclareUnicodeCharacter{610F}{\HanText{278}{24847}{610F}}
\DeclareUnicodeCharacter{6210}{\HanText{279}{25104}{6210}}
\DeclareUnicodeCharacter{6211}{\HanText{280}{25105}{6211}}
\DeclareUnicodeCharacter{6216}{\HanText{281}{25110}{6216}}
\DeclareUnicodeCharacter{622A}{\HanText{282}{25130}{622A}}
\DeclareUnicodeCharacter{6240}{\HanText{283}{25152}{6240}}
\DeclareUnicodeCharacter{6247}{\HanText{284}{25159}{6247}}
\DeclareUnicodeCharacter{624D}{\HanText{285}{25165}{624D}}
\DeclareUnicodeCharacter{6263}{\HanText{286}{25187}{6263}}
\DeclareUnicodeCharacter{6269}{\HanText{287}{25193}{6269}}
\DeclareUnicodeCharacter{626D}{\HanText{288}{25197}{626D}}
\DeclareUnicodeCharacter{6279}{\HanText{289}{25209}{6279}}
\DeclareUnicodeCharacter{627E}{\HanText{290}{25214}{627E}}
\DeclareUnicodeCharacter{628A}{\HanText{291}{25226}{628A}}
\DeclareUnicodeCharacter{6295}{\HanText{292}{25237}{6295}}
\DeclareUnicodeCharacter{6298}{\HanText{293}{25240}{6298}}
\DeclareUnicodeCharacter{62BD}{\HanText{294}{25277}{62BD}}
\DeclareUnicodeCharacter{62C6}{\HanText{295}{25286}{62C6}}
\DeclareUnicodeCharacter{62D3}{\HanText{296}{25299}{62D3}}
\DeclareUnicodeCharacter{62E9}{\HanText{297}{25321}{62E9}}
\DeclareUnicodeCharacter{62EC}{\HanText{298}{25324}{62EC}}
\DeclareUnicodeCharacter{6301}{\HanText{299}{25345}{6301}}
\DeclareUnicodeCharacter{6307}{\HanText{300}{25351}{6307}}
\DeclareUnicodeCharacter{6309}{\HanText{301}{25353}{6309}}
\DeclareUnicodeCharacter{632F}{\HanText{302}{25391}{632F}}
\DeclareUnicodeCharacter{635F}{\HanText{303}{25439}{635F}}
\DeclareUnicodeCharacter{6362}{\HanText{304}{25442}{6362}}
\DeclareUnicodeCharacter{636E}{\HanText{305}{25454}{636E}}
\DeclareUnicodeCharacter{6389}{\HanText{306}{25481}{6389}}
\DeclareUnicodeCharacter{6392}{\HanText{307}{25490}{6392}}
\DeclareUnicodeCharacter{63A2}{\HanText{308}{25506}{63A2}}
\DeclareUnicodeCharacter{63A5}{\HanText{309}{25509}{63A5}}
\DeclareUnicodeCharacter{63A7}{\HanText{310}{25511}{63A7}}
\DeclareUnicodeCharacter{63A8}{\HanText{311}{25512}{63A8}}
\DeclareUnicodeCharacter{63D0}{\HanText{312}{25552}{63D0}}
\DeclareUnicodeCharacter{641C}{\HanText{313}{25628}{641C}}
\DeclareUnicodeCharacter{6458}{\HanText{314}{25688}{6458}}
\DeclareUnicodeCharacter{64A4}{\HanText{315}{25764}{64A4}}
\DeclareUnicodeCharacter{64AD}{\HanText{316}{25773}{64AD}}
\DeclareUnicodeCharacter{64CD}{\HanText{317}{25805}{64CD}}
\DeclareUnicodeCharacter{652F}{\HanText{318}{25903}{652F}}
\DeclareUnicodeCharacter{6536}{\HanText{319}{25910}{6536}}
\DeclareUnicodeCharacter{6539}{\HanText{320}{25913}{6539}}
\DeclareUnicodeCharacter{653E}{\HanText{321}{25918}{653E}}
\DeclareUnicodeCharacter{6545}{\HanText{322}{25925}{6545}}
\DeclareUnicodeCharacter{6548}{\HanText{323}{25928}{6548}}
\DeclareUnicodeCharacter{655B}{\HanText{324}{25947}{655B}}
\DeclareUnicodeCharacter{6563}{\HanText{325}{25955}{6563}}
\DeclareUnicodeCharacter{6570}{\HanText{326}{25968}{6570}}
\DeclareUnicodeCharacter{6574}{\HanText{327}{25972}{6574}}
\DeclareUnicodeCharacter{6587}{\HanText{328}{25991}{6587}}
\DeclareUnicodeCharacter{6599}{\HanText{329}{26009}{6599}}
\DeclareUnicodeCharacter{659C}{\HanText{330}{26012}{659C}}
\DeclareUnicodeCharacter{65A5}{\HanText{331}{26021}{65A5}}
\DeclareUnicodeCharacter{65AD}{\HanText{332}{26029}{65AD}}
\DeclareUnicodeCharacter{65B0}{\HanText{333}{26032}{65B0}}
\DeclareUnicodeCharacter{65B9}{\HanText{334}{26041}{65B9}}
\DeclareUnicodeCharacter{65CB}{\HanText{335}{26059}{65CB}}
\DeclareUnicodeCharacter{65CF}{\HanText{336}{26063}{65CF}}
\DeclareUnicodeCharacter{65E0}{\HanText{337}{26080}{65E0}}
\DeclareUnicodeCharacter{65E2}{\HanText{338}{26082}{65E2}}
\DeclareUnicodeCharacter{65E5}{\HanText{339}{26085}{65E5}}
\DeclareUnicodeCharacter{65F6}{\HanText{340}{26102}{65F6}}
\DeclareUnicodeCharacter{660E}{\HanText{341}{26126}{660E}}
\DeclareUnicodeCharacter{6620}{\HanText{342}{26144}{6620}}
\DeclareUnicodeCharacter{662F}{\HanText{343}{26159}{662F}}
\DeclareUnicodeCharacter{663E}{\HanText{344}{26174}{663E}}
\DeclareUnicodeCharacter{666E}{\HanText{345}{26222}{666E}}
\DeclareUnicodeCharacter{667A}{\HanText{346}{26234}{667A}}
\DeclareUnicodeCharacter{6682}{\HanText{347}{26242}{6682}}
\DeclareUnicodeCharacter{66F4}{\HanText{348}{26356}{66F4}}
\DeclareUnicodeCharacter{66FF}{\HanText{349}{26367}{66FF}}
\DeclareUnicodeCharacter{6700}{\HanText{350}{26368}{6700}}
\DeclareUnicodeCharacter{6708}{\HanText{351}{26376}{6708}}
\DeclareUnicodeCharacter{6709}{\HanText{352}{26377}{6709}}
\DeclareUnicodeCharacter{671B}{\HanText{353}{26395}{671B}}
\DeclareUnicodeCharacter{671F}{\HanText{354}{26399}{671F}}
\DeclareUnicodeCharacter{672A}{\HanText{355}{26410}{672A}}
\DeclareUnicodeCharacter{672B}{\HanText{356}{26411}{672B}}
\DeclareUnicodeCharacter{672C}{\HanText{357}{26412}{672C}}
\DeclareUnicodeCharacter{673A}{\HanText{358}{26426}{673A}}
\DeclareUnicodeCharacter{6743}{\HanText{359}{26435}{6743}}
\DeclareUnicodeCharacter{674E}{\HanText{360}{26446}{674E}}
\DeclareUnicodeCharacter{6750}{\HanText{361}{26448}{6750}}
\DeclareUnicodeCharacter{675F}{\HanText{362}{26463}{675F}}
\DeclareUnicodeCharacter{6761}{\HanText{363}{26465}{6761}}
\DeclareUnicodeCharacter{6765}{\HanText{364}{26469}{6765}}
\DeclareUnicodeCharacter{6781}{\HanText{365}{26497}{6781}}
\DeclareUnicodeCharacter{6784}{\HanText{366}{26500}{6784}}
\DeclareUnicodeCharacter{6790}{\HanText{367}{26512}{6790}}
\DeclareUnicodeCharacter{679A}{\HanText{368}{26522}{679A}}
\DeclareUnicodeCharacter{679C}{\HanText{369}{26524}{679C}}
\DeclareUnicodeCharacter{67D0}{\HanText{370}{26576}{67D0}}
\DeclareUnicodeCharacter{67E5}{\HanText{371}{26597}{67E5}}
\DeclareUnicodeCharacter{6807}{\HanText{372}{26631}{6807}}
\DeclareUnicodeCharacter{6821}{\HanText{373}{26657}{6821}}
\DeclareUnicodeCharacter{6837}{\HanText{374}{26679}{6837}}
\DeclareUnicodeCharacter{6838}{\HanText{375}{26680}{6838}}
\DeclareUnicodeCharacter{6839}{\HanText{376}{26681}{6839}}
\DeclareUnicodeCharacter{683C}{\HanText{377}{26684}{683C}}
\DeclareUnicodeCharacter{6863}{\HanText{378}{26723}{6863}}
\DeclareUnicodeCharacter{68C0}{\HanText{379}{26816}{68C0}}
\DeclareUnicodeCharacter{6982}{\HanText{380}{27010}{6982}}
\DeclareUnicodeCharacter{69DB}{\HanText{381}{27099}{69DB}}
\DeclareUnicodeCharacter{6A21}{\HanText{382}{27169}{6A21}}
\DeclareUnicodeCharacter{6B21}{\HanText{383}{27425}{6B21}}
\DeclareUnicodeCharacter{6B62}{\HanText{384}{27490}{6B62}}
\DeclareUnicodeCharacter{6B63}{\HanText{385}{27491}{6B63}}
\DeclareUnicodeCharacter{6B64}{\HanText{386}{27492}{6B64}}
\DeclareUnicodeCharacter{6B65}{\HanText{387}{27493}{6B65}}
\DeclareUnicodeCharacter{6B67}{\HanText{388}{27495}{6B67}}
\DeclareUnicodeCharacter{6B8A}{\HanText{389}{27530}{6B8A}}
\DeclareUnicodeCharacter{6BB5}{\HanText{390}{27573}{6BB5}}
\DeclareUnicodeCharacter{6BCD}{\HanText{391}{27597}{6BCD}}
\DeclareUnicodeCharacter{6BCF}{\HanText{392}{27599}{6BCF}}
\DeclareUnicodeCharacter{6BD4}{\HanText{393}{27604}{6BD4}}
\DeclareUnicodeCharacter{6C11}{\HanText{394}{27665}{6C11}}
\DeclareUnicodeCharacter{6C42}{\HanText{395}{27714}{6C42}}
\DeclareUnicodeCharacter{6CA1}{\HanText{396}{27809}{6CA1}}
\DeclareUnicodeCharacter{6CBF}{\HanText{397}{27839}{6CBF}}
\DeclareUnicodeCharacter{6CD5}{\HanText{398}{27861}{6CD5}}
\DeclareUnicodeCharacter{6CDB}{\HanText{399}{27867}{6CDB}}
\DeclareUnicodeCharacter{6CE8}{\HanText{400}{27880}{6CE8}}
\DeclareUnicodeCharacter{6D4B}{\HanText{401}{27979}{6D4B}}
\DeclareUnicodeCharacter{6D88}{\HanText{402}{28040}{6D88}}
\DeclareUnicodeCharacter{6D89}{\HanText{403}{28041}{6D89}}
\DeclareUnicodeCharacter{6DF1}{\HanText{404}{28145}{6DF1}}
\DeclareUnicodeCharacter{6DF7}{\HanText{405}{28151}{6DF7}}
\DeclareUnicodeCharacter{6DFB}{\HanText{406}{28155}{6DFB}}
\DeclareUnicodeCharacter{6E10}{\HanText{407}{28176}{6E10}}
\DeclareUnicodeCharacter{6E90}{\HanText{408}{28304}{6E90}}
\DeclareUnicodeCharacter{6EE1}{\HanText{409}{28385}{6EE1}}
\DeclareUnicodeCharacter{6F0F}{\HanText{410}{28431}{6F0F}}
\DeclareUnicodeCharacter{6F14}{\HanText{411}{28436}{6F14}}
\DeclareUnicodeCharacter{70B9}{\HanText{412}{28857}{70B9}}
\DeclareUnicodeCharacter{7136}{\HanText{413}{28982}{7136}}
\DeclareUnicodeCharacter{7167}{\HanText{414}{29031}{7167}}
\DeclareUnicodeCharacter{7248}{\HanText{415}{29256}{7248}}
\DeclareUnicodeCharacter{7279}{\HanText{416}{29305}{7279}}
\DeclareUnicodeCharacter{72EC}{\HanText{417}{29420}{72EC}}
\DeclareUnicodeCharacter{732E}{\HanText{418}{29486}{732E}}
\DeclareUnicodeCharacter{7387}{\HanText{419}{29575}{7387}}
\DeclareUnicodeCharacter{73AF}{\HanText{420}{29615}{73AF}}
\DeclareUnicodeCharacter{73B0}{\HanText{421}{29616}{73B0}}
\DeclareUnicodeCharacter{7406}{\HanText{422}{29702}{7406}}
\DeclareUnicodeCharacter{751A}{\HanText{423}{29978}{751A}}
\DeclareUnicodeCharacter{751F}{\HanText{424}{29983}{751F}}
\DeclareUnicodeCharacter{7528}{\HanText{425}{29992}{7528}}
\DeclareUnicodeCharacter{7531}{\HanText{426}{30001}{7531}}
\DeclareUnicodeCharacter{753B}{\HanText{427}{30011}{753B}}
\DeclareUnicodeCharacter{754C}{\HanText{428}{30028}{754C}}
\DeclareUnicodeCharacter{7559}{\HanText{429}{30041}{7559}}
\DeclareUnicodeCharacter{7565}{\HanText{430}{30053}{7565}}
\DeclareUnicodeCharacter{758F}{\HanText{431}{30095}{758F}}
\DeclareUnicodeCharacter{7684}{\HanText{432}{30340}{7684}}
\DeclareUnicodeCharacter{76D6}{\HanText{433}{30422}{76D6}}
\DeclareUnicodeCharacter{76D8}{\HanText{434}{30424}{76D8}}
\DeclareUnicodeCharacter{76EE}{\HanText{435}{30446}{76EE}}
\DeclareUnicodeCharacter{76F4}{\HanText{436}{30452}{76F4}}
\DeclareUnicodeCharacter{76F8}{\HanText{437}{30456}{76F8}}
\DeclareUnicodeCharacter{76FE}{\HanText{438}{30462}{76FE}}
\DeclareUnicodeCharacter{7701}{\HanText{439}{30465}{7701}}
\DeclareUnicodeCharacter{770B}{\HanText{440}{30475}{770B}}
\DeclareUnicodeCharacter{771F}{\HanText{441}{30495}{771F}}
\DeclareUnicodeCharacter{7740}{\HanText{442}{30528}{7740}}
\DeclareUnicodeCharacter{77DB}{\HanText{443}{30683}{77DB}}
\DeclareUnicodeCharacter{77E5}{\HanText{444}{30693}{77E5}}
\DeclareUnicodeCharacter{77E9}{\HanText{445}{30697}{77E9}}
\DeclareUnicodeCharacter{77ED}{\HanText{446}{30701}{77ED}}
\DeclareUnicodeCharacter{7814}{\HanText{447}{30740}{7814}}
\DeclareUnicodeCharacter{786E}{\HanText{448}{30830}{786E}}
\DeclareUnicodeCharacter{793A}{\HanText{449}{31034}{793A}}
\DeclareUnicodeCharacter{7981}{\HanText{450}{31105}{7981}}
\DeclareUnicodeCharacter{79BB}{\HanText{451}{31163}{79BB}}
\DeclareUnicodeCharacter{79CD}{\HanText{452}{31181}{79CD}}
\DeclareUnicodeCharacter{79D1}{\HanText{453}{31185}{79D1}}
\DeclareUnicodeCharacter{79EF}{\HanText{454}{31215}{79EF}}
\DeclareUnicodeCharacter{79F0}{\HanText{455}{31216}{79F0}}
\DeclareUnicodeCharacter{79FB}{\HanText{456}{31227}{79FB}}
\DeclareUnicodeCharacter{7A00}{\HanText{457}{31232}{7A00}}
\DeclareUnicodeCharacter{7A0B}{\HanText{458}{31243}{7A0B}}
\DeclareUnicodeCharacter{7A0D}{\HanText{459}{31245}{7A0D}}
\DeclareUnicodeCharacter{7A3F}{\HanText{460}{31295}{7A3F}}
\DeclareUnicodeCharacter{7A76}{\HanText{461}{31350}{7A76}}
\DeclareUnicodeCharacter{7A77}{\HanText{462}{31351}{7A77}}
\DeclareUnicodeCharacter{7A7A}{\HanText{463}{31354}{7A7A}}
\DeclareUnicodeCharacter{7A97}{\HanText{464}{31383}{7A97}}
\DeclareUnicodeCharacter{7ACB}{\HanText{465}{31435}{7ACB}}
\DeclareUnicodeCharacter{7AEF}{\HanText{466}{31471}{7AEF}}
\DeclareUnicodeCharacter{7B26}{\HanText{467}{31526}{7B26}}
\DeclareUnicodeCharacter{7B2C}{\HanText{468}{31532}{7B2C}}
\DeclareUnicodeCharacter{7B49}{\HanText{469}{31561}{7B49}}
\DeclareUnicodeCharacter{7B5B}{\HanText{470}{31579}{7B5B}}
\DeclareUnicodeCharacter{7B80}{\HanText{471}{31616}{7B80}}
\DeclareUnicodeCharacter{7B97}{\HanText{472}{31639}{7B97}}
\DeclareUnicodeCharacter{7BC7}{\HanText{473}{31687}{7BC7}}
\DeclareUnicodeCharacter{7C7B}{\HanText{474}{31867}{7C7B}}
\DeclareUnicodeCharacter{7C97}{\HanText{475}{31895}{7C97}}
\DeclareUnicodeCharacter{7CBE}{\HanText{476}{31934}{7CBE}}
\DeclareUnicodeCharacter{7CFB}{\HanText{477}{31995}{7CFB}}
\DeclareUnicodeCharacter{7D20}{\HanText{478}{32032}{7D20}}
\DeclareUnicodeCharacter{7D22}{\HanText{479}{32034}{7D22}}
\DeclareUnicodeCharacter{7D2F}{\HanText{480}{32047}{7D2F}}
\DeclareUnicodeCharacter{7EA6}{\HanText{481}{32422}{7EA6}}
\DeclareUnicodeCharacter{7EA7}{\HanText{482}{32423}{7EA7}}
\DeclareUnicodeCharacter{7EBF}{\HanText{483}{32447}{7EBF}}
\DeclareUnicodeCharacter{7EC4}{\HanText{484}{32452}{7EC4}}
\DeclareUnicodeCharacter{7EC8}{\HanText{485}{32456}{7EC8}}
\DeclareUnicodeCharacter{7ECF}{\HanText{486}{32463}{7ECF}}
\DeclareUnicodeCharacter{7ED3}{\HanText{487}{32467}{7ED3}}
\DeclareUnicodeCharacter{7ED9}{\HanText{488}{32473}{7ED9}}
\DeclareUnicodeCharacter{7EDD}{\HanText{489}{32477}{7EDD}}
\DeclareUnicodeCharacter{7EDF}{\HanText{490}{32479}{7EDF}}
\DeclareUnicodeCharacter{7EF4}{\HanText{491}{32500}{7EF4}}
\DeclareUnicodeCharacter{7EFC}{\HanText{492}{32508}{7EFC}}
\DeclareUnicodeCharacter{7F00}{\HanText{493}{32512}{7F00}}
\DeclareUnicodeCharacter{7F16}{\HanText{494}{32534}{7F16}}
\DeclareUnicodeCharacter{7F29}{\HanText{495}{32553}{7F29}}
\DeclareUnicodeCharacter{7F6E}{\HanText{496}{32622}{7F6E}}
\DeclareUnicodeCharacter{7FA4}{\HanText{497}{32676}{7FA4}}
\DeclareUnicodeCharacter{7FFB}{\HanText{498}{32763}{7FFB}}
\DeclareUnicodeCharacter{8003}{\HanText{499}{32771}{8003}}
\DeclareUnicodeCharacter{8005}{\HanText{500}{32773}{8005}}
\DeclareUnicodeCharacter{800C}{\HanText{501}{32780}{800C}}
\DeclareUnicodeCharacter{8017}{\HanText{502}{32791}{8017}}
\DeclareUnicodeCharacter{80FD}{\HanText{503}{33021}{80FD}}
\DeclareUnicodeCharacter{811A}{\HanText{504}{33050}{811A}}
\DeclareUnicodeCharacter{81EA}{\HanText{505}{33258}{81EA}}
\DeclareUnicodeCharacter{81F3}{\HanText{506}{33267}{81F3}}
\DeclareUnicodeCharacter{81F4}{\HanText{507}{33268}{81F4}}
\DeclareUnicodeCharacter{820D}{\HanText{508}{33293}{820D}}
\DeclareUnicodeCharacter{822C}{\HanText{509}{33324}{822C}}
\DeclareUnicodeCharacter{8272}{\HanText{510}{33394}{8272}}
\DeclareUnicodeCharacter{8282}{\HanText{511}{33410}{8282}}
\DeclareUnicodeCharacter{82E5}{\HanText{512}{33509}{82E5}}
\DeclareUnicodeCharacter{8303}{\HanText{513}{33539}{8303}}
\DeclareUnicodeCharacter{843D}{\HanText{514}{33853}{843D}}
\DeclareUnicodeCharacter{8651}{\HanText{515}{34385}{8651}}
\DeclareUnicodeCharacter{884C}{\HanText{516}{34892}{884C}}
\DeclareUnicodeCharacter{8865}{\HanText{517}{34917}{8865}}
\DeclareUnicodeCharacter{8868}{\HanText{518}{34920}{8868}}
\DeclareUnicodeCharacter{8870}{\HanText{519}{34928}{8870}}
\DeclareUnicodeCharacter{88AB}{\HanText{520}{34987}{88AB}}
\DeclareUnicodeCharacter{8981}{\HanText{521}{35201}{8981}}
\DeclareUnicodeCharacter{8986}{\HanText{522}{35206}{8986}}
\DeclareUnicodeCharacter{89C1}{\HanText{523}{35265}{89C1}}
\DeclareUnicodeCharacter{89C2}{\HanText{524}{35266}{89C2}}
\DeclareUnicodeCharacter{89C4}{\HanText{525}{35268}{89C4}}
\DeclareUnicodeCharacter{89C6}{\HanText{526}{35270}{89C6}}
\DeclareUnicodeCharacter{89D2}{\HanText{527}{35282}{89D2}}
\DeclareUnicodeCharacter{89E3}{\HanText{528}{35299}{89E3}}
\DeclareUnicodeCharacter{89E6}{\HanText{529}{35302}{89E6}}
\DeclareUnicodeCharacter{8A00}{\HanText{530}{35328}{8A00}}
\DeclareUnicodeCharacter{8BA1}{\HanText{531}{35745}{8BA1}}
\DeclareUnicodeCharacter{8BA2}{\HanText{532}{35746}{8BA2}}
\DeclareUnicodeCharacter{8BA8}{\HanText{533}{35752}{8BA8}}
\DeclareUnicodeCharacter{8BA9}{\HanText{534}{35753}{8BA9}}
\DeclareUnicodeCharacter{8BB0}{\HanText{535}{35760}{8BB0}}
\DeclareUnicodeCharacter{8BB8}{\HanText{536}{35768}{8BB8}}
\DeclareUnicodeCharacter{8BBA}{\HanText{537}{35770}{8BBA}}
\DeclareUnicodeCharacter{8BBE}{\HanText{538}{35774}{8BBE}}
\DeclareUnicodeCharacter{8BBF}{\HanText{539}{35775}{8BBF}}
\DeclareUnicodeCharacter{8BC1}{\HanText{540}{35777}{8BC1}}
\DeclareUnicodeCharacter{8BC4}{\HanText{541}{35780}{8BC4}}
\DeclareUnicodeCharacter{8BCD}{\HanText{542}{35789}{8BCD}}
\DeclareUnicodeCharacter{8BD5}{\HanText{543}{35797}{8BD5}}
\DeclareUnicodeCharacter{8BE5}{\HanText{544}{35813}{8BE5}}
\DeclareUnicodeCharacter{8BEF}{\HanText{545}{35823}{8BEF}}
\DeclareUnicodeCharacter{8BF1}{\HanText{546}{35825}{8BF1}}
\DeclareUnicodeCharacter{8BF4}{\HanText{547}{35828}{8BF4}}
\DeclareUnicodeCharacter{8BFB}{\HanText{548}{35835}{8BFB}}
\DeclareUnicodeCharacter{8C03}{\HanText{549}{35843}{8C03}}
\DeclareUnicodeCharacter{8C31}{\HanText{550}{35889}{8C31}}
\DeclareUnicodeCharacter{8C61}{\HanText{551}{35937}{8C61}}
\DeclareUnicodeCharacter{8D1F}{\HanText{552}{36127}{8D1F}}
\DeclareUnicodeCharacter{8D21}{\HanText{553}{36129}{8D21}}
\DeclareUnicodeCharacter{8D25}{\HanText{554}{36133}{8D25}}
\DeclareUnicodeCharacter{8D28}{\HanText{555}{36136}{8D28}}
\DeclareUnicodeCharacter{8D39}{\HanText{556}{36153}{8D39}}
\DeclareUnicodeCharacter{8D4B}{\HanText{557}{36171}{8D4B}}
\DeclareUnicodeCharacter{8D56}{\HanText{558}{36182}{8D56}}
\DeclareUnicodeCharacter{8D70}{\HanText{559}{36208}{8D70}}
\DeclareUnicodeCharacter{8D77}{\HanText{560}{36215}{8D77}}
\DeclareUnicodeCharacter{8D85}{\HanText{561}{36229}{8D85}}
\DeclareUnicodeCharacter{8D8A}{\HanText{562}{36234}{8D8A}}
\DeclareUnicodeCharacter{8D8B}{\HanText{563}{36235}{8D8B}}
\DeclareUnicodeCharacter{8DB3}{\HanText{564}{36275}{8DB3}}
\DeclareUnicodeCharacter{8DDD}{\HanText{565}{36317}{8DDD}}
\DeclareUnicodeCharacter{8DE8}{\HanText{566}{36328}{8DE8}}
\DeclareUnicodeCharacter{8DEF}{\HanText{567}{36335}{8DEF}}
\DeclareUnicodeCharacter{8DF3}{\HanText{568}{36339}{8DF3}}
\DeclareUnicodeCharacter{8EAB}{\HanText{569}{36523}{8EAB}}
\DeclareUnicodeCharacter{8F6C}{\HanText{570}{36716}{8F6C}}
\DeclareUnicodeCharacter{8F74}{\HanText{571}{36724}{8F74}}
\DeclareUnicodeCharacter{8F83}{\HanText{572}{36739}{8F83}}
\DeclareUnicodeCharacter{8F93}{\HanText{573}{36755}{8F93}}
\DeclareUnicodeCharacter{8FB9}{\HanText{574}{36793}{8FB9}}
\DeclareUnicodeCharacter{8FBE}{\HanText{575}{36798}{8FBE}}
\DeclareUnicodeCharacter{8FC7}{\HanText{576}{36807}{8FC7}}
\DeclareUnicodeCharacter{8FD0}{\HanText{577}{36816}{8FD0}}
\DeclareUnicodeCharacter{8FD1}{\HanText{578}{36817}{8FD1}}
\DeclareUnicodeCharacter{8FD4}{\HanText{579}{36820}{8FD4}}
\DeclareUnicodeCharacter{8FD8}{\HanText{580}{36824}{8FD8}}
\DeclareUnicodeCharacter{8FD9}{\HanText{581}{36825}{8FD9}}
\DeclareUnicodeCharacter{8FDB}{\HanText{582}{36827}{8FDB}}
\DeclareUnicodeCharacter{8FDC}{\HanText{583}{36828}{8FDC}}
\DeclareUnicodeCharacter{8FDD}{\HanText{584}{36829}{8FDD}}
\DeclareUnicodeCharacter{8FDE}{\HanText{585}{36830}{8FDE}}
\DeclareUnicodeCharacter{8FEB}{\HanText{586}{36843}{8FEB}}
\DeclareUnicodeCharacter{8FED}{\HanText{587}{36845}{8FED}}
\DeclareUnicodeCharacter{8FF0}{\HanText{588}{36848}{8FF0}}
\DeclareUnicodeCharacter{9001}{\HanText{589}{36865}{9001}}
\DeclareUnicodeCharacter{9002}{\HanText{590}{36866}{9002}}
\DeclareUnicodeCharacter{9006}{\HanText{591}{36870}{9006}}
\DeclareUnicodeCharacter{9009}{\HanText{592}{36873}{9009}}
\DeclareUnicodeCharacter{9010}{\HanText{593}{36880}{9010}}
\DeclareUnicodeCharacter{9012}{\HanText{594}{36882}{9012}}
\DeclareUnicodeCharacter{901A}{\HanText{595}{36890}{901A}}
\DeclareUnicodeCharacter{901F}{\HanText{596}{36895}{901F}}
\DeclareUnicodeCharacter{9020}{\HanText{597}{36896}{9020}}
\DeclareUnicodeCharacter{903C}{\HanText{598}{36924}{903C}}
\DeclareUnicodeCharacter{9042}{\HanText{599}{36930}{9042}}
\DeclareUnicodeCharacter{9047}{\HanText{600}{36935}{9047}}
\DeclareUnicodeCharacter{904D}{\HanText{601}{36941}{904D}}
\DeclareUnicodeCharacter{9057}{\HanText{602}{36951}{9057}}
\DeclareUnicodeCharacter{907F}{\HanText{603}{36991}{907F}}
\DeclareUnicodeCharacter{90BB}{\HanText{604}{37051}{90BB}}
\DeclareUnicodeCharacter{90E8}{\HanText{605}{37096}{90E8}}
\DeclareUnicodeCharacter{90FD}{\HanText{606}{37117}{90FD}}
\DeclareUnicodeCharacter{914D}{\HanText{607}{37197}{914D}}
\DeclareUnicodeCharacter{91C7}{\HanText{608}{37319}{91C7}}
\DeclareUnicodeCharacter{91CA}{\HanText{609}{37322}{91CA}}
\DeclareUnicodeCharacter{91CC}{\HanText{610}{37324}{91CC}}
\DeclareUnicodeCharacter{91CD}{\HanText{611}{37325}{91CD}}
\DeclareUnicodeCharacter{91CF}{\HanText{612}{37327}{91CF}}
\DeclareUnicodeCharacter{9488}{\HanText{613}{38024}{9488}}
\DeclareUnicodeCharacter{9510}{\HanText{614}{38160}{9510}}
\DeclareUnicodeCharacter{9519}{\HanText{615}{38169}{9519}}
\DeclareUnicodeCharacter{952E}{\HanText{616}{38190}{952E}}
\DeclareUnicodeCharacter{957F}{\HanText{617}{38271}{957F}}
\DeclareUnicodeCharacter{95E8}{\HanText{618}{38376}{95E8}}
\DeclareUnicodeCharacter{95ED}{\HanText{619}{38381}{95ED}}
\DeclareUnicodeCharacter{95EE}{\HanText{620}{38382}{95EE}}
\DeclareUnicodeCharacter{95F4}{\HanText{621}{38388}{95F4}}
\DeclareUnicodeCharacter{9608}{\HanText{622}{38408}{9608}}
\DeclareUnicodeCharacter{9635}{\HanText{623}{38453}{9635}}
\DeclareUnicodeCharacter{9636}{\HanText{624}{38454}{9636}}
\DeclareUnicodeCharacter{9644}{\HanText{625}{38468}{9644}}
\DeclareUnicodeCharacter{9645}{\HanText{626}{38469}{9645}}
\DeclareUnicodeCharacter{964D}{\HanText{627}{38477}{964D}}
\DeclareUnicodeCharacter{9650}{\HanText{628}{38480}{9650}}
\DeclareUnicodeCharacter{9662}{\HanText{629}{38498}{9662}}
\DeclareUnicodeCharacter{9664}{\HanText{630}{38500}{9664}}
\DeclareUnicodeCharacter{968F}{\HanText{631}{38543}{968F}}
\DeclareUnicodeCharacter{9690}{\HanText{632}{38544}{9690}}
\DeclareUnicodeCharacter{96BE}{\HanText{633}{38590}{96BE}}
\DeclareUnicodeCharacter{96C6}{\HanText{634}{38598}{96C6}}
\DeclareUnicodeCharacter{96F6}{\HanText{635}{38646}{96F6}}
\DeclareUnicodeCharacter{9700}{\HanText{636}{38656}{9700}}
\DeclareUnicodeCharacter{975E}{\HanText{637}{38750}{975E}}
\DeclareUnicodeCharacter{9762}{\HanText{638}{38754}{9762}}
\DeclareUnicodeCharacter{9875}{\HanText{639}{39029}{9875}}
\DeclareUnicodeCharacter{9876}{\HanText{640}{39030}{9876}}
\DeclareUnicodeCharacter{9879}{\HanText{641}{39033}{9879}}
\DeclareUnicodeCharacter{987A}{\HanText{642}{39034}{987A}}
\DeclareUnicodeCharacter{987B}{\HanText{643}{39035}{987B}}
\DeclareUnicodeCharacter{9884}{\HanText{644}{39044}{9884}}
\DeclareUnicodeCharacter{9891}{\HanText{645}{39057}{9891}}
\DeclareUnicodeCharacter{9898}{\HanText{646}{39064}{9898}}
\DeclareUnicodeCharacter{989C}{\HanText{647}{39068}{989C}}
\DeclareUnicodeCharacter{989D}{\HanText{648}{39069}{989D}}
\DeclareUnicodeCharacter{9996}{\HanText{649}{39318}{9996}}
\DeclareUnicodeCharacter{9A71}{\HanText{650}{39537}{9A71}}
\DeclareUnicodeCharacter{9A73}{\HanText{651}{39539}{9A73}}
\DeclareUnicodeCharacter{9A8C}{\HanText{652}{39564}{9A8C}}
\DeclareUnicodeCharacter{9AD8}{\HanText{653}{39640}{9AD8}}
\expandafter\def\csname hc@start@654\endcsname{}
\DeclareUnicodeCharacter{FF08}{\HanText{654}{65288}{FF08}}
\expandafter\def\csname hc@stop@655\endcsname{}
\DeclareUnicodeCharacter{FF09}{\HanText{655}{65289}{FF09}}
\expandafter\def\csname hc@stop@656\endcsname{}
\DeclareUnicodeCharacter{FF0C}{\HanText{656}{65292}{FF0C}}
\expandafter\def\csname hc@stop@657\endcsname{}
\DeclareUnicodeCharacter{FF1F}{\HanText{657}{65311}{FF1F}}
\makeatother
\setlist{topsep=.3em,itemsep=.25em,parsep=0pt,leftmargin=2em}
\newtheoremstyle{zht}{.65em}{.5em}{\normalfont}{}{\bfseries\color{ink}}{}{.8em}{}
\theoremstyle{zht}
\newtheorem{lemma}{引理}[section]
\newtheorem{prop}[lemma]{命题}
\newtheorem{example}[lemma]{例}
\newtheorem*{thmA}{定理 A}
\newtheorem*{thmB}{定理 B}
\newtheorem*{thmC}{定理 C}
\newtheorem*{thmCount}{定理 E$'$}
\newtheorem*{thmD}{推论 D}
\newtheorem*{thmE}{定理 E}
\newtheorem*{thmF}{补充定理 F}
\newtheorem*{thmG}{补充定理 G}
\newtheorem*{thmH}{补充定理 H}

\numberwithin{equation}{section}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\NN}{\mathbb N}
\newcommand{\bbone}{\mathbf 1}
\newcommand{\ol}[1]{\overline{#1}}
\newcommand{\calP}{\mathcal P}
\newcommand{\calC}{\mathcal C}
\newcommand{\calI}{\mathcal I}

\newcommand{\sqn}[1]{\lVert #1\rVert_2^2}
\newcommand{\var}{\operatorname{Var}}
\newcommand{\uh}{\widehat U}
\newcommand{\eN}{\mathrm e_N}
\newcommand{\dd}{\mathop{}\!\mathrm d}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\toclink}[2]{\hyperref[#1]{#2}}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\color{link}解析数论\quad $\cdot$ \quad 预印本 v1\quad $\cdot$ \quad 2026 年 12 月 31 日}\par
\vspace{1.1em}
{\LARGE\bfseries\color{ink}乘性函数的近似倍率对称性\\[.22em]与特征逼近的精确极值\par}
\vspace{.6em}
{\large Approximate dilation symmetry of multiplicative functions\\
and sharp approximation by Dirichlet characters\par}
\vspace{1.05em}
{\large\bfseries 李惠民}\par
\vspace{.25em}
安徽大学数学科学学院\quad
\href{mailto:A02314011@stu.ahu.edu.cn}{\texttt{A02314011@stu.ahu.edu.cn}}
\end{center}
\medskip

\noindent\textbf{摘要}\quad
设 $0<c<1$ 固定，$N$ 的最小素因子大于 $N^c$。对普通乘性函数的加法 Fourier 和，在每个素数倍率 $p\le N^c$ 下允许独立选择比较相位。
当归一均方误差均不超过 $1/M$ 时，圆值函数在单位群上到某个 Dirichlet 特征常数倍的均方距离为 $O_c(1/M)$。
对固定的 $d$ 次单位根值域，若 $M\ge C_{c,d}N^{1-c/2}\sqrt{\log N}$，则到最近特征的单位分歧数的最大值为
\[
 T=\left\lfloor\frac{N}{8M\sin^2(\pi/d)}\right\rfloor .
\]
若 $N$ 为素数，且 $d\le4$ 或 $c\le1/2$，则在此范围内均匀抽取通过检验的不同函数表，以趋于一的概率恰有 $T$ 处分歧，且全在大于 $N/2$ 的素数处。本文还计算两种失败概率的首项。
在素数模数上，取 $c=2/5$ 和 $2\le L=o(\sqrt{\pi(N^{2/5})})$。限用至多 $L$ 个精确赋值层时，最小覆盖代价除以 $N^{2/5}$ 的下、上极限分别为 $1/2$ 和 $1$。

\medskip
\noindent\textbf{Abstract.}\quad
Fix $0<c<1$ and assume that the least prime factor of $N$ exceeds $N^c$.
We test the additive Fourier transform of a multiplicative function under every prime dilation $p\le N^c$, allowing a separate phase for each prime.
If each normalized mean-square defect is at most $1/M$, a circle-valued function agrees on the units with a scalar multiple of a Dirichlet character up to mean-square error $O_c(1/M)$.
For fixed $d$ and values in the $d$th roots of unity, the maximum distance to a nearest character, counted in disagreements on the units, is $T=\lfloor N/(8M\sin^2(\pi/d))\rfloor$ when $M\ge C_{c,d}N^{1-c/2}\sqrt{\log N}$.
For prime $N$ in this range, if $d\le4$ or $c\le1/2$, a uniformly chosen admissible table has exactly $T$ disagreements, all at primes above $N/2$, with probability tending to one. We determine the leading terms of two failure probabilities.
For $c=2/5$, restrict the cutoff problem to at most $L$ exact valuation classes, with $2\le L=o(\sqrt{\pi(N^{2/5})})$. The minimum cost divided by $N^{2/5}$ has lower and upper limits $1/2$ and $1$ along the primes.

\medskip
\noindent\textbf{关键词}\quad 乘性函数，Dirichlet 特征，Gauss 和，极值问题，计数渐近
\par\smallskip
\clearpage

\Needspace{6\baselineskip}
\section{问题及主要结论}\label{sec:main}
取整数 $N\ge3$，记 $X=N-1$，$U=(\ZZ/N\ZZ)^\times$，$u=|U|=\varphi(N)$。
用 $[1,X]$ 中的整数代表单位。记 $\uh$ 为 $U$ 的全部复特征，延拓到非单位时都取零。
$\bbone_N$ 表示主特征。设 $f:\NN\to S^1$ 满足
\[
 f(ab)=f(a)f(b)\qquad ((a,b)=1).
\]
除明确固定的参数外，函数表、比较相位和测试数据均可随 $N$ 改变。置 $F(0)=0$，$F(n)=f(n)$ 于 $1\le n\le X$，并按模 $N$ 周期延拓 $F$。
令 $\eN(t)=\exp(2\pi i t/N)$，定义
\begin{equation}\label{eq:test}
 S(a)=\sum_{n=1}^{X} f(n)\eN(an),\qquad
 Q_p(z)=\frac1{N^2}\sum_{a\bmod N}|S(ap)-zS(a)|^2,\qquad z\in S^1 .
\end{equation}
比较相位 $z_p$ 可逐个素数独立选取。严格区分 $f(p)$ 与 $z_p$。

\Needspace{6\baselineskip}
\subsection{从近似对称到分歧位置}
若 $N$ 为素数且 $f$ 在 $[1,N-1]$ 上就是特征 $\chi$，则换元给出
$S(ap)=\ol{\chi(p)}S(a)$。反过来，若只有小素数倍率近似满足此式，能够恢复多少个函数值？
本文先估计与最近特征的距离，再求这个距离可能达到的最大值，最后在所有通过检验的函数表中计数。
逐项检验中的相位可以因素数而异。即使给定 $f$，也不预先令 $z_p=f(p)$。

Mangerel \cite[定理 1.1，式 (4)]{M} 考虑充分大的素数 $N$、实符号值乘性函数及实符号比较相位。
在共同范围 $1/4<c<1,\ 1\le M\le N$ 内，他的条件除以 $N$ 后正是
$\max_{p\le N^c}Q_p(z_p)\le 1/M$，结论给出 $O_c(N/\sqrt M)$ 个分歧。
该文定理 1.3(a) 以 $O(N/M)$ 级逼近为前提，1.3(b) 另有无零条件及例外素数条件。
本文推论 D 在上述共同范围给出 $O_c(N/M)$，并允许任意固定 $0<c<1$。

对 \cite[Remark 4 及脚注 3]{M} 提出的推广，本文分别处理圆值、有限阶与合数。
圆值结论保留整体相位，合数结论在单位群上计数。全频率检验本身会排除有小素因子的模数。
第~\ref{sec:scope} 节给出边界例子，对照 The Clankers \cite{TC} 的定理 7.3，并求出禁用反射模式的总出现次数在高精度下的精确上限。

\Needspace{6\baselineskip}
\subsection{平均检验}
以下 $\log$ 表示自然对数，$\log_2$ 表示以 2 为底的对数。记 $P^-(n)$ 为最小素因子，$P^-(1)=+\infty$。
固定
\[
 0<\beta\le c<1,\qquad B_0>0,\qquad P^-(N)>N^c.
\]
最后一项是对模数的条件，素数 $N$ 自动满足。设
\begin{equation}\label{eq:pool}
 N^\beta\le Y\le N^c,\quad
 \calP\subset\{p\text{ 素数}:p\le Y\},\quad
 P=|\calP|\ge\frac{Y}{(\log N)^{B_0}},\quad
 \frac1P\sum_{p\in\calP}Q_p(z_p)\le\varepsilon.
\end{equation}
定理 A、B 中 $N$ 充分大，隐常数和充分大门槛允许依赖 $\beta,c,B_0$，有限阶结论另允许依赖 $d$。
对有限非空集合 $D$，$\EE_D$ 和 $\PP_D$ 指均匀平均和概率，$\var_D b=\EE_D|b-\EE_D b|^2$。

\Needspace{4\baselineskip}
\begin{thmA}[圆值逼近]\label{thm:a}
在 \eqref{eq:pool} 下，存在 $\chi\in\uh$ 和 $\omega\in S^1$，使得
\begin{equation}\label{eq:a}
 \EE_{n\in U}|f(n)-\omega\chi(n)|^2\ll\varepsilon .
\end{equation}
若 $\varepsilon$ 足够小，则该特征是唯一满足 $|\EE_U f\bar\chi|^2>1/2$ 者，且对每个 $p\in\calP$ 有
$|z_p-\ol{\chi(p)}|^2\ll Q_p(z_p)$。
\end{thmA}

以下 $d\ge2$ 为整数。令 $\mu_d=\{z:z^d=1\}$。置 $g_d=4\sin^2(\pi/d)$。为每个 $\chi\in\uh$ 定义
\[
 h_\chi=\#\{n\in U:f(n)\ne\chi(n)\},\qquad
 b_\chi=\sum_{\substack{p<N,\ p\nmid N\\ f(p)\ne\chi(p)}}\frac1p .
\]
\Needspace{4\baselineskip}
\begin{thmB}[固定阶逼近]\label{thm:b}
在 \eqref{eq:pool} 下，设 $d\ge2$ 固定，$f$ 取值于 $\mu_d$。
若 $\varepsilon$ 足够小，则定理 A 中的 $\chi$ 满足
\begin{equation}\label{eq:b}
 \chi^d=\bbone_N,\qquad \frac{h_\chi}{u}+b_\chi\ll_d\varepsilon .
\end{equation}
若另有 $\max_{p\in\calP}Q_p(z_p)\le\varepsilon$ 且所有 $z_p\in\mu_d$，则每个 $p\in\calP$ 都有 $z_p=\ol{\chi(p)}$。
\end{thmB}
平均检验本身不能迫使所有比较相位正确。取 $f=1$，只改变一个比较相位，平均误差仍可趋零。

为容许阶数变化，对在单位上定义的函数 $v$ 记
\[
 B(v)=\sum_{\substack{q=p^a\le X,\ a\ge1\\ p\nmid N,\ v(q)\ne1}}\frac1q .
\]
这里 $p$ 遍历素数，$p$ 与 $p^2$ 的分歧分别计入。
\Needspace{4\baselineskip}
\begin{thmC}[阶数一致的估计]\label{thm:c}
在 \eqref{eq:pool} 下，允许 $d=d(N)\ge2$。若 $f$ 取值于 $\mu_d$ 且
$\varepsilon/g_d$ 充分小，则定理 A 选出的 $\chi$ 满足
\begin{equation}\label{eq:uniform}
 \chi^d=\bbone_N,\qquad h_\chi/u+B(f\bar\chi)\ll_{\beta,c,B_0}\varepsilon/g_d.
\end{equation}
充分大和充分小的门槛均只依赖 $\beta,c,B_0$。
\end{thmC}
定理 B 的计数部分是定理 C 的固定阶情形。常数中根间距的作用见第~\ref{sec:scope} 节。
附录~\ref{sec:uniform} 另给出任意固定有限值集的结论。

\Needspace{6\baselineskip}
\subsection{全体小素数的逐项检验}
固定 $0<c<1$，$M>0$ 为实数。称 $(f,(z_p))$ 满足全检验，若
\begin{equation}\label{eq:full}
 \max_{p\le N^c}Q_p(z_p)\le 1/M .
\end{equation}
\Needspace{4\baselineskip}
\begin{thmD}[模数和非单位修正]\label{thm:d}
对充分大的任意整数 $N$，若 \eqref{eq:full} 成立且 $M>2$，则 $P^-(N)>N^c$。
定理 A 的单位均方误差为 $O_c(1/M)$。
当 $f$ 取固定的 $d$ 次根且 $M\ge M_0(c,d)$ 时，存在 $\chi^d=\bbone_N$ 使
\begin{align}
 h_\chi/u+b_\chi &\ll_{c,d}1/M,\label{eq:d}\\
 \#\{1\le n<N:f(n)\ne\chi(n)\}
 &=N-1-\varphi(N)+h_\chi .\label{eq:nonunit}
\end{align}
若比较相位也在 $\mu_d$ 中，则所有被测素数上 $z_p=\ol{\chi(p)}$。
\end{thmD}

仅对整数错数的上界，可以用 $h_\chi\le u$ 将范围扩到 $M\ge1$，此时不要求相位相容或素数倒数和的结论。
$c\ge1/2$ 时，全检验与 $M>2$ 排除了所有合数。

\Needspace{6\baselineskip}
\subsection{极值问题}
除特别说明外固定 $d\ge2$。令 $\mathfrak F_d(N,M,c)$ 为满足 \eqref{eq:full} 的全部数据 $(f,z)$ 的集合，
其中 $f:\NN\to\mu_d$ 乘性，$z=(z_p)_{p\le N^c}$ 为单位圆上的比较相位。记
\[
 A_d=2g_d,\qquad
 \mathcal H_d(N,M,c)=\max_{(f,z)\in\mathfrak F_d(N,M,c)}\min_{\chi\in\uh} h_\chi .
\]
内层最小化遍历全部模 $N$ 特征。外层只涉及有限张函数表的可行性，当 $P^-(N)>N^c$ 时常函数提供可行样本。
\Needspace{4\baselineskip}
\begin{thmE}[高精度极值]\label{thm:e}
对充分大的 $N$，若 $P^-(N)>N^c$ 且
$M\ge C_{c,d}N^{1-c/2}\sqrt{\log N}$，其中 $C_{c,d}$ 充分大，则
\begin{equation}\label{eq:exact}
 \boxed{\displaystyle \mathcal H_d(N,M,c)=\floor{\frac{N}{A_d M}}.}
\end{equation}
全表分歧数的相应极值为 $N-1-\varphi(N)+\mathcal H_d(N,M,c)$。
\end{thmE}
取等构造可同时满足完全乘性和 $z_p=1$。附录 A、B 分别改进充分范围和失败范围。附录 C 在充分大的素数模数上给出精确临界值的有限表达式，最优渐近阶仍待确定。

\Needspace{6\baselineskip}
\subsection{计数与集中}
以下 $N$ 沿素数趋于无穷。只对 $[1,N-1]$ 上不同的表 $(f(1),\ldots,f(N-1))$ 计数。
每张表须有普通乘性延拓到 $\mu_d$，并存在满足 \eqref{eq:full} 的比较相位。
所有这样的表等权，延拓的数目与相位的选择均不影响权重。

固定 $0<c<1$、整数 $k\ge1$ 和 $\lambda>0$，允许 $d=d(N)\ge2$。记
\[
 P=\pi(N^c),\quad L(k)=\pi(\min\{N^c,N^{1/k}\}),\quad
 t=\frac{N}{A_dM},\quad T=\lfloor t\rfloor .
\]
令 $R$ 为满足 $\sqrt X<q=p^a\le X$ 且
$\lfloor X/q\rfloor-\lfloor X/(pq)\rfloor=1$ 的素数幂数目。
故 $R$ 计入所有大于 $N/2$ 的素数，还计入一部分高次幂。
令 $m_d=\gcd(d,N-1)$，$r_2=1$，$d>2$ 时 $r_d=2$。

\Needspace{4\baselineskip}
\begin{thmCount}[可行表的典型分歧]\label{thm:count}
设
\begin{equation}\label{eq:countpool}
 0<t\le\frac{L(k)^{k/(k+1)}}{1+\lambda},
 \qquad d\le4\quad\text{或}\quad T^2P=o(R),
\end{equation}
其中第一项对所有阶数都要求，第二项的稀疏条件只需在 $d>4$ 的子列上检验。
令 $H=\min_{\chi\in\uh}h_\chi$，令 $G$ 表示 $H=T$ 且全部分歧点都是大于 $N/2$ 的素数。
则 $\max H=T$，每张可行表有唯一最近特征，且
\[
 \#\{\text{可行表}\}\sim m_dr_d^T\binom RT,\qquad
 R\sim\frac{N}{2\log N},\qquad \PP(G)\longrightarrow1 .
\]
在 $T\ge1$ 的子列上，写 $\theta=t-T$，并置
\[
 \lambda_*=
 \begin{cases}
  1/2,&d=4,\\
  1,&d=5,\ \theta\ge(\sqrt5-1)/2,\\
  0,&\text{其余情形}.
 \end{cases}
\]
则
\begin{align*}
 \PP(H<T)&\sim \frac{T\{1+\lambda_*(T-1)\}}{r_d(R-T+1)},\\
 \PP(G^{\mathrm c})&\sim (4-2\sqrt2)\frac{T}{\sqrt{N-1}}.
\end{align*}
当 $T=0$ 时两项失败概率均为零。
\end{thmCount}
后一事件还包括达到极值却在某个合数处出现分歧的表。其首项来自平方层。
取 $k=1$ 和固定 $d$，增大定理 E 中的常数即可使第一项条件成立。
此时 $T^2P/R\ll_{c,d}N^{2c-1}/\log N$，所以 $c\le1/2$ 时对每个固定 $d$ 均可应用。
附录~\ref{sec:count} 还给出 $d\le4$ 的精确生成函数及另一适用区间。

\Needspace{6\baselineskip}
\subsection{精度门槛与证明思路}
对素数模数，沿实参数 $t$ 从零起增加，何时第一次出现 $H>T$ 的表？
当 $c<1/2$ 时，定理 H 把这个临界代价化成有限的覆盖问题。
候选集合由若干精确赋值层 $\{n\le X:q^a\parallel n\}$ 组成，其中 $q$ 是素数且 $q^a>\sqrt X$。
集合 $S$ 必须在每个被测倍率下与自身有重合，$0<|S|\le\sqrt X$。
代价为 $|S|$ 减去各倍率中最小的重合数，最小代价记为 $R_0$。
若只准使用至多 $L$ 层，则相应最小值记为 $R_{\le L}$。

当 $c=2/5$ 时，命题 \ref{prop:wedges}、\ref{prop:layers}、\ref{prop:osc} 给出
\[
 R_0\ge(2^{1/3}-o(1))P^{2/3},\qquad
 \liminf_{N\ {\rm prime}}\frac{R_{\le L}}{N^{2/5}}=\frac12,\qquad
 \limsup_{N\ {\rm prime}}\frac{R_{\le L}}{N^{2/5}}=1
\]
其中两项极限要求 $2\le L=o(\sqrt P)$。不限制层数时，构造仍给出
$\liminf R_0/N^{2/5}\le1/2$，其增长阶尚未确定。

\paragraph{证明路线}
第~\ref{sec:fourier} 节把误差写成特征系数的加权和，先留下至多对数幂个候选。
第~\ref{sec:sieve}、\ref{sec:concentrate} 节用带互素限制的整数乘积把候选分开。
第~\ref{sec:roots} 节比较两种步长以去掉整体相位。
第~\ref{sec:exact} 节寻找一个使分歧集与其像不交的倍率，此时每个分歧点贡献两条边。
附录~\ref{sec:cut} 另给出临界区内较短的证明。附录~\ref{sec:count} 再按分歧素数幂计数，得到定理 E$'$。

\Needspace{6\baselineskip}
\section{从频域误差到候选特征}\label{sec:fourier}

\Needspace{4\baselineskip}
\begin{lemma}[换元与单位投影]\label{lem:unit}
若 $p\mid N$，则对任意 $z\in S^1$ 有 $Q_p(z)\ge1-1/p$。
若 $p\nmid N$，令 $a_\chi=\EE_{n\in U} f(n)\ol{\chi(n)}$，则
\begin{equation}\label{eq:fourier}
 \sum_{\chi\in\uh}|a_\chi|^2=1,\qquad
 \sum_{\chi\in\uh}|a_\chi|^2|\ol{\chi(p)}-z|^2\le\frac Nu Q_p(z).
\end{equation}
\end{lemma}
\begin{proof}
定义 $G_p(y)=\sum_{px\equiv y\bmod N}F(x)$，其中 $x$ 遍历模 $N$ 的剩余类。
其加法 Fourier 和为 $S(ap)$。由 Parseval，
\[
 Q_p(z)=\frac1N\sum_{y\bmod N}|G_p(y)-zF(y)|^2 .
\]
若 $p\mid N$，则每个 $p\nmid y$ 的位置都有 $G_p(y)=0$，从而得到下界。
若 $p\nmid N$，换元 $y=px$ 得
\begin{equation}\label{eq:perm}
 NQ_p(z)=\sum_{x\bmod N}|F(x)-zF(px)|^2.
\end{equation}
只保留 $x\in U$ 的非负项。用单位群的正交分解 $f=\sum_\chi a_\chi\chi$ 和
$|1-z\chi(p)|=|\ol{\chi(p)}-z|$ 即得 \eqref{eq:fourier}。
\end{proof}

在 $P^-(N)>N^c$ 下，$N$ 的素因子个数按重数计小于 $1/c$。因此
\begin{equation}\label{eq:unitdensity}
 \tau(N)\le 2^{1/c},\qquad
 \sigma_N=\sum_{p\mid N}\frac1p=O_c(N^{-c}),\qquad
 V=\frac uN\ge1-\sigma_N.
\end{equation}
这里 $\tau$ 是正约数个数函数。任一长 $H$ 的区间中的单位数由容斥等于
$HV+O_c(1)$。式 \eqref{eq:fourier} 中的 $1/V$ 是乘法因子，因而即使 $\varepsilon$ 远小于 $N^{-c}$，也无须增添 $N^{-c}$ 的误差。

\Needspace{4\baselineskip}
\begin{lemma}[候选数]\label{lem:candidates}
对满足 \eqref{eq:pool} 的数据，定义
\[
 \calC=\left\{\chi\in\uh:\Re\sum_{p\in\calP}z_p\chi(p)\ge P/2\right\},
 \quad K=|\calC|,\quad E=\sum_{\chi\notin\calC}|a_\chi|^2.
\]
则 $E\le\varepsilon/V$，且 $K\le(\log N)^{O_{\beta,B_0}(1)}$。
\end{lemma}
\begin{proof}
对 $\chi\notin\calC$，$|\ol{\chi(p)}-z_p|^2$ 的素数平均大于 1。平均 \eqref{eq:fourier} 得第一式。
令 $m=\lceil\log N/\log Y\rceil$。
展开 $(\sum_{p\in\calP}z_p\chi(p))^m$，将有序乘积按其模 $N$ 的剩余类 $r$ 合并，记相应系数为 $b_r$。所有乘积都是单位。
每个整数至多有 $m!$ 种有序分解，每类至多有 $1+Y^m/N$ 个正整数，故
\[
 \sum_r|b_r|\le P^m,\qquad \max_r|b_r|\le m!(1+Y^m/N).
\]
单位群特征正交给出
\[
 K(P/2)^{2m}\le u\sum_r|b_r|^2\le (N+Y^m)m!\,P^m.
\]
因 $Y^m\ge N$ 且 $m\le\lceil1/\beta\rceil$，遂有
$K\le2\cdot 4^m m!(Y/P)^m$，得证。
\end{proof}

\Needspace{6\baselineskip}
\section{带互素限制的下筛估计}\label{sec:sieve}

以下使用素数定理、Mertens 估计 \cite{Ford} 和 Burgess 特征和界 \cite{Bur,Vos}。
所需的素数估计为
\begin{equation}\label{eq:mertens}
 \pi(x)\sim\frac{x}{\log x},\qquad
 \sum_{p\le x}\frac1p=\log\log x+C+o(1),\qquad
 \prod_{p\le x}(1-1/p)\asymp\frac1{\log x}.
\end{equation}
对任意导子 $q$ 的本原非主特征 $\psi$，Burgess 界的 $r=2$ 版本为
\[
 \left|\sum_{A<n\le A+H}\psi(n)\right|\ll_\nu H^{1/2}q^{3/16+\nu}
 \qquad (H\ge1,\ \nu>0).
\]
长度超过 $q$ 时可去掉完整周期。若模 $N$ 非主特征 $\xi$ 由 $\psi$ 诱导，展开
$\xi(n)=\psi(n)\bbone_{(n,N)=1}$，则
\[
 \sum_{A<n\le A+H}\xi(n)=
 \sum_{l\mid N}\mu(l)\psi(l)\sum_{A/l<m\le(A+H)/l}\psi(m),
\]
其中 $\mu$ 为 Möbius 函数。短于一个整数的区间平凡估计即可。由 \eqref{eq:unitdensity}，取 $\nu=1/80$ 得
\begin{equation}\label{eq:burgess}
 \left|\sum_{A<n\le A+H}\xi(n)\right|\ll_c H^{1/2}N^{1/5}\qquad(H\ge1).
\end{equation}
下文只用此式，既适用于两个不同特征之商，也适用于非本原商。

下两节中 $T$ 仅表示筛选区间的长度。记 $J=\log_2N$，$L_j=[2^j,2^{j+1})$，$I_j=[2^j,2^{j+2})$，区间内只取整数。
先取 $0.41J\le j\le0.44J$ 的整数 $j$，并令
\[
 D=2^{j+2},\qquad T=\floor{X/D},\qquad U_j=I_j\cap U.
\]
此时 $N^{0.56}\ll T\ll N^{0.59}$，$T D\asymp N$，$|U_j|\asymp D$。

\Needspace{4\baselineskip}
\begin{lemma}[粗因子上的二次型]\label{lem:gram}
存在仅依赖 $c$ 的 $\alpha>0$，使对引理 \ref{lem:candidates} 的集合 $\calC$、任意 $a,b\in U_j$ 和任意复向量 $w=(w_\chi)_{\chi\in\calC}$，一致有
\begin{equation}\label{eq:gram}
 \sum_{\substack{t\le T,\ P^-(t)>N^\alpha\\ (t,Nab)=1}}
 \left|\sum_{\chi\in\calC}w_\chi\chi(t)\right|^2
 \gg_c \frac{T}{\log N}\sum_{\chi\in\calC}|w_\chi|^2.
\end{equation}
\end{lemma}
\begin{proof}
令 $R(t)=|\sum_{\calC}w_\chi\chi(t)|^2$。对 $l\le N^{1/100}$ 且 $(l,N)=1$，有
\begin{equation}\label{eq:divis}
 \sum_{\substack{t\le T\\l\mid t}}R(t)
 =\left(\frac{TV}{l}+O_c(N^{0.51})\right)\sqn{w}.
\end{equation}
事实上，对角项按区间内单位计数给出。写 $t=lv$，不同特征之商非主，由 \eqref{eq:burgess} 及
$(\sum|w_\chi|)^2\le K\sqn{w}$，非对角项的合计绝对值至多为
$O_c(K T^{1/2}N^{1/5})\sqn{w}$。
因 $T^{1/2}N^{1/5}\ll N^{0.495}$，引理 \ref{lem:candidates} 足以吸收 $K$。

下面构造逐点下筛权。取 $z=N^\alpha$，$\alpha<c$ 稍后固定。
将 $p\le z$ 按
$z^{2^{-i-1}}<p\le z^{2^{-i}}$ 分组，$i\ge0$，仅保留非空组。每组的素数倒数和由 \eqref{eq:mertens} 以同一常数 $C_1$ 控制。
令 $x_p=\bbone_{p\mid t}$，以 $e_{i,j}$ 记第 $i$ 组变量的 $j$ 次初等对称多项式，$e_{i,0}=1$。
固定正整数 $r$，写
\[
 U_i'=\sum_{j=0}^{2r+2i}(-1)^j e_{i,j},\quad
 D_i'=e_{i,2r+2i+1},\quad
 Z_i=\prod_{p\text{ 属于第 }i\text{ 组}}(1-x_p).
\]
交替容斥给出 $U_i'\ge Z_i\ge0$ 及 $U_i'-Z_i\le D_i'$。
逐项展开两个乘积之差，
\begin{equation}\label{eq:weight}
 W(t)=\prod_i U_i'-\sum_i D_i'\prod_{j\ne i}U_j'
       \le\prod_i Z_i=\bbone_{P^-(t)>z}.
\end{equation}
写 $W(t)=\sum_{l\mid t}\lambda_l$。
每个单项式对应一个平方自由积，各组互不相交，扣项有且只有一组越过偶数截点，故 $|\lambda_l|\le1$，且
\[
 l\le z^{\sum_{i\ge0}(2r+2i+1)2^{-i}}=z^{4r+6}
 \qquad(\lambda_l\ne0).
\]

为计算主项，暂令 $x_p$ 为独立变量，取 1 的概率为 $1/p$，其余取 0。
此时 $\EE U_i'\ge\EE Z_i\ge e^{-2C_1}$，同时
$\EE D_i'\le C_1^{2r+2i+1}/(2r+2i+1)!$。
先固定 $r$ 足够大，使 $\sum_i\EE D_i'/\EE U_i'\le1/2$，
再取 $\alpha=\min(c/2,1/(100(4r+6)))$。组间独立性给出
\[
 \sum_l\frac{\lambda_l}{l}
 =\prod_i\EE U_i'\left(1-\sum_i\frac{\EE D_i'}{\EE U_i'}\right)
 \ge\frac12\prod_{p\le z}(1-1/p)\gg\frac1{\log N}.
\]
独立模型只用于计算系数和。回到真实整数，因 $R(t)\ge0$，可乘 \eqref{eq:weight} 后求和。
所有筛因子都与 $N$ 互素。由 \eqref{eq:divis}，总误差为
$O_c(N^{0.52})\sqn{w}$，小于主项的固定小比例。
这就证明了 \eqref{eq:gram} 中只要求 $(t,N)=1$ 的版本，事实上 $R(t)$ 在非单位上为零。

最后删除 $(t,ab)>1$ 的项。只有 $ab$ 中大于 $N^\alpha$ 的素因子会造成删除，至多有 $2/\alpha$ 个。每个素因子最多删除 $TN^{-\alpha}$ 项，每项至多 $K\sqn{w}$。其合计与 $(T/\log N)\sqn{w}$ 相比只占 $O_c(K N^{-\alpha}\log N)=o(1)$。此处有界性对 $a,b$ 一致，后文才能对二者求和。
\end{proof}

\Needspace{6\baselineskip}
\section{谱质量集中到单个特征}\label{sec:concentrate}
在 $U$ 上令 $H=\sum_{\chi\in\calC}a_\chi\chi$，$r=f-H$，则 $\sum_U|r|^2=uE$。记
$B_\chi(a)=\ol{f(a)}\chi(a)$。
\Needspace{4\baselineskip}
\begin{lemma}[窗口平均]\label{lem:window}
对第 \ref{sec:sieve} 节给出的窗口有
\begin{equation}\label{eq:var}
 \frac1J\sum_{0.41J\le j\le0.44J}
 \sum_{\chi\in\calC}|a_\chi|^2\var_{U_j} B_\chi\ll E .
\end{equation}
\end{lemma}
\begin{proof}
若 $a,b\in U_j$，且 $t$ 满足 \eqref{eq:gram} 的限制，则 $at,bt<N$，并且
$(a,t)=(b,t)=1$。普通乘性给出
\[
 \sum_{\chi\in\calC}a_\chi\big(B_\chi(a)-B_\chi(b)\big)\chi(t)
 =-\ol{f(a)}r(at)+\ol{f(b)}r(bt).
\]
定义
\[
 C_j=|U_j|,\quad
 R_j=\sum_{a\in U_j}
 \sum_{\substack{t\le T,\ P^-(t)>N^\alpha\\(t,N)=1}} |r(at)|^2 .
\]
对每一对 $a,b$，先在左端用 \eqref{eq:gram}，再对 $a,b$ 求和。右端用平方三角不等式，仅撤掉 $(t,ab)=1$，保留粗因子限制。由两点差的方差公式，
\[
 \frac{T}{\log N}\,2C_j^2\sum_{\chi\in\calC}|a_\chi|^2\var_{U_j}B_\chi
 \ll 4C_jR_j .
\]
固定 $n=at<N$。它的大于 $N^\alpha$ 的素因子按重数计至多 $1/\alpha$ 个，故符合条件的约数 $t\mid n$ 至多 $2^{1/\alpha}$ 个。
给定 $t$ 后 $a=n/t$ 最多属于两个双格区间 $I_j$。于是 $\sum_jR_j\le 2^{1+1/\alpha}uE$。
用 $TC_j\asymp N$ 求和，再除以 $J$，即得 \eqref{eq:var}。这里 $\log N/J=\log 2$。
\end{proof}

\begin{proof}[定理 A 的证明]
先设 $\varepsilon$ 足够小，使 $W=1-E>1/2$。
任意两个不同的候选 $\chi,\psi$ 之商 $\xi=\chi\bar\psi$ 满足
\[
 |\EE_{U_j}\xi|\ll_c 2^{-j/2}N^{1/5}\ll_c N^{-0.005}.
\]
这是 \eqref{eq:burgess} 的直接推论，因为 $\xi$ 在非单位上为零。故 $\var_{U_j}\xi\ge1/2$。
另一方面 $B_\chi\ol{B_\psi}=\xi$，对两个独立均匀样本的差取均方得
\[
 \var_{U_j}\xi\le 2\var_{U_j} B_\chi+2\var_{U_j} B_\psi .
\]
令 $\mu_\chi=|a_\chi|^2/W$。以 $\mu_\chi\mu_\psi$ 乘上式后求和。
共有 $\asymp J$ 个窗口。由引理 \ref{lem:window}，
\[
 1-\max_{\chi\in\calC}\mu_\chi
 \le 1-\sum_{\chi\in\calC}\mu_\chi^2\ll E/W .
\]
故有一枚 $\chi$ 满足 $e:=1-|a_\chi|^2\ll E\ll\varepsilon$。
取 $\omega=a_\chi/|a_\chi|$，则
$\EE_U|f-\omega\chi|^2=2(1-|a_\chi|)\le2e$。
这一枚的平方质量大于 $1/2$，在完整谱中唯一。由 \eqref{eq:fourier} 取这一项即得比较相位估计。
当 $\varepsilon$ 大于固定阈值时，\eqref{eq:a} 由平凡上界 4 得到。
\end{proof}

\Needspace{6\baselineskip}
\section{从局部众数恢复整体相位}\label{sec:roots}
本节以同一个计数论证证明定理 B、C 及推论 D。先保留 $P^-(N)>N^c$，
暂不限制值域的阶。设 $v$ 在所有与 $N$ 互素的正整数上取单位圆值，对互素因子满足乘积公式。
下文在 $[1,X]$ 中按整数相乘，未把 $v$ 视为单位群的同态。
取 $v$ 在 $U$ 上的众数 $s$，记 $\eta=\PP_U(v\ne s)$，$h=\#\{n\in U:v(n)\ne1\}$。

\Needspace{4\baselineskip}
\begin{prop}[众数与素数幂]\label{prop:atom}
存在只依赖 $c$ 的 $\eta_0>0$ 和 $N_0$，当 $N\ge N_0$ 且 $\eta\le\eta_0$ 时，
\[
 s=1,\qquad h=u\eta,\qquad h/X\le B(v)\le 8h/X .
\]
\end{prop}
难点在于普通乘性只允许对互素因子拆分。先用大素数将不同区间的样本送到同一张表中，
再比较两个步长的平移。这样得到的公共相位足以控制有误的素数，最后可对各个素数幂分别计数。

\Needspace{6\baselineskip}
\subsection{从全区间到对数窗口}
令
\[
 \calI=[J/200,99J/100]\cap\ZZ,\qquad \rho=\frac1{32}.
\]
仍记 $U_j=I_j\cap U$。取 $s_j$ 为 $v$ 在 $U_j$ 上的众数，
$\eta_j=\PP_{a\in U_j}(v(a)\ne s_j)$。

\Needspace{4\baselineskip}
\begin{lemma}[局部分歧]\label{lem:adjacent}
有
\begin{equation}\label{eq:local}
 \sum_{j\in\calI}\eta_j+
 \sum_{j,j+1\in\calI}\bbone_{s_j\ne s_{j+1}}\ll_c J\eta .
\end{equation}
\end{lemma}
\begin{proof}
对每个 $j$，在 $[N/(16\cdot 2^j),N/(8\cdot 2^j)]$ 取不整除 $N$ 的素数，记其集合为 $\mathcal R_j$。
给定 $a,b\in U_j$，再剔除整除 $ab$ 的素数。
因区间下端至少为 $N^{1/100}/16$，剔除数量有界。由素数定理，保留的素数有 $\gg_c N/(2^j\log N)$ 枚，对全部 $j\in\calI$ 一致。
对每枚保留的 $p$ 都有 $ap,bp<N$。若 $v(a)\ne v(b)$，则 $v(ap)\ne v(bp)$，至少一者不等于 $s$。
对 $a,b,p$ 计数，将右端的和放宽到 $p\in\mathcal R_j$，得
\[
 \frac{N|U_j|^2}{2^j\log N}\eta_j
 \ll_c |U_j|\sum_{\substack{a\in U_j\\p\in\mathcal R_j}}\bbone_{v(ap)\ne s}.
\]
这里对任意离散分布 $(p_i)$ 使用了 $1-\max_i p_i\le 1-\sum_i p_i^2$。
因 $|U_j|\asymp2^j$，右端的双和只需乘 $O_c(\log N/N)$ 即可控制 $\eta_j$。
固定 $n=ap<N$ 至多有常数个 $\ge N^{1/100}/16$ 的素因子，每个 $a=n/p$ 至多落入两个窗口。求和得 $\sum\eta_j\ll_c J\eta$。
若 $s_j\ne s_{j+1}$，公共部分的每个点至少在一窗中偏离众数。公共部分在两窗中均占固定正比例，遂得第二项。
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[跨窗口的同一相位]\label{lem:transfer}
若 $\eta$ 充分小，存在 $s_*\in S^1$ 使
\begin{equation}\label{eq:common}
 \sum_{j\in\calI}\PP_{n\in U_j}(v(n)\ne s_*)\ll_c J\eta .
\end{equation}
\end{lemma}
\begin{proof}
记 $\mathcal P_k=\{p\in L_k:p\text{ 为素数},\ p\nmid N\}$。先证明
\begin{equation}\label{eq:edge}
 \sum_{\substack{k\ge\rho J\\ j,j+k\in\calI}}
 \ \sum_{p\in\mathcal P_k}\frac{\bbone_{v(p)s_j\ne s_{j+k}}}{p}
 \ll_c J\eta .
\end{equation}
在 $n\in L_j\cap U$ 中只取 $p\nmid n$，样本数 $\gg_c 2^j$，这是由
\eqref{eq:unitdensity} 与区间倍数计数得到的。此时 $pn\in U_{j+k}$ 且 $v(pn)=v(p)v(n)$。
若左侧的相位关系失败，则 $v(n)\ne s_j$ 或 $v(pn)\ne s_{j+k}$。
对第一项，固定 $j$ 以后全部素数的倒数和由 \eqref{eq:mertens} 控制在 $O(1)$ 内，故总贡献 $\ll_c\sum_j\eta_j$。
对第二项按 $\ell=j+k$ 和 $y=pn$ 合并。每次计入的权重 $\ll_c 1/(p2^j)\ll_c 2^{-\ell}$，
同一个 $y<N$ 只有至多 $1/\rho$ 个 $\ge N^\rho$ 的素因子，固定 $p,\ell$ 就确定了 $k,j,n$。故第二项 $\ll_c\sum_\ell\eta_\ell$。
引理 \ref{lem:adjacent} 给出 \eqref{eq:edge}。

对每个整数 $J/16\le k\le J/8$，从 $\mathcal P_k$ 中选取素数 $p_k$，使
\[
 e_k=\#\{j:j,j+k\in\calI,\ s_{j+k}\ne a_k s_j\},\quad a_k=v(p_k)
\]
最小。由素数定理及 \eqref{eq:unitdensity}，有 $\sum_{p\in\mathcal P_k}1/p\gg1/J$。故由 \eqref{eq:edge} 得 $\sum_k e_k\ll_c J^2\eta$。
令 $R=\floor{J/64}$。对每个整数 $0\le t\le R$，从 $J/16\le k\le 3J/32$
中选取使 $e_k+e_{k+t}\ll_c J\eta$ 的 $k$，这是对正比例个选择求平均的结果。置 $r_t=a_{k+t}/a_k$。
于是
\begin{equation}\label{eq:diffsteps}
 \#\{j:j,j+t\in\calI,\ s_{j+t}\ne r_t s_j\}\ll_c J\eta
 \qquad(0\le t\le R).
\end{equation}
事实上，若 $j+k+t\in\calI$，就比较从 $j,j+t$ 到这个共同终点的两条边。
否则 $j-k\in\calI$，可比较从该共同起点到 $j,j+t$ 的两条边。
这两个选择覆盖所有 $j$，因为 $2k+t$ 小于窗口下标跨度。每种比较至多舍去 $e_k+e_{k+t}$ 个下标。

固定 $0\le t<R$，在 $j,j+t,j+t+1\in\calI$ 中排除 \eqref{eq:diffsteps}
对 $t$ 和 $t+1$ 的例外，再排除 $s_{j+t}\ne s_{j+t+1}$ 的例外。由 \eqref{eq:local}，
损失至多 $O_c(J\eta)$，把 $\eta_0$ 取得充分小即有剩余样本，故 $r_t=r_{t+1}$。
每次可取不同的 $j$，不需要一份样本同时通过所有 $t$。因 $r_0=1$，所有 $r_t=1$。
任意距离 $l$ 可以写成至多 $O(1)$ 个 $R$ 及一个余数的和。
对固定 $l$，逐次平移 \eqref{eq:diffsteps} 得到至多 $O_c(J\eta)$ 个不相等的端点对。
再对 $l$ 求和，所有下标对中众数不同的至多 $O_c(J^2\eta)$ 对。固定一个分歧数最少的下标，取该窗的众数为 $s_*$。结合 \eqref{eq:local} 得
\eqref{eq:common}。
\end{proof}

\Needspace{6\baselineskip}
\subsection{统一的前缀计数}
记 $\mathcal B=\{p<N:p\nmid N,\ v(p)\ne1\}$。
下一引理只需要固定的数值上界，不要求误差随 $N$ 以任何特定速率衰减。

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:prefix}
若 $N$ 充分大且 $\eta$ 足够小，则对每个整数 $1\le L\le X$，至少 $L/4$ 个 $m\le L$ 同时满足
\[
 (m,N)=1,\quad m\text{ 平方自由},\quad p\nmid m\ \ (p\in\mathcal B).
\]
\end{lemma}
\begin{proof}
先证
\begin{equation}\label{eq:smallb}
 \sum_{\substack{p\in\mathcal B\\ p\le N^{19/20}}}\frac1p<\frac1{100}.
\end{equation}
反之，逐个选取其中的素数，直到集合 $S$ 满足
$1/100\le b=\sum_{p\in S}1/p\le1/100+1/2$。
令 $\mathcal J=[J/100,J/50]\cap\ZZ$，在 $j\in\mathcal J$、$n\in L_j\cap U$ 上依次均匀平均。
对任意 $p\in S$，满足 $p\nmid n$ 的样本至少占固定正比例。
这些样本上 $v(pn)=v(p)v(n)\ne v(n)$，故 $n,pn$ 至少一处的值不同于 $s_*$。
又 $N^{1/100}\le pn<2N^{0.97}$，从而 $pn$ 所在的单格 $L_\ell$ 有 $\ell\in\calI$。
记 $D(y)=\bbone_{v(y)\ne s_*}$，$\omega_S(y)=\#\{p\in S:p\mid y\}$。用 $1/p$ 加权得
\begin{equation}\label{eq:smallprime}
 b\ll_c b\eta+\frac1J\sum_{\ell\in\calI}
                  \EE_{y\in L_\ell\cap U}\omega_S(y)D(y).
\end{equation}
确实，第一端由 \eqref{eq:common} 控制，单格在其双格中占固定比例。
第二端对 $y=pn\in L_\ell$，固定 $p,y$ 唯一确定 $n,j$，贡献权重至多常数乘 $1/(Jp2^j)\ll1/(J2^\ell)$。

每个 $y<N$ 至多有 $1000$ 个大于 $N^{1/1000}$ 的素因子。
较小的两个素数的积不超过 $N^{1/500}$，而单格长度 $\ge N^{1/200}$。
单格上单位的数量与长度同阶，因此按倍数计数后，小素因子计数的二阶矩对角部分 $\ll_c b$、非对角部分 $\ll_c b^2$。所以
$\EE_{L_\ell\cap U}\omega_S^2\ll_c1$。
由 Cauchy--Schwarz 和 \eqref{eq:common}，\eqref{eq:smallprime} 的第二项 $\ll_c\sqrt\eta$。
这与 $b\ge1/100$ 在 $\eta$ 足够小时矛盾，证明了 \eqref{eq:smallb}。

由 \eqref{eq:mertens}，剩余素数的倒数和至多
$\log(20/19)+o(1)<0.06$。另有 $\sigma_N<0.01$。
在任意前缀中，非平方自由数的比例至多 $\sum_{m\ge2}m^{-2}=\zeta(2)-1$。
舍去非单位和含 $\mathcal B$ 中素因子的数后，保留比例至少为
\[
 2-\zeta(2)-0.01-0.01-0.06>1/4 .
\]
这里仅用了 $\lfloor L/a\rfloor\le L/a$，也适用于 $L=1$。
\end{proof}

\begin{proof}[命题 \ref{prop:atom} 的证明]
引理 \ref{lem:prefix} 保留的 $m$ 全由互异、取值正确的素因子组成，故 $v(m)=1$。
取 $L=X$，若 $s\ne1$，则 $\eta\ge X/(4u)\ge1/4$，与 $\eta_0<1/4$ 矛盾。
所以 $s=1$，$h/u=\eta$。

对每个 $p\in\mathcal B$，取 $L=\lfloor X/p\rfloor$，将所有保留的 $m$ 映到 $pm$。
由 $p\nmid m$ 知 $v(pm)=v(p)\ne1$。
每个 $pm$ 恰有一个属于 $\mathcal B$ 的素因子，故不同 $p$ 所得的位置互不相交。于是
\begin{equation}\label{eq:disjoint}
 h\ge\frac14\sum_{p\in\mathcal B}\floor{X/p}
       \ge\frac X8\sum_{p\in\mathcal B}\frac1p .
\end{equation}
记 $b_1=\sum_{p\in\mathcal B}1/p$。上式给出 $b_1\le 8u\eta/X$。
为分别处理素数幂，再缩小 $\eta_0$ 并增大 $N_0$，使 $b_1+\sigma_N<1/100$。
对每个 $q=p^a\le X$ 且 $p\nmid N,\ v(q)\ne1$ 的素数幂，取 $L=\floor{X/q}$。在 $m\le L$ 中删除非单位、含错素因子者、
$p$ 的全部倍数以及含其他素数平方因子者。所删比例至多
\[
 b_1+\sigma_N+\frac1p+\sum_{\ell\ {\rm prime},\ \ell\ne p}\frac1{\ell^2}
 \le b_1+\sigma_N+\frac{\pi^2}8-\frac12<\frac34 .
\]
这里用 $\sum_{\ell\ {\rm prime}}\ell^{-2}\le1/4+\sum_{j\ge1}(2j+1)^{-2}=\pi^2/8-3/4$
和 $1/p-1/p^2\le1/4$。每个保留的 $m$ 满足 $v(qm)=v(q)\ne1$。
在 $qm$ 的标准素数幂分解中，唯一取值有误的整块就是 $q$，因此不同 $q$ 的像互不相交。
于是 $u\eta\ge\sum_q\floor{X/q}/4\ge X B(v)/8$。
反过来，每个错点的分解至少含一块错幂，按倍数取并得到 $u\eta\le X B(v)$。
\end{proof}
\Needspace{6\baselineskip}
\subsection{回到单位根值域}
\begin{proof}[定理 C 的证明]
取定理 A 给出的 $\chi,\omega$。由 $|z^d-w^d|\le d|z-w|$（$|z|=|w|=1$）及
$d^2g_d\le4\pi^2$ 得
\[
 \EE_U|1-\omega^d\chi^d|^2\ll d^2\varepsilon\ll\varepsilon/g_d .
\]
若 $\chi^d$ 非主，正交性使左边恰为 2，故当 $\varepsilon/g_d$ 充分小时 $\chi^d=\bbone_N$。
置 $v=f\bar\chi$，其在单位上的值属于 $\mu_d$。对独立均匀样本 $a,b\in U$，
\begin{equation}\label{eq:mode}
 \eta\le\PP(v(a)\ne v(b))\le\frac{\EE |v(a)-v(b)|^2}{g_d}
 =\frac{2(1-|a_\chi|^2)}{g_d}\ll\varepsilon/g_d .
\end{equation}
第一步用取值概率的平方和不超过最大概率。由命题 \ref{prop:atom} 和 $u\le X$ 得 \eqref{eq:uniform}。
\end{proof}

\begin{proof}[定理 B 与推论 D 的证明]
当 $d$ 固定时，$b_\chi\le B(f\bar\chi)$，故定理 C 给出 \eqref{eq:b}。
逐个检验下，若 $z_p^d=1$，则 $|z_p-\ol{\chi(p)}|^2$ 非零时至少为 $g_d$。
定理 A 的逐项界在 $\varepsilon$ 足够小时排除了这种可能。

最后若 \eqref{eq:full} 成立且 $M>2$，引理 \ref{lem:unit} 强制 $P^-(N)>N^c$。
由素数定理可取 $Y=N^c$，$\beta=c$，$B_0=2$ 和 $\varepsilon=1/M$，定理 A 遂可应用，$M$ 足够大时定理 B 也可应用。所有非单位处 $\chi(n)=0$ 而 $|f(n)|=1$，这证明了 \eqref{eq:nonunit}。
\end{proof}

\paragraph{允许少量未测素数}
在素数模数下，若 $p\le N^c$ 中未测素数的倒数和为 $o(1)$，其余素数均满足 $Q_p(z_p)\le\varepsilon$，则定理 A、B 仍给出同阶估计。
由 \eqref{eq:mertens}，$[N^{c/2},N^c]$ 上的已测素数倒数和为 $\log 2+o(1)$。
由大到小二分成 $O_c(\log N)$ 个区间，最末区间允许截短。必有一个右端点 $Y\in[N^{c/2},N^c]$ 的区间含 $\gg_c Y/\log N$ 枚已测素数。
取这些素数为 $\calP$，可在 \eqref{eq:pool} 中取 $\beta=c/2$、$B_0=2$。这只给出逼近估计，并不补出未测素数的指定比较相位。

\Needspace{6\baselineskip}
\section{精确极值及取等构造}\label{sec:exact}

本节允许任意模数，除非另有说明。设 $\calP$ 是非空的素数集合，所有 $p\in\calP$ 满足 $p<N$ 且 $p\nmid N$。
下一个引理对有限表成立，甚至无须假定 $f$ 乘性。

\Needspace{4\baselineskip}
\begin{lemma}[错点重合]\label{lem:overlap}
给定 $f$ 取值于 $\mu_d$，$\chi\in\uh$ 满足 $\chi^d=\bbone_N$。
在 $U$ 上记 $v=f\bar\chi$，$w=v-1$，
\[
 S=\{x\in U:w(x)\ne0\},\quad h=|S|,\quad W=\sum_U|w(x)|^2,\quad
 I_p=\#\{x\in S:px\bmod N\in S\}.
\]
若 $W\le u$，特别是若 $4h\le u$，则对任意 $z_p\in S^1$ 有
\begin{align}
 NQ_p(z_p)&\ge A_d(h-I_p),\label{eq:overlap}\\
 \sum_{p\in\calP}I_p&\le h(h-1).\label{eq:pairs}
\end{align}
\end{lemma}
\begin{proof}
在 \eqref{eq:perm} 中只保留单位，将 $\chi(p)$ 吸收到比较相位中，独立优化该相位给出
\[
 NQ_p(z_p)\ge 2u-2\left|\sum_{x\in U}v(px)\ol{v(x)}\right|.
\]
展开 $v=1+w$，用 $|1+w|=1$ 得
\[
 \sum_{x\in U}v(px)\ol{v(x)}
 =u-W+\sum_{x\in U}w(px)\ol{w(x)} .
\]
末项只在 $S\cap p^{-1}S$ 上有贡献。
两份向量各自在 $S$ 中只用到 $I_p$ 个位置，余下 $h-I_p$ 个位置各有模方至少 $g_d$。由 Cauchy--Schwarz，
\[
 \left|\sum_{x\in U}w(px)\ol{w(x)}\right|
 \le W-g_d(h-I_p).
\]
此时 $u-W\ge0$，三角不等式给出 \eqref{eq:overlap}。
对每个有序对 $(x,y)\in S^2$，同余式 $px\equiv y\bmod N$ 唯一确定 $p\bmod N$。
因 $x$ 是单位且 $1<p<N$，对角对不可能，非对角对至多对应一个被测素数。这证明了 \eqref{eq:pairs}。
\end{proof}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 dot/.style={draw=link,fill=link!5,rounded corners=2pt,minimum width=2.85cm,minimum height=1.12cm,align=center,font=\small}]
\node[dot] (x) at (0,0) {位置 $99$\\ $f(99)=1$};
\node[dot,draw=hot,fill=hot!5] (y) at (5.25,0) {位置 $97$\\ $f(97)=-1$};
\node[dot] (z) at (10.5,0) {位置 $93$\\ $f(93)=1$};
\draw[->,thick,ink] (x) -- node[above,font=\small] {$\times 2$} node[below,font=\footnotesize] {平方差 $4$} (y);
\draw[->,thick,ink] (y) -- node[above,font=\small] {$\times 2$} node[below,font=\footnotesize] {平方差 $4$} (z);
\end{tikzpicture}

\small\textbf{图 1}\quad 模 $101$ 时把素数 $97$ 的值改成 $-1$，其余素数取 $1$ 并完全乘性延拓。\\
乘 $2$ 的置换有两条跨越分歧集边界的有向边，故 $101Q_2(1)=8$。
\end{center}

设 $P=|\calP|$，$t=N/(A_dM)$。
在 $W\le u$ 下，若 $\EE_{p\in\calP} Q_p(z_p)\le1/M$，则由引理 \ref{lem:overlap}，
\begin{equation}\label{eq:avsharp}
 h\left(1-\frac{h-1}{P}\right)\le t .
\end{equation}
这条二次不等式单独不能排除大的 $h$。
若另外逐个 $Q_p(z_p)\le1/M$ 且 $P>h(h-1)$，则有一个 $I_p=0$，所以 $h\le\lfloor t\rfloor$。

\Needspace{4\baselineskip}
\begin{lemma}[取等构造]\label{lem:attain}
令 $T=\lfloor t\rfloor$。若 $4T\le u$ 且 $(N/2,N)$ 含至少 $T$ 枚素数，便有完全乘性 $f:\NN\to\mu_d$，使每个与 $N$ 互素的素数 $p<N$ 均满足 $Q_p(1)\le1/M$，且 $\min_{\chi\in\uh} h_\chi=T$。
\end{lemma}
\begin{proof}
取 $(N/2,N)$ 内的 $T$ 枚素数为 $S$，令 $f$ 在这些素数上取 $\zeta_d=\exp(2\pi i/d)$，其余素数取 1，再完全乘性延拓。
$S$ 中各素数都是单位，且在表内只有自身一个倍数。因此 $F$ 在所有非零位置中恰于 $S$ 取 $\zeta_d$，其余均取 1。
对任一可逆倍率，进入和离开 $S$ 的有向边各有 $T-I_p$ 条，每条边的平方差均为 $g_d$。故
\begin{equation}\label{eq:binary}
 NQ_p(1)=A_d(T-I_p)\le A_d T .
\end{equation}
主特征在单位上恰错 $T$ 处。对任一非主特征，其取值为 1 的集合是 $U$ 的真子群，至多含 $u/2$ 个元素，因而至少错 $u/2-T\ge T$ 处。$T=0$ 时取常函数亦成立。
\end{proof}

\begin{proof}[定理 E 的证明]
由推论 D 有一枚 $\chi^d=\bbone_N$ 使 $h=h_\chi\le C'_{c,d}N/M$。
现 $P=\pi(N^c)\sim N^c/(c\log N)$。
在定理 E 的范围内，$C_{c,d}$ 足够大便使 $h(h-1)<P$，且 $4h\le u$。
因此上界由引理 \ref{lem:overlap} 给出。
另一方面 $T=O_{c,d}(N^{c/2}/\sqrt{\log N})$，故 $4T\le u$ 且
$\pi(N-1)-\pi(N/2)\sim N/(2\log N)>T$。由引理 \ref{lem:attain} 得到下界。
全表等式由 \eqref{eq:nonunit} 立即推出。
\end{proof}

\paragraph{端点和阶的锐度}
$d=2$ 时 \eqref{eq:exact} 为 $\lfloor N/(8M)\rfloor$。
对 $M=N$，$2\le d\le8$ 时单位分歧数的极值为 0，$d=9$ 时极值为 1。
另取充分大的素数 $N$，$T=\lfloor N^{c/4}\rfloor$，$M=N/(A_d T)$。
此时定理 E 的精度条件成立，$T\to\infty$，且引理 \ref{lem:attain} 的例子有 $T=N/(A_d M)$ 个错点。
沿此构造，若一列特征的错数是 $o(N)$，它们最终只能是主特征，它的错素数倒数和至少为 $T/N$。故整数误差与素数倒数和的阶均不能在全部参数范围内统一改小。

\Needspace{6\baselineskip}
\section{与既有刚性结果的比较及适用边界}\label{sec:scope}

\Needspace{6\baselineskip}
\subsection{反射模式的总出现次数}
对素数模数 $N$，特征 $\chi$ 只能给出如下有序对
\[
 \mathcal R_\chi=\{(w,\chi(-1)w):w\in\chi(U)\}.
\]
记 $J_\chi(f)$ 为 $1\le n<N$ 中 $(f(n),f(N-n))\notin\mathcal R_\chi$ 的位置数。
每个 $n$ 计一次，$n$ 与 $N-n$ 分别计数。
The Clankers 第三版 \cite[定理 3.7、7.3]{TC} 在大素数模数、实符号函数及 $c>1/4$ 下，
利用 Mangerel 的刚性界控制各个禁用模式的出现次数，所得量级为 $O(N/\sqrt M)$。
这里的比较取 \cite[定理 1.1]{M} 中的实符号相位，且 $1\le M\le N$。
下面沿用 \cite[引理 7.2]{TC} 的集合包含关系，改用推论 D 和定理 E。

\Needspace{4\baselineskip}
\begin{prop}[禁用反射模式的总数]\label{prop:patterns}
固定 $0<c<1$、$d\ge2$，设 $N$ 为充分大的素数，$(f,z)\in\mathfrak F_d(N,M,c)$。
若 $M$ 充分大，则最近特征 $\chi_f$ 唯一，且
$J_{\chi_f}(f)\le2h_{\chi_f}\ll_{c,d}N/M$。
在定理 E 的精度范围内，
\[
 \max_{(f,z)\in\mathfrak F_d(N,M,c)}J_{\chi_f}(f)
 =2\left\lfloor\frac N{A_d M}\right\rfloor .
\]
\end{prop}
\begin{proof}
由推论 D 取 $h_\chi<X/4$。不同特征相同的位置至多有 $X/2$ 个，
故其余每枚特征至少错 $X/2-h_\chi>h_\chi$ 处。
设 $S$ 为相对 $\chi$ 的分歧集。若 $n,N-n$ 都在 $S$ 外，则有序对属于 $\mathcal R_\chi$。
从而所计位置均在 $S\cup(N-S)$ 中。定理 E 给出上界 $2T$。
引理 \ref{lem:attain} 的构造以主特征为最近特征，$S\subset(N/2,N)$，故 $S$ 与 $N-S$ 不交。
并集上每一对都不同于 $(1,1)$，总数恰为 $2T$。
\end{proof}
这个等式针对所有禁用模式的总和。它没有断言每个指定模式都能达到 $2T$。

\paragraph{已知界足以推出的特例}
在 $d=2$、$N$ 为素数、$c>2/3$ 的高精度情形，仅借助 \cite[定理 1.1]{M}
及第~\ref{sec:exact} 节的初等计数也能得到取整公式。
实符号表的相关和为实数，故在 \eqref{eq:perm} 中可把最优相位取成符号。
令 $P=\pi(N^c)$。若 $C_{c,2}N^{1-c/2}\sqrt{\log N}\le M\le N$，先得
$h\ll_c N/\sqrt M$，所以
\[
 h/P\ll_c \sqrt N/P^{3/4}=o(1).
\]
由 \eqref{eq:avsharp} 得 $h\le(1+o(1))t$。增大 $C_{c,2}$ 后有 $h(h-1)<P$，
故 $h\le\lfloor t\rfloor$。下界用引理 \ref{lem:attain}。
$M>N$ 时沿用 $M=N$ 的零分歧上界即可。这个推导不覆盖 $c\le2/3$ 的整个相同精度范围。

\Needspace{6\baselineskip}
\subsection{相关工作的对象与假设}
Pouly \cite[第 6、17 页]{Pouly} 讨论了反射和与倍率检验的关系。
以下定理编号均已按 The Clankers 第三版的存档原文核对。
\begin{itemize}
 \item \cite[定理 5.11]{TC} 对完全乘性的符号函数及奇素数幂 $N$，
 分类满足 $|\sum_{n<N}f(n)f(N-n)|=N-1$ 的表。定理 E 在逐项倍率误差约束下，
 最大化到最近特征的分歧数。两者的目标函数和乘性假设均有区别。
 \item \cite[命题 7.4、定理 7.5、推论 7.6]{TC} 在 GRH 下给出 Liouville 函数的分离或误差下界。
 本文不使用这些命题，也不由上面的模式上界推出特定函数的模式下界。
 \item \cite[定理 8.1]{TC} 从给定的高阶特征出发，在素数模数、平方自由阶及附加参数条件下，
 估计它与一个给定有限值函数相同的位置数。该比较函数无须乘性。
 本文由乘性函数的倍率误差导出逼近特征的存在性，定理 C 还估计出错的素数幂。
\end{itemize}
在上述第三版中未见 \eqref{eq:exact} 的分歧极值、精确赋值层的临界代价或定理 E$'$ 的等权计数。
这种逐条比较只限于所列文献与版本。

\Needspace{6\baselineskip}
\subsection{不能省略的条件}

\Needspace{5\baselineskip}
\begin{example}[圆值目标的整体相位]
令 $N$ 沿素数增大，$t_N=\pi/\log N$，$f_N(n)=n^{it_N}$。由于
\[
 |1+f_N(n)|\le t_N\log(N/n),\qquad
 \frac1N\sum_{n=1}^{X}|1+f_N(n)|^2\le2t_N^2,
\]
置换等距性给 $Q_p(1)\le8t_N^2$，对全部 $p<N$ 成立。
第二个不等式由递减函数的右端和及 $\int_0^1\log^2 x\,\dd x=2$ 得出。
但 $f_N$ 在单位上与主特征的均方距离趋于 4，与任一非主特征的均方距离一致趋于 2。
因此定理 A 的整体相位一般不能省去。
若取 $d_N=\lceil(\log N)^3\rceil$，把每个素数上的 $f_N(p)$ 舍入到最近的 $d_N$ 次根后完全乘性延拓，
则在 $n<N$ 上，舍入造成的距离至多 $\pi\log_2N/d_N=o(1)$。上述检验仍趋于零，未校正的均方距离仍有正下界。
故定理 B 的常数和门槛不能全部取为与阶数无关。
\end{example}

\Needspace{5\baselineskip}
\begin{example}[合数的强制分歧]
给定 $0<c<1/2$ 和 $c<\gamma<1/2$，取大素数 $s$，再取
$s^{\gamma/(1-\gamma)}<r<2s^{\gamma/(1-\gamma)}$ 的素数 $r$。令 $N=rs$。
充分大时 $P^-(N)>N^c$，$f=1$ 对所有被测素数均有 $Q_p(1)=0$。
然而全表最佳错数恰为 $r+s-2\asymp N^{1-\gamma}$。
取 $M=N$ 后，这已经超过 $O(N/\sqrt M)$ 的数量级，说明全表上界必须考虑非单位位置。
\end{example}

\Needspace{5\baselineskip}
\begin{example}[小模数的零误差]
模 $23$，取 $d=3,c=2/5$。在二次剩余上赋值 1，在二次非剩余上赋值 $\zeta_3$。
最小正二次非剩余为 5，而 $5^2>22$，故该表可由在素数上同样赋值再完全乘性延拓得到。
被测素数只有 2 和 3，均为二次剩余，所以 $Q_2(1)=Q_3(1)=0$。
但 $5^2\equiv2\bmod23$ 而 $f(5)^2\ne f(2)$，故该表不是群特征。
\end{example}

\appendix
\renewcommand{\thesection}{\Alph{section}}
\Needspace{6\baselineskip}
\section{用短环限制降低精度门槛}\label{sec:graph}
定理 A、B、C、E 及推论 D 的证明均在正文中完成。附录 A 和 B 从两个方向研究精度条件，
附录 C 给出素数模数的临界值，附录 D 说明阶数变化时的应用。
附录 E 证明定理 E$'$，仅需附录 A 的短环界和附录 D 的一致性结论，扩展至临界值时另用附录 C。
仍在 \eqref{eq:full} 下固定 $0<c<1$ 和 $d\ge2$。对固定整数 $k\ge1$ 定义
\[
 L(k)=\pi\big(\min(N^c,N^{1/k})\big),\qquad
 D(k)=L(k)^{k/(k+1)} .
\]

\Needspace{4\baselineskip}
\begin{thmF}\label{thm:f}
给定 $\lambda>0$ 和整数 $k\ge1$。若 $N$ 充分大，$P^-(N)>N^c$，则
\begin{equation}\label{eq:graphthreshold}
 M\ge\frac{(1+\lambda)N}{A_dD(k)}
 \quad\Longrightarrow\quad
 \mathcal H_d(N,M,c)=\floor{\frac N{A_d M}} .
\end{equation}
充分大的起点可依赖 $c,d,k,\lambda$。
\end{thmF}

以下给出不规则图 Moore 界所需的形式及证明，参见 \cite{AHL,BR}。
\Needspace{4\baselineskip}
\begin{lemma}\label{lem:girth}
设简单二分图左右两侧各有 $h\ge1$ 个顶点，且无长度不超过 $2k$ 的简单环。若有 $L$ 条边，则
\[
 L\le h+h^{1+1/k}.
\]
\end{lemma}
\begin{proof}
设平均度 $r=L/h$。当 $r\le2$ 时结论显然。
否则不断删除度至多为 1 的点。这一操作不降低平均度，最终得到非空子图，其最小度至少为 2，平均度 $r'\ge r$。
记子图的顶点数为 $n\le2h$，顶点 $v$ 的度为 $d_v$。

对任一有向边 $e$，记 $n_i(e)$ 为从 $e$ 出发、再走 $i$ 步且不立即折返的路径数，$n_0(e)=1$。
将 $e$ 和反向边 $\bar e$ 后的非折返行走分别展开到深度 $k$。一次行走若先自交就给出长至多 $k+1$ 的环，故这些行走都是简单路径。同侧两条路径若终点相同，去掉公共部分后给出长至多 $2k$ 的环。两侧路径若相遇，则取首次接触处，连同初边得到长至多 $2k+1$ 的环。因二分图无奇环，这也不可能。故
\begin{equation}\label{eq:tree}
 \sum_{i=0}^{k}(n_i(e)+n_i(\bar e))\le n .
\end{equation}
均匀选有向初边，随后在每步允许的 $d_v-1$ 个方向中均匀选一个。
有向边的均匀分布保持不变，因为到达任一指定有向边的前驱有 $d_v-1$ 个，转移概率均为 $1/(d_v-1)$。
记第 $j$ 次选择所处顶点为 $v_j$。
给定初边，路径概率的倒数为 $\prod_{j=1}^i(d_{v_j}-1)$，其条件期望恰为 $n_i(e)$。
有向边均匀时，当前顶点 $v$ 的概率为 $d_v/\sum_xd_x$。函数 $x\log(x-1)$ 在 $x\ge2$ 上的二阶导数为 $(x-2)/(x-1)^2$。对指数函数和该凸函数先后使用 Jensen 不等式，得
\[
 \EE n_i(e)\ge
 \exp\left(i\frac{\sum_v d_v\log(d_v-1)}{\sum_v d_v}\right)
 \ge (r'-1)^i.
\]
对 \eqref{eq:tree} 取平均，得到 $2h\ge n\ge2\sum_{i=0}^k(r'-1)^i$。
于是 $(r-1)^k\le h$，即所求。
\end{proof}

\begin{proof}[补充定理 F 的证明]
记 $L=L(k)$ 和 $t=N/(A_d M)$。
门槛保证 $M\to\infty$，故由推论 D 先取一枚 $\chi^d=\bbone_N$，使 $h=h_\chi\ll_{c,d}t=O(L^{k/(k+1)})=o(L)$，且 $4h\le u$。
取 $p\le\min(N^c,N^{1/k})$ 这 $L$ 枚素数。在 \eqref{eq:avsharp} 中用 $P=L$，便有
\begin{equation}\label{eq:pre-girth}
 h\le(1+o(1))t\le\frac{1+o(1)}{1+\lambda}L^{k/(k+1)} .
\end{equation}
若 $h=0$，上界已证。若所有这些素数都满足 $I_p>0$，则对每个 $p$ 只选一个有序对 $x_p,y_p\in S$，使 $px_p\equiv y_p\bmod N$。
将 $S$ 复制为左右两个顶点集，从左侧 $x_p$ 连到右侧 $y_p$，以 $p$ 为边标号。
因为端点唯一确定 $p$，没有重边，每个标号也只用一次。

若存在长 $2s\le2k$ 的简单环，可记其相邻两边为
$p_i x_i\equiv y_i\equiv q_i x_{i+1}\bmod N$，$x_{s+1}=x_1$。
各 $x_i$ 为单位，将这些同余式相乘得到
\[
 \prod_{i=1}^{s}p_i\equiv\prod_{i=1}^{s}q_i\pmod N .
\]
两积均小于 $N$。当 $s=k>1$ 时，严格性来自各素数不同。$k=1$ 时来自 $N^c<N$。
因此两积作为整数相等，与唯一分解及标号互异矛盾。
图满足引理 \ref{lem:girth}，从而 $1\le h/L+h^{1+1/k}/L\le o(1)+(1+o(1))/(1+\lambda)^{1+1/k}$，这对固定 $\lambda>0$ 不可能。
于是存在 $I_p=0$，由 \eqref{eq:overlap} 和逐项检验得到 $h\le\lfloor t\rfloor$。
又 $t\le D(k)\le N^{1/(k+1)}$，可用引理 \ref{lem:attain}，下界亦成立。
\end{proof}

\paragraph{参数选择}
固定 $k$ 后，\eqref{eq:graphthreshold} 的右侧门槛为常数倍的
\[
 N^{1-\min(ck,1)/(k+1)}(\log N)^{k/(k+1)} .
\]
幂指数在 $k\le1/c$ 时递减，在 $k\ge1/c$ 时递增。
因此只需比较 $\lfloor1/c\rfloor$ 和 $\lceil1/c\rceil$ 两个整数，幂指数相同时再比较对数因子。
例如 $c=2/5$ 时，$k=2$ 给出 $N^{11/15}(\log N)^{2/3}$ 量级，低于定理 E 的 $N^{4/5}\sqrt{\log N}$。
若 $c\ge2/3$，此方法对定理 E 的幂指数没有进一步改进。

\Needspace{6\baselineskip}
\subsection{允许端点重合的路径计数}\label{sec:lattice}
上一证明完全排除短环。以下允许不同路径有相同的端点，改用两条线性式的上筛估计控制路径条数。

\Needspace{4\baselineskip}
\begin{prop}[对数因子的改进]\label{prop:log}
固定整数 $k\ge2$，且 $1/k<c<1$。对充分大的 $N$ 且 $P^-(N)>N^c$，若
\begin{equation}\label{eq:loggain}
 M\ge C_{c,d,k}\,N^{k/(k+1)}
       \big((\log N)^{k-2}\log\log N\big)^{1/(k+1)},
\end{equation}
其中常数足够大，则 \eqref{eq:exact} 成立。
\end{prop}

\begin{proof}
固定 $1/k<\gamma<\min(c,1/(k-1))$，例如取两端的中点。
置 $Z=N^\gamma$，仅考虑 $Z/2<p\le Z$ 中的 $L\asymp Z/\log N$ 枚素数。
记
\[
 A=Z^{\lceil k/2\rceil},\qquad B=Z^{\lfloor k/2\rfloor},\qquad
 R=AB/N=N^{k\gamma-1}.
\]
于是 $A,B<N$，且 $R$ 为固定正幂。以下均匀估计每个单位 $r\bmod N$ 所对应的正整数对
\begin{equation}\label{eq:lattice}
 a\le A,\quad b\le B,\quad (a,b)=1,\quad a\equiv rb\bmod N,\quad
 P^-(ab)>Z/2 .
\end{equation}
我们证明其个数为 $O_{c,k}(R\log\log N/(\log N)^2)$。

在满足 $x\equiv ry\bmod N$ 的非零整向量中，取使
$\lambda=\max(|x|/A,|y|/B)$ 最小的 $(x,y)$。
在 $[0,2A/\sqrt R]\times[0,2B/\sqrt R]$ 内的整点数大于 $N$，按第一坐标减 $r$ 倍第二坐标的余数分组并取差，得 $\lambda\le2/\sqrt R$。
因 $r$ 可逆，$|x|,|y|<N$，故 $xy\ne0$。任一对 \eqref{eq:lattice} 都满足
\[
 xb-ya=jN,\qquad |j|\le 2R\lambda .
\]
$j=0$ 的直线上至多有一对正的互素坐标。其余至多 $4R\lambda$ 条直线。
固定非空的一条，取一解 $(a_0,b_0)$。其中仍满足同余的所有点必为
$(a_0+nx,b_0+ny)$，因为同一直线上的解差构成一维离散子群，最短向量生成该群。
落在矩形内的参数 $n$ 属于长度 $O(1/\lambda)$ 的区间。

取 $w=N^\delta$，其中 $\delta<\min(c,\gamma)$ 固定且足够小。
每个素数 $\ell\le w$ 至少有一个斜率 $x,y$ 非零模 $\ell$，否则 $\ell\nmid N$ 时可将向量同除以 $\ell$，违反最短性。
若 $\ell\nmid D_*=2xyjN$，两条线性式各禁止一个不同的剩余类。若 $\ell\mid D_*$，只使用一条非恒定线性式禁止的一个类。
记所选类数为 $\nu_\ell=2$ 或 $1$。由 \eqref{eq:mertens}，
\begin{equation}\label{eq:linprod}
 \prod_{\ell\le w}\left(1-\frac{\nu_\ell}{\ell}\right)
 \ll\frac1{(\log w)^2}\prod_{\ell\mid D_*}(1-1/\ell)^{-1}
 \ll_\delta\frac{\log\log N}{(\log N)^2}.
\end{equation}
这里 $0<|D_*|\le N^{O_k(1)}$。对 $\ell\le\log N$ 用 Mertens 乘积，大于 $\log N$ 的素因子有 $O_k(\log N/\log\log N)$ 个，故后一部分乘积有界。

为给出求和误差，按引理 \ref{lem:gram} 的分组取 $z=w$，将 $x_\ell$ 换成参数落在所选禁止类的指示，只保留上权 $\prod_i U_i'$。
在独立模型中概率为 $\nu_\ell/\ell$，每组概率和有界且每一项至多 $2/3$。于是 $\EE Z_i$ 有统一正下界，
$\EE U_i'-\EE Z_i\le C^{2r_0+2i+1}/(2r_0+2i+1)!$，其中 $r_0$ 是固定的截断整数。
故 $\prod_i\EE U_i'\ll\prod_i\EE Z_i$，后者即 \eqref{eq:linprod} 的左端。
展开上权，支持为平方自由的 $m\le w^{4r_0+4}$，系数模至多 1。
中国剩余定理给每一项的计数误差至多 $2^{\omega(m)}\le m$，其中 $\omega$ 计不同素因子。
取 $\delta(8r_0+8)<(k\gamma-1)/4$，总余项 $O(R^{1/4})$，可由
$1/\lambda\ge\sqrt R/2$ 吸收。每条非零直线的点数遂为
$O_{c,k}(\lambda^{-1}\log\log N/(\log N)^2)$。
乘以直线数，另加原点所在直线的至多一对，得到 \eqref{eq:lattice} 后所称的估计。

现在用推论 D 选取 $h\ll_{c,d}N/M$ 的特征。若这些倍率都存在重合，仍如定理 F 取每个标号的一条边。
若 $L<8kh$，则 $h\gg_k L$，这与 \eqref{eq:loggain} 矛盾，因为 $\gamma>1/k$。
否则迭代删除度小于 $L/(4h)$ 的点，至多删除 $L/2$ 条边。
由左向右取第一条边，再逐步避开已访问的点，得到的长 $k$ 的有向简单路径至少有
$(L/2)(L/(8h))^{k-1}$ 条。
一条路径的奇数步标号之积 $a$ 与偶数步标号之积 $b$ 互素，且满足 \eqref{eq:lattice}，
其中 $r$ 是终点与起点在单位群中的商。
固定起点、终点及 $(a,b)$，唯一分解决定全部边的集合，简单路径的边集与起点决定次序。因此
\[
 \frac{L^k}{h^{k-1}}\ll_{c,k}h^2 R\frac{\log\log N}{(\log N)^2},
 \qquad
 h^{k+1}\gg_{c,k}\frac{N}{(\log N)^{k-2}\log\log N}.
\]
取 \eqref{eq:loggain} 的常数足够大就有矛盾。故至少一枚被测素数无重合。
此时 $4h\le u$，由引理 \ref{lem:overlap} 得到上界，取等仍用引理 \ref{lem:attain}。
\end{proof}

在 $1/k<c\le k/(k^2-1)$，\eqref{eq:loggain} 比在整数 $k$ 上择优的 \eqref{eq:graphthreshold} 门槛低一个对数因子或其幂次。
例如 $1/2<c\le2/3$ 时，得到 $O_{c,d}(N^{2/3}(\log\log N)^{1/3})$ 的充分门槛。
$c=2/5$ 时，$k=2$ 不满足本命题的前提，此时可直接用定理 F。

\Needspace{6\baselineskip}
\section{精确公式的失败区间}\label{sec:failure}
固定 $0<c<1$，整数 $d\ge2$，以下无穷族均取充分大的素数 $N$。
置 $Y=N^c$，$t=N/(A_dM)$，$\zeta_d=\exp(2\pi i/d)$。设 $f$ 在大小为 $h$ 的集合 $S$ 上取 $\zeta_d$，表内其余位置取 1。
直接计数得 $NQ_p(1)=A_d(h-I_p)$。
若 $h=\lfloor t\rfloor+1$ 且每个 $p\le Y$ 都有 $I_p\ge1$，则全检验通过。
当 $4h\le N-1$ 时，真子群计数给 $\min_\chi h_\chi=h>\lfloor t\rfloor$。

令 $p_*$ 为不超过 $Y$ 的最大素数，$q_*$ 为不超过 $X/p_*$ 的最大素数，
$H_0=\lfloor X/q_*\rfloor$。由素数定理，$p_*\sim Y,\ q_*\sim N^{1-c},\ H_0\sim Y$。另记
\[
 \kappa=\frac14\left(2\log 2-2+\frac5{4\zeta(2)}\right)>0.036,\qquad
 C(c)=\frac{1}{\log 2}\sqrt{\frac{\kappa}{c}} .
\]
\Needspace{10\baselineskip}
\Needspace{4\baselineskip}
\begin{thmG}[两族反例]\label{thm:g}
固定 $0<\delta<1$。在下列任一区间内均有 $\mathcal H_d(N,M,c)>\lfloor t\rfloor$。
\begin{align}
 \frac{8\log N}{A_d}\le M&\le\frac{N}{A_d(H_0-1)},\label{eq:g1}\\
 \frac{8\log N}{A_d}\le M&\le\frac{(1-\delta)C(c)}{A_d}\sqrt{\frac{N}{\log N}}.\label{eq:g2}
\end{align}
区间 \eqref{eq:g2} 内可取完全乘性函数，区间 \eqref{eq:g1} 在 $c<1/2$ 时同样如此。
\end{thmG}

\begin{proof}[区间 \eqref{eq:g1} 的证明]
对每个 $e\ge1$ 令 $f(q_*^e)=\zeta_d$，暂令其他素数幂上的值为 1，按普通乘性延拓。
初始 $S$ 恰为表中 $q_*$ 的全部正倍数，共 $H_0$ 个。
因 $p_*q_*\le X$，每个被测素数都有 $q_*,pq_*\in S$，包括 $p=q_*$ 的情形。
由 \eqref{eq:g1} 有
$H_0\le h=\lfloor t\rfloor+1\le N/(8\log N)+1$。
在 $(N/2,N)$ 内选 $h-H_0$ 枚素数改值为 $\zeta_d$，按乘性延拓。每个素数只增加一个位置，素数定理保证数量足够。
若 $c<1/2$，有 $q_*>\sqrt X$，表内未用到 $q_*^2$，故可改用完全乘性延拓。
\end{proof}

\begin{proof}[区间 \eqref{eq:g2} 的证明]
令 $Q=\sqrt N\log N$。对每枚 $Q<q<N$ 的素数，设
\[
 B_q=\{q,2q,\dots,\lfloor X/q\rfloor q\},\qquad B=\bigcup_q B_q .
\]
因 $Q^2>N$，各层两两不交。
选任意一批层，将相应素数上的值置为 $\zeta_d$，其余素数取 1，完全乘性延拓就得到所选层的并。
由 \eqref{eq:mertens} 和 $\pi(N)=o(N)$，
\[
 |B|=\sum_{Q<q<N,\ q\text{ 素}}\lfloor X/q\rfloor=(\log2+o(1))N.
\]

\emph{为每个较大倍率保留足够多的边。}
固定 $\log N<p\le Y$。对 $1\le x<N$ 写 $y=px-jN$，其中 $1\le y<N$。
置换性给出 $x,y\in B$ 的位置至少 $2|B|-X$ 个。
$\,j=0$ 的位置数至多 $N/p=o(N)$。对 $1\le j<p$，有 $(x,y)=(x,j)$。
令 $C_l$ 为全部 $x$ 中满足 $1\le j<p$ 且 $l\mid x,l\mid j$ 的数量。对 $1\le l<p$，每个 $j$ 的区间长度为 $N/p$，于是
\[
 C_l=\floor{\frac{p-1}{l}}\left(\frac N{pl}+O(1)\right)
 =\frac N{l^2}+O\left(\frac N{pl}+\frac p l\right).
\]
对 $a=1,2$，Möbius 反演给出
\[
 \#\{x:1\le j<p,\ (x,j)=a\}
 =\sum_{m<p/a}\mu(m)C_{am}
 =\frac{N}{a^2\zeta(2)}+O((N/p+p)\log(2p)).
\]
因 $\log(2p)/p=o(1)$ 和 $p\log(2p)/N=o(1)$ 对本段一致，
所有 $x$ 中有 $(5/(4\zeta(2))+o(1))N$ 个满足 $j\ge1$ 且 $(x,y)\le2$。
和 $x,y\in B$ 的集合取交，至少留下 $(4\kappa+o(1))N$ 个位置。这里未假定两个条件独立。

将保留的位置写成 $x=aq$，$y=br$，其中 $a,b<N/Q$，$q,r$ 为各自唯一的大素因子。由 $(x,y)\le2$ 知 $q\ne r$。
固定有序对 $(q,r)$，两组表示满足 $a_1b_2\equiv a_2b_1\bmod N$。
两积均小于 $N$，故既约比 $a:b$ 确定，又 $(a,b)\le2$，每个有序对至多有两组表示。
把各层视作顶点，合并无向重边，所得简单图 $G_p$ 有至少 $(\kappa+o(1))N$ 条边。
每个位置至多作为起点和终点各一次，故最大度 $\Delta\le2N/Q$。

\emph{同时击中所有图。}
选取常数 $K$ 满足
\[
 \sqrt{c/\kappa}<K<\frac{\sqrt{c/\kappa}}{1-\delta}.
\]
每个顶点独立地以概率 $\rho'=K\sqrt{\log N/N}$ 入选，所有图共用同一随机选择。
任意排序 $G_p$ 的边。考虑当前边 $ab$，令 $D$ 为此前所有不接触 $a,b$ 的边都未被两端同时选中的事件，$F'$ 为此前所有接触 $a,b$ 的边都未被两端同时选中的事件。
$D$ 与 $a,b$ 的选择独立，且对其他顶点是递减事件，所以对任一其他顶点 $x$，
$\PP(x\text{ 入选}\mid D)\le\rho'$。
同时选中 $a,b$ 并避开至多 $2\Delta$ 个相关邻点可确保 $F'$。因此
\[
 \PP(a,b\text{ 同时入选}\mid D,F')
 \ge (\rho')^2(1-2\Delta\rho')=(1-o(1))(\rho')^2 .
\]
确实，分子在条件 $D$ 下用并集界，分母 $\PP(F'\mid D)\le1$，所有条件事件均含空选择，且 $\Delta\rho'\le2K/\sqrt{\log N}$。
用条件概率的乘法公式，整张图没有同时选中两端的边的概率至多
$\exp(-(\kappa-o(1))N(\rho')^2)=N^{-\kappa K^2+o(1)}$。
对至多 $N^c$ 个倍率求并，因 $\kappa K^2>c$，总失败概率趋零。

所选层的总大小期望为 $(K\log2+o(1))\sqrt{N\log N}$。
取 $K\log2<C'<1/((1-\delta)C(c))$。由 Markov 不等式，大小不超过 $C'\sqrt{N\log N}$ 的概率有固定正下界，故存在满足此限制且击中全部图的选择。
再补一枚 $Q<q_0<2Q$ 的素数层，至多增加 $N/Q$ 个位置。因 $2Q\log N<N$，所有 $p\le\log N$ 也有 $q_0,pq_0\in S$。
由 \eqref{eq:g2}，总大小最终不超过 $h$。仍用未选中的 $q>N/2$ 的单点层补至 $h$，可选的单点数由 $h\le N/(8\log N)+1$ 保证。
\end{proof}

\Needspace{5\baselineskip}
\begin{example}[四个倍率均有重合]
取 $N=143$，$c=2/5$，$d=10$，$M=17$。在
\[
 S=\{73,79,83,89,97,101,103,107,109,113,127,131\}
\]
中的素数上赋值 $\zeta_{10}$，其余素数赋值 1 并完全乘性延拓。
所有改值的素数都大于 $N/2$，故表内恰改 12 个单位。各倍率的重合如下。
\begin{center}
\begin{tabular}{ccl}
\toprule
倍率 $p$& $I_p$ & 满足 $x,px\bmod143\in S$ 的有序对\\
\midrule
2&1&$113\to83$\\
3&1&$131\to107$\\
5&3&$73\to79,\ 79\to109,\ 131\to83$\\
7&1&$97\to107$\\
\bottomrule
\end{tabular}
\end{center}
因 $A_{10}=3-\sqrt5$ 且 $11A_{10}<143/17<12A_{10}$，全部检验通过。
主特征在单位上错 12 处，非主特征至少错 $120/2-12=48$ 处，而 $\lfloor t\rfloor=11$。
\end{example}

\Needspace{6\baselineskip}
\section{充分大素数模数的精确临界值}\label{sec:cut}
固定 $0<c<1$ 和整数 $d\ge2$。以下 $N$ 为素数，$X=N-1$，$Y=N^c$，$t=N/(A_dM)$，未另作限制的倍率 $p$ 遍历 $p\le Y$ 的素数。沿用 \eqref{eq:full}，各个 $z_p\in S^1$ 可独立选择。令
\[
 M_{\rm cut}=\inf\{m>0:\ \text{对所有实数 } M>m,\ 
 \mathcal H_d(N,M,c)=\lfloor N/(A_dM)\rfloor\}.
\]
约定空集的下确界为 $+\infty$。这里要求 $M>m$，不预设取等性质单调。下述有限归约给出充分大素数下的确切临界值。它没有给出统一幂指数的闭式解，也不声称计算代价小。

\Needspace{6\baselineskip}
\subsection{临界区内的独立短证}
下述局部估计可代替定理 H 及命题 \ref{prop:two} 对推论 D 的调用。它只需候选数引理、Burgess 界和初等计数，不用第 \ref{sec:sieve} 节的下筛及第 \ref{sec:roots} 节的窗口传播。

\Needspace{4\baselineskip}
\begin{lemma}[全部重合的计数]\label{lem:allpairs}
设 $S\subset U$，$h=|S|>0$，$\mathcal L$ 为一组满足 $p^2<N$ 的素数。记 $L=|\mathcal L|>0$，$T_S=\sum_{p\in\mathcal L}I_p(S)$，其中 $I_p(S)=|\{x\in S:px\bmod N\in S\}|$。则
\begin{equation}\label{eq:allpairs}
 T_S\le B(h):=\tfrac h2(1+\sqrt{4h-3}),\qquad
 \min_{p\in\mathcal L}I_p(S)\le B(h)/L.
\end{equation}
\end{lemma}
\begin{proof}
画有向边 $x\to px\bmod N$，保留所有重合，允许同一素数多次出现。
不同的 $x,y$ 若有共同终点 $px=qy$（等式在 $U$ 中），则 $p\ne q$。
另一个共同终点给 $p'q=pq'\pmod N$，两积小于 $N$，故整数相等。唯一分解给 $p=p',q=q'$。因而每对起点至多有一个共同终点。记入度为 $d_v^-$，则
$T_S^2/h-T_S\le\sum_v d_v^-(d_v^--1)\le h(h-1)$。解二次不等式即得。
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[只在临界区找特征]\label{lem:shortcut}
设 $N$ 为充分大的素数，固定 $0<c<1,\ d\ge2$ 及常数 $C>0$。若 $f$ 取值于 $\mu_d$ 且对每个 $p\le Y$ 有 $NQ_p(z_p)\le A_dt$，其中 $0\le t\le C\sqrt{N\log N}$，则有 $\chi^d=\bbone_N$ 满足
\[
 h_\chi\le N^{o(1)}t.
\]
若 $c\ge 1/2$，还可取 $h_\chi\le(1+o(1))t$。这里的误差因子对上述 $t$ 一致，特别包括 $t=0$。
\end{lemma}
\begin{proof}
用引理 \ref{lem:candidates}，取 $\beta=c,\ B_0=2,\ \varepsilon=A_dt/N$，得 $K\le(\log N)^{O_c(1)}$ 及 $\sum_U|r|^2=XE\le A_dt$，其中 $r=f-\sum_{\chi\in\calC}a_\chi\chi$。
取 $D=[N^{0.42},2N^{0.42})\cap\NN$，$T=\lfloor X/(2N^{0.42})\rfloor$。
固定 $a,b\in D$。在 $m\le T,\ (m,ab)=1$ 上，候选特征的 Gram 矩阵对角元为
\[
 T\varphi(ab)/(ab)+O(\tau(ab))\ge T N^{-o(1)}.
\]
这里对 $n\le N$ 一致有 $\tau(n)\le N^{o(1)}$，因为对任意 $\epsilon>0$ 及充分大的素数 $p$，$k+1\le 2^k\le p^{\epsilon k}$，其余有限多个素数各损失有界因子。且 $n/\varphi(n)\le\tau(n)$。
非对角元对 $(m,ab)=1$ 作容斥，用 \eqref{eq:burgess} 于各约数，绝对值至多
$O(\tau(ab)\sqrt T N^{1/5})=N^{0.49+o(1)}$。
每行非对角元绝对值之和为 $o(TN^{-0.01})$，从而为对角元的 $o(1)$，故二次型下界为 $TN^{-o(1)}$ 乘系数平方和。

令 $B_\chi(a)=\ol{f(a)}\chi(a)$。由 $am,bm\le X$ 和互素性，
\[
 \sum_{\chi\in\calC}a_\chi(B_\chi(a)-B_\chi(b))\chi(m)
 =-\ol{f(a)}r(am)+\ol{f(b)}r(bm).
\]
平方求和，对左端用上述下界，对右端撤去互素限制，得
\[
 T N^{-o(1)}|D|^2\sum_{\chi\in\calC}|a_\chi|^2\var_D B_\chi
 \ll |D|\sum_{a\in D,\ m\le T}|r(am)|^2
 \le |D| N^{o(1)} A_dt .
\]
末步因每个 $n=am$ 至多计 $\tau(n)$ 次。故加权方差为 $O_d(N^{-1+o(1)}t)$。
不同候选之商 $\xi$ 满足 $|\EE_D\xi|\ll N^{-0.01}$，故
$1/2\le\var_D\xi\le2\var_D B_\chi+2\var_D B_\psi$。
以 $|a_\chi a_\psi|^2$ 加权求和，记 $W=1-E$，即有
$W(W-\max_{\calC}|a_\chi|^2)\ll N^{-1+o(1)}t$。
于是某枚 $\chi$ 满足 $1-|a_\chi|^2\le N^{-1+o(1)}t$。

取 $\omega=a_\chi/|a_\chi|$，则 $\EE_U|f-\omega\chi|^2=o(1)$。
取 $d$ 次方后由正交性得 $\chi^d=\bbone_N$。由 \eqref{eq:mode} 的两点差计数，
$v=f\bar\chi$ 的众数 $s$ 至多有 $N^{o(1)}t\le N^{1/2+o(1)}$ 个例外。
对每个 $a\le N^{0.31}$，有至少 $N^{0.69-o(1)}$ 个 $m\le X/a$ 与 $a$ 互素。剔除 $m,am$ 之一为例外的至多 $2N^{1/2+o(1)}$ 个位置，得到 $v(a)s=s$，故 $v(a)=1$。
取两枚不同的这类素数相乘，产生 $N^{0.62+o(1)}$ 个互异的、值为 1 的位置，超过例外总数，遂有 $s=1$。

最后，若 $c\ge1/2$ 且 $h=h_\chi>0$，在 $p\le N^{2/5}$ 上用 \eqref{eq:allpairs}，则最小重合至多为 $B(h)/\pi(N^{2/5})=o(h)$。因 $4h\le X$，引理 \ref{lem:overlap} 给出 $(1-o(1))h\le t$。
\end{proof}

\Needspace{6\baselineskip}
\subsection{小于平方根的测试范围}
对整数素数幂 $Q=q^a$，$a\ge1$，定义精确赋值层
\[
 D_Q=\{1\le n\le X:q^a\mid n,\ q^{a+1}\nmid n\}.
\]
当 $\sqrt X<Q\le X$ 时，这些层两两不交。同底数由赋值唯一性，不同底数由乘积超过 $X$。
令 $S$ 遍历这些层的并，限制为 $0<|S|\le\sqrt X$，且每枚被测素数都满足 $I_p(S)=\#\{x\in S:px\bmod N\in S\}\ge1$。记
\begin{equation}\label{eq:integercut}
 R_0(N,c)=\min_S\bigl(|S|-\min_{p\le Y} I_p(S)\bigr).
\end{equation}
这里及下文的 $p$ 均只取素数。$R_0$ 的定义不涉及 $d$、特征、相位或误差参数。

\Needspace{4\baselineskip}
\begin{thmH}[整数临界值]
固定 $0<c<1/2$ 及 $d\ge2$。对充分大的素数 $N$，\eqref{eq:integercut} 的候选非空，$R_0$ 是正整数，且
\begin{equation}\label{eq:cutclosed}
 \boxed{\displaystyle M_{\rm cut}=\frac N{A_d R_0(N,c)}.}
\end{equation}
临界值本身取等失败，严格大于临界值时全部取等。
\end{thmH}
\begin{proof}
取 $p_*$ 为最大被测素数，$q_*$ 为不超过 $X/p_*$ 的最大素数。素数定理给出 $q_*\sim N^{1-c}$，最终 $q_*>\sqrt X$，故 $D_{q_*}$ 是 $q_*$ 的全部正倍数在表中的集合，大小为 $H_0=\lfloor X/q_*\rfloor\sim Y=o(\sqrt X)$。对每个 $p\le Y$，$q_*,pq_*$ 都在该层中。
故 $R_0\le H_0-1$。任何候选 $S$ 均可在所选素数幂处赋值 $\zeta_d$，在未选素数幂处赋值 1，按普通乘性延拓。每个数至多命中一层，所以 $f$ 在 $S$ 上恰取 $\zeta_d$，其余取 1。
主特征的单位错数 $h=|S|$ 最小，因为 $4h\le N-1$。由 \eqref{eq:binary}，
$\max_{p\le Y} NQ_p(1)/A_d=h-\min_p I_p(S)$。
若 $R_0=0$，这个正错数构造通过零误差检验，与引理 \ref{lem:shortcut} 取 $t=0$ 矛盾。因此 $R_0\ge1$。
取最小者，在 $t=N/(A_dM)=R_0$ 时可行且 $h>R_0$，故 \eqref{eq:exact} 失效。

反向设 $0<t<R_0$，任取可行表。
因为 $t\ll Y=o(\sqrt X)$，引理 \ref{lem:shortcut} 给出 $\chi^d=\bbone_N$ 及
$h=h_\chi\le N^{o(1)}t=o(\sqrt X)$。在正整数 $n\le X$ 上写 $v(n)=f(n)\ol{\chi(n)}$。
若 $h>t$，则引理 \ref{lem:overlap} 迫使每个 $I_p\ge1$。
对于 $v(Q)\ne1$ 的任一素数幂 $Q=q^a\le X$，令 $L=\lfloor X/Q\rfloor$。
在 $m\le L$ 中至少 $L/2-h$ 个满足 $q\nmid m$ 且 $v(m)=1$，它们给出互异的错点 $Qm$。
所以 $L\le4h$，从而 $Q>X/(4h+1)$。因 $h\ge1$，特别是
\begin{equation}\label{eq:largeQ}
 Q\ge X/(8h).
\end{equation}
因 $h=o(\sqrt X)$，所有分歧素数幂均大于 $\sqrt X$。
逐个分解 $n=\prod_{q^a\parallel n}q^a$，这些因子两两互素且至多一个为分歧素数幂。由普通乘性，$v$ 的错点集正是这些精确赋值层的并。
它满足 \eqref{eq:integercut} 的限制，于是
$R_0\le h-\min_p I_p\le t$，矛盾。
上界已证。$t=O(Y)=o(\sqrt X)$，引理 \ref{lem:attain} 给出下界。
\end{proof}

\paragraph{整数取整的另一端}
对 $R_0\le t\le N/(8\log N)$，最小者的表若已有 $h>t$，它直接给出失败例。若 $h\le t$，用尚未选中的大素数单点层补到 $\lfloor t\rfloor+1$。由素数定理及 $h\le\sqrt X$ 可知 $(N/2,N)$ 内的此类单点足够。新表保留每个倍率至少一个重合，代价至多为 $\lfloor t\rfloor$，且主特征仍最佳。
因此这个范围内没有遗漏的取等区间。令 $\beta(c)=\max_{k\ge1}\min(ck,1)/(k+1)$，则 F、G 给出
$N^{\beta(c)-o(1)}\le R_0\le(1+o(1))N^c$。
例如 $c=2/5$ 的剩余幂指数问题等价于缩小 $R_0$ 的指数区间 $[4/15,2/5]$。

\Needspace{6\baselineskip}
\subsection{一般测试范围的有限归约}
当 $c\ge1/2$ 时，同一整数可能包含两个分歧素数幂。以下版本保留两者的相位关系。
对固定 $0<c<1$，取
\[
 Z_0=\frac{\sqrt N}{\log N},\qquad H_1=\sqrt N\log N.
\]
仅给 $Z_0<Q=q^a\le X$ 的素数幂分配标号 $e_Q\in\ZZ/d\ZZ$，其他素数幂标号为零。
令 $v_e(n)=\zeta_d^{\sum_{q^a\parallel n}e_{q^a}}$，其中 $q^a\parallel n$ 表示 $q$ 在 $n$ 中的精确幂次。
每个 $n\le X$ 最多使用两个非零标号，因为 $Z_0^3>X$。置
\[
 h_e=\#\{n\le X:v_e(n)\ne1\},\qquad
 R(e)=\max_{p\le Y}\frac{X-\left|\sum_{n=1}^X v_e(pn\bmod N)\ol{v_e(n)}\right|}{g_d}.
\]
\Needspace{4\baselineskip}
\begin{prop}\label{prop:two}
固定 $0<c<1,\ d\ge2$。对充分大的素数 $N$，有
\[
 R_d=\min_{\substack{0<h_e\le H_1\\R(e)<h_e}}R(e)>0,\qquad
 M_{\rm cut}=\frac N{A_d R_d}.
\]
临界值处取等失败。对 $c<1/2$，$R_d=R_0$。
\end{prop}
\begin{proof}
对任一标号，按普通乘性延拓。记 $C_p=\sum_{n=1}^Xv_e(pn\bmod N)\ol{v_e(n)}$。因模数为素数，\eqref{eq:perm} 没有非零非单位项，故 $NQ_p(z)=2X-2\Re(z C_p)$。当 $C_p\ne0$ 时取 $z=\ol{C_p}/|C_p|$，零时任取，即得 $\min_z NQ_p(z)/A_d=(X-|C_p|)/g_d$。各倍率能同时取到最小。
任一 $h_e\le H_1$ 的表，主特征给出最佳错数。定理 G 第二族固定 $\delta=1/2$，在其上端给出可行标号，只有大于 $\sqrt N\log N$ 的素数受到标记，表中 $h_e=O_c(\sqrt{N\log N})$ 且 $R(e)\le t<h_e$。
故最小者存在且 $R_d=O_c(\sqrt{N\log N})$。由引理 \ref{lem:shortcut} 取 $t=0$ 排除 $R_d=0$，最小者给出端点失败。

若 $0<t<R_d$，则 $c\ge1/2$ 时引理 \ref{lem:shortcut} 给 $h_\chi\le(1+o(1))t=O_c(\sqrt{N\log N})$。若 $c<1/2$，定理 H 中的构造只用 $Q>\sqrt X$ 的标号，故 $R_d\le R_0\ll Y$，同一引理给 $h_\chi\le N^{o(1)}t=o(\sqrt X)$。
假定 $h_\chi>t$，由 \eqref{eq:largeQ}，每个分歧素数幂都大于 $Z_0$，而且 $h_\chi\le H_1$。
取 $v=f\bar\chi$ 的标号，扭去特征把比较相位 $z_p$ 换为 $z_p\chi(p)$，检验值不变，故 $R(e)\le t<h_\chi=h_e$，与最小性矛盾。
下界仍由引理 \ref{lem:attain} 给出。最后一式由 \eqref{eq:cutclosed} 得到。
\end{proof}

\Needspace{6\baselineskip}
\subsection{取 \texorpdfstring{$c=2/5$}{c=2/5} 时的覆盖下界}
下文固定 $Y=N^{2/5}$，$P=\pi(Y)$。对 \eqref{eq:integercut} 的候选 $S$ 写
\[
 h=|S|,\qquad j(S)=\min_{p\le Y}I_p(S),\qquad H_*=\min_S |S|.
\]
$H_*$ 只问最少要多少个位置，$R_0$ 还允许扣除每个倍率都能保证的重合数。

\Needspace{4\baselineskip}
\begin{prop}[统一扣除量与下界]\label{prop:wedges}
对充分大的素数 $N$ 有
\begin{align}
 H_*-O(H_*^{3/2}/P)&\le R_0\le H_*-1,\qquad H_*\le H_0\sim Y,\label{eq:minus}\\
 R_0&\ge (2^{1/3}-o(1))P^{2/3}.\label{eq:strongc}
\end{align}
特别地 $H_*-R_0=O(N^{1/5}\log N)$。若沿某列趋于无穷的素数有 $H_*\le (2-\delta)P^{2/3}$，其中 $\delta>0$ 固定，则最终恰有 $R_0=H_*-1$。
\end{prop}
\begin{proof}
由 \eqref{eq:allpairs}，$j(S)/h\ll \sqrt h/P\le X^{1/4}/P=o(1)$ 对全体候选一致。取最小规模的候选得 $R_0\le H_*-1$。取代价最小者得 $h\le (1+o(1))H_*$，再代入 $j(S)\le B(h)/P$ 得 \eqref{eq:minus}。

固定正整数 $j\le j(S)$。每枚素数恰选 $j$ 条不同的边 $x\to px$。给每条边标上该素数。对任意不同的两个位置 $x,y$，由引理 \ref{lem:allpairs} 的证明，它们至多有一个共同终点，同理至多有一个共同起点。如果两种都出现，设共同起点为 $b$，$x=pb,\ y=qb$。设共同终点为 $rx=sy$。因 $rp=sq\pmod N$ 且两积小于 $N$，得 $r=q,\ s=p$，故四条边必组成下图。
\begin{center}
\begin{tikzpicture}[>=Stealth, every node/.style={font=\small},pt/.style={circle,draw=link,fill=link!5,minimum size=8mm}]
\node[pt] (b) at (0,0) {$b$};
\node[pt] (x) at (2,.72) {$pb$};
\node[pt] (y) at (2,-.72) {$qb$};
\node[pt] (z) at (4,0) {$pqb$};
\draw[->,thick,link] (b) -- node[above] {$p$} (x);
\draw[->,thick,hot] (b) -- node[below] {$q$} (y);
\draw[->,thick,hot] (x) -- node[above] {$q$} (z);
\draw[->,thick,link] (y) -- node[below] {$p$} (z);
\node[anchor=west,align=left] at (5,0) {每种颜色都须用两次。\\每个素数只留一条边时，\\同一对端点不能重复计数。};
\end{tikzpicture}
\end{center}
每次重复消耗两对同标号的边，每对至多用一次。确实，两条 $p$ 边的起点必须为 $b,qb$，由这对起点能唯一恢复方向和 $q$。反向若也可行，便有 $qq'\equiv1\pmod N$ 且 $1<qq'<N$。于是用入度和出度分别作 Cauchy--Schwarz 得
\begin{equation}\label{eq:color}
 \frac{(jP)^2}{h}-jP
 \ \le\ \sum_v\left(\binom{d_v^+}{2}+\binom{d_v^-}{2}\right)
 \ \le\ \binom h2+\frac P2\binom j2 .
\end{equation}
对固定 $j$，这要求 $h\ge ((2j^2)^{1/3}-o(1))P^{2/3}$。取 $j=1$ 并用 \eqref{eq:minus} 即得 \eqref{eq:strongc}。
若 $H_*\le (2-\delta)P^{2/3}$，则任一代价最小者的大小至多为 $(2-\delta/2)P^{2/3}$，与 $j=2$ 的界不相容，故它满足 $j(S)=1$。于是 $R_0\ge H_*-1$，得到最后一式。
\end{proof}

定理 H 和 \eqref{eq:strongc} 给出
\[
 \frac{N}{A_d(H_0-1)}\le M_{\rm cut}
 \le (2^{-1/3}+o(1))\frac{N}{A_d P^{2/3}} .
\]
右端比定理 F 取 $k=2$ 的首项常数小。这里仍保留了 $P^{2/3}$ 中的对数因子。

\Needspace{6\baselineskip}
\subsection{层数少时的更强指数}
仍取 $c=2/5$。写候选 $S$ 为 $m$ 个不同层 $D_{Q_i}$ 的并，$Q_i=q_i^{a_i}$。置
\[
 W_i=\lfloor X/Q_i\rfloor,\qquad
 |D_{Q_i}|=W_i-\lfloor W_i/q_i\rfloor,\qquad
 \sum_i W_i\le 2h.
\]
$W_i$ 是该层允许的最大余因子上界。称 $W_i\le K$ 的层为短层，记 $m_{>K}=\#\{i:W_i>K\}$。

\Needspace{4\baselineskip}
\begin{prop}[层数和覆盖点数的择一界]\label{prop:layers}
对任一候选至少有一项成立，
\begin{equation}\label{eq:dichotomy}
 m\gg P^{2/3}\qquad\text{或}\qquad
 h\gg N^{3/10}(\log N)^{-5/8}.
\end{equation}
若沿一列素数存在 $h=N^{4/15+o(1)}$ 的候选，则对任意固定 $\epsilon>0$，只保留 $W_i\le N^\epsilon$ 的层仍能击中 $(Y/2,Y]$ 内除 $o(P)$ 枚以外的所有素数。
\end{prop}
\begin{proof}
$h>Y/16$ 时第二项显然成立。以下设 $h\le Y/16$。
对每个 $Y/2<p\le Y$ 恰选一条重合边，记为从层 $i$ 指向层 $k$ 的边
\begin{equation}\label{eq:edgeQ}
 p a Q_i\equiv b Q_k\pmod N,\qquad 1\le a\le W_i,\quad 1\le b\le W_k.
\end{equation}
这里 $a,b\le 2h<p$，且 $b<pa<N$，故没有自环。不同标号可能在同一对层之间。

\emph{同余分数的计数。}
给定非零剩余类，满足 $u/v$ 模 $N$ 为该类的不同正有理数，在 $u\le A,\ v\le B,\ (v,N)=1$ 内至多有 $1+\pi AB/N$ 个。确实，任取两个不同分数，其行列式绝对值为 $N$ 的正倍数。将各自的 $(u/A,v/B)$ 画在单位正方形内，两向量夹角的正弦至少为 $N/(2AB)$，再用总角度不超过 $\pi/2$ 即得。

取 $T\ge1$。对 $W_i,W_k>T$ 的有序层对，\eqref{eq:edgeQ} 给定 $pa/b$ 的模 $N$ 值。不同边给出不同有理数，因为约分后仍能读出大素数 $p$。故两端均超过 $T$ 的边数为
\begin{equation}\label{eq:heavy}
 \ll h^2/T^2+Yh^2/N .
\end{equation}

\emph{一端较短时按公共端点计数。}
将其余每条边交给 $W$ 较小的一端作中心，相同则按固定次序选一端。
中心是起点、中心是终点这两种情形分别计数。下述论证也适用于任意选出的边子集。
固定其中一种方向，按 $s\le W_j<2s$ 把中心 $j$ 分组，$s=1,2,4,\ldots\le T$，只取 $W_j\le T$。
令 $n_s$ 为该组可作中心的层数，$d_j$ 为实际交给中心 $j$ 的边数。
同一中心有两条边时，记另外两端为 $i,k$，允许 $i=k$，按层号排序，同号时按素数排序。
记两边标号为 $p,p'$。若中心为起点，写作 $paQ_j\equiv bQ_i,\ p'a'Q_j\equiv b'Q_k$，则
\[
 Q_i/Q_k\equiv\frac{pab'}{p'a'b}\pmod N .
\]
若中心为终点，写作 $paQ_i\equiv bQ_j,\ p'a'Q_k\equiv b'Q_j$，则右端改为 $p'a'b/(pab')$。
两种情形的分子、分母分别不超过 $2YsW_k,\ 2YsW_i$。所有余因子都小于 $Y/2$，故约分后能读出有序标号。由于每个标号只选过一次，固定方向与端点对后，不同边对给出不同的有理数。

按 $s$ 递增处理。每对 $(i,k)$ 第一次出现时只标记一对边，记第 $s$ 组的标记数为 $b_s$。
上述分数界适用于截至该组的\emph{全部}边对。对固定端点对，若已出现过，则扣掉恰一个标记，累计未标记数至多为 $4\pi Y^2s^2 W_iW_k/N$。故
\[
 \sum_{j\text{ 在第 }s\text{ 组}}\binom{d_j}{2}
 \le b_s+O(Y^2s^2h^2/N),\qquad
 \sum_s b_s\le m^2 .
\]
此处跨组只扣一次，避免引入额外对数。由 $d\le1+\sqrt{2\binom d2}$ 和 Cauchy--Schwarz，
\begin{align*}
 \sum_j d_j
 &\ll m+\sum_s\sqrt{n_s b_s}
       +\frac{Yh}{\sqrt N}\sum_s s\sqrt{n_s}\\
 &\ll m^{3/2}+Y h^{3/2}\sqrt{T/N}.
\end{align*}
末行用了 $\sum_s n_s\le m$、$n_s\le2h/s$ 和等比级数。
把两个方向与 \eqref{eq:heavy} 相加。取 $T=(hN/Y^2)^{1/5}\ge1$，由素数定理得
\begin{equation}\label{eq:layercount}
 P\ll m^{3/2}+Y^{4/5} h^{8/5}N^{-2/5}+Yh^2/N .
\end{equation}
末项为 $o(P)$。若第一项不及所需固定比例，则
$h\gg (N^2Y)^{1/8}(\log N)^{-5/8}$，即 \eqref{eq:dichotomy}。

再只数至少一端满足 $W>K$ 的边。因中心是较短的一端，每个被计边对的另外两端均有 $W>K$，故 $\sum_s b_s\le m_{>K}^2$。于是这批边的条数至多为
\[
 O\left(m+\sqrt m\,m_{>K}+Y^{4/5}h^{8/5}N^{-2/5}+Yh^2/N\right).
\]
若 $h=N^{4/15+o(1)}$，取 $K=N^\epsilon$，用 $m_{>K}\le2h/K$ 得上式为 $o(P)$，即证。
\end{proof}

当代价最小者有 $m=o(P^{2/3})$ 时，\eqref{eq:minus} 和 \eqref{eq:dichotomy} 给出
$R_0\gg N^{3/10}(\log N)^{-5/8}$。目前不能排除大量短层共同覆盖。即使每层只含一个点，\eqref{eq:layercount} 中的 $m^{3/2}$ 项仍在。因此不能把 $3/10$ 写成无条件下界指数。

\Needspace{6\baselineskip}
\subsection{两层构造和层数受限时的准确振幅}
仍取 $Y=N^{2/5}$。记 $R_{\le L}$ 为在 \eqref{eq:integercut} 中另加层数限制 $m\le L=L(N)$ 所得的最小值。以下极限均沿素数 $N$ 取。

\paragraph{只用一层}
对充分大素数，$R_{\le1}=H_0-1$。确实，若 $D_{q^a}$ 可行，设 $W=\lfloor X/q^a\rfloor$。层内边必满足 $pu\equiv v\pmod N$，其中 $u,v\le W<\sqrt X$ 且 $q\nmid uv$。由 $pW<N$ 得 $pu=v$，所以 $W\ge p_*$，且 $q$ 本身不能被测。若 $a\ge2$，则 $q>Y$ 给出 $W<N/Y^2<p_*$，矛盾。故 $a=1$，$q>\sqrt X>W$，$q\le q_*$。代价为 $W-\lfloor W/p_*\rfloor$，随整数 $W$ 不减，最小在 $W=H_0$ 取得。因 $H_0\sim p_*$ 且 $H_0\ge p_*$，其值恰为 $H_0-1$。

\Needspace{4\baselineskip}
\begin{prop}[精确赋值层的作用]\label{prop:osc}
令 $p_*$ 为最大被测素数，
$Q=2^{\lfloor\log_2(X/p_*)\rfloor}$，$W=\lfloor X/Q\rfloor$。则对充分大素数有
\begin{equation}\label{eq:twolayers}
 R_0\le R_{\le2}\le\min\{H_0-1,\lceil W/2\rceil+1\}\le p_*+1.
\end{equation}
特别地 $\liminf R_0/N^{2/5}\le 1/2$。更精确地，对任意满足 $2\le L=o(\sqrt P)$ 的整数值函数有
\begin{equation}\label{eq:osc}
 \liminf \frac{R_{\le L}}{N^{2/5}}=\frac12,\qquad
 \limsup \frac{R_{\le L}}{N^{2/5}}=1 .
\end{equation}
这两项等式中的层数限制尚不能去掉。
\end{prop}
\begin{proof}
\emph{构造。}
由 $X/(2p_*)<Q\le X/p_*$ 得 $Q>\sqrt X$，$p_*\le W<2p_*$。
$D_Q$ 恰含 $Q,3Q,5Q,\ldots$，共 $\lceil W/2\rceil$ 个位置。每个奇素数 $p\le Y$ 都由 $Q\to pQ$ 击中。取一枚 $X/3<r<X/2$ 的素数，则 $D_r=\{r,2r\}$ 为倍率 2 提供一条边。这两层不交，大小之和为 $O(Y)<\sqrt X$。至少扣掉一个重合，再和定理 H 证明中的单层构造比较，得 \eqref{eq:twolayers}。
这里须允许普通乘性，$f(2)=1$ 而 $f(Q)=\zeta_d$。

取 $Q'=2^{3b}$，$N$ 为大于 $2^{5b}+2$ 的最小素数。由素数定理 $N\sim2^{5b}$。在 $x\ge2^{5b}$ 上，
$(x-Q'x^{2/5})'\ge3/5$，故 $X\ge Q'Y$。
于是 $\lfloor X/Q'\rfloor\sim Y$ 且至少为 $p_*$。将上面的 $Q$ 换成 $Q'$ 给出 $R_{\le2}\le(1/2+o(1))Y$。

\emph{少层时必有一个长层。}
取实现 $R_{\le L}$ 的任一候选，由 \eqref{eq:allpairs} 仍有 $R_{\le L}=(1-o(1))h$，故 $h=O(Y)$。
记 $W_{\max}=\max_i W_i$。对每个 $W_{\max}<p\le Y$ 选一条边。因 $p$ 大于全部余因子，固定有序层对时 $pa/b$ 的约分仍保留 $p$，不同标号对应不同有理数。将命题 \ref{prop:layers} 的同余分数估计直接求和，得
\[
 \pi(Y)-\pi(\min\{Y,W_{\max}\})
 \ll m^2+Yh^2/N=o(P).
\]
这里 $Y^3/N=N^{1/5}=o(P)$。素数定理给出 $W_{\max}\ge(1-o(1))Y$。该层至少含 $W_{\max}/2$ 个位置，故得下极限等式。若 $h\sim Y/2$，该层最终只能以 2 为底，因为其他底数至少保留 $2/3$ 的余因子。此时剩余各层合计只有 $o(Y)$ 个位置。

\emph{上极限。}
固定 $K\ge2$ 及 $0<\eta<\log2$。可取趋于无穷的实数 $t_\nu$，使对每个素数 $q\le K$ 都有
$t_\nu=k_{q,\nu}\log q+o(1)$，$k_{q,\nu}$ 为整数。确实，把向量 $(n/\log q\bmod 1)_{q\le K}$ 放在单位立方体，取一条收敛子列，再取子列中第 $2\nu$ 项与第 $\nu$ 项的原下标之差为 $t_\nu$。
取素数 $N\sim\exp((t_\nu-\eta)/(3/5))$，于是 $\log(X/Y)=t_\nu-\eta+o(1)$。取 $W_{\max}$ 对应的层 $D_{q^a}$。若 $q\le K$，则
\[
 q^a\le (1+o(1))X/Y<q^{k_{q,\nu}},\qquad
 W_{\max}\ge(qe^{-\eta}-o(1))Y .
\]
故该层大小至少为 $((q-1)e^{-\eta}-o(1))Y$。若 $q>K$，该层大小至少为 $(1-1/K-o(1))Y$。这使上极限至少为 $\min(e^{-\eta},1-1/K)$。让 $\eta$ 趋零、$K$ 趋于无穷，再用 \eqref{eq:twolayers} 即证。
\end{proof}

例如 $N=1031$，$Y=16.04\ldots$，取 $D_{64}=\{64,192,320,448,576,704,832,960\}$ 和 $D_{347}=\{347,694\}$。
前一层保留奇数倍，后一层补倍率 2，故 $R_0(1031,2/5)\le9$。此处只算一个可行上界，不用定理 H 判断该有限模数的实际临界值。

\Needspace{6\baselineskip}
\subsection{有限实例}
取 $N=7,\ c=2/5,\ d=3$。只测试 2。在 $\{1,2,4\}$ 取 1，在 $\{3,5,6\}$ 取 $\exp(2\pi i/3)$，则 $f(6)=f(2)f(3)$，可作普通乘性延拓。两组各自被乘 2 保持，故 $Q_2(1)=0$。但 $3^2\equiv2\pmod7$ 且 $f(3)^2\ne f(2)$，所以不是特征。任意大的 $M$ 都可使公式失败，此时 $M_{\rm cut}=+\infty$。

\paragraph{有限而非整数的临界代价}
取 $N=11,\ c=2/5,\ d=3$，只测试 $p=2$。乘 2 在单位群上为长 10 的单圈，任一非空真子集都至少有一个位置移出。取 $D_4\cup D_8=\{4,8\}$ 有一次重合，故 \eqref{eq:integercut} 的值是 1。
令 $\omega=\exp(2\pi i/3)$，按 $n=1,\ldots,10$ 顺序设
\[
 f(n)=\omega^{e_n},\qquad (e_n)=(0,2,2,1,0,1,0,0,1,2).
\]
仅须检查 $6=2\cdot3,\ 10=2\cdot5$ 的非平凡互素分解，故可作普通乘性延拓。
十个比值 $f(2n\bmod 11)\ol{f(n)}$ 中九个是 $\omega^2$，一个是 1。相关和模方为 73，最小归一代价为 $r=(10-\sqrt{73})/3\in(0,1)$。该表不是特征，故 $t=r$ 时公式已失败。

反之，十个比值若相同，由 2 生成全群及 $f(1)=1$ 可知 $f$ 的限制是特征。若不全相同，至少有九对不同的比值（无序计），其和的模方至多 $10^2-3\cdot9=73$。故 $t<r$ 时只能有特征，实际临界值为 $11/(6r)$，大于 $11/6$。这说明定理 H 的充分大条件不可直接删除。

\paragraph{模 67 的二元实例}
取 $N=67,c=2/5,d=2$，则被测素数为 $2,3,5$。
取 $S=D_{16}\cup D_{23}=\{16,23,46,48\}$。普通乘性允许 $f(16)=-1$ 而 $f(2)=f(32)=1$。
在这两层取 $-1$，其余取 1。对三个倍率，层内或跨层重合的有序对依次为
\[
 23\xrightarrow{\times2}46,\qquad
 16\xrightarrow{\times3}48,\qquad
 23\xrightarrow{\times5}48.
\]
故 $h=4$，$NQ_p(1)=8(4-1)=24$，主特征最佳。
在 $M=67/24$ 时这张表可行，公式只给 3。仅用单个精确赋值层时，满足全部重合的最小代价为 4，可枚举 $8<Q\le66$ 的所有素数幂直接查得。

这里另用有限计算验证 $M>67/24$ 时的上界，不把渐近定理 H 直接代入小模数。
对任一实符号表，记 $k_p$ 为 $f(px\bmod67)\ne f(x)$ 的单位个数。
最优复相位下 $67\min_zQ_p(z)=4\min(k_p,66-k_p)$。
乘 2 形成长 66 的单圈，$k_2$ 为偶数。
若 $t<3$，必要时乘上在 2 处取 $-1$ 的二次特征，可使 $k_2\in\{0,2,4\}$，并保持各最优检验值和最佳错数。
从 $f(1)=1$ 出发，枚举圈上翻转边集，再核对所有 $ab\le66,(a,b)=1$ 的乘积关系。
共 $\binom{66}0+\binom{66}2+\binom{66}4=722866$ 个候选，345 个满足乘性。
以 $r=\max_p\min(k_p,66-k_p)/2$ 分组，$r=0,1,2$ 分别有 $1,10,51$ 张表。
每组对主特征和二次特征的较小错数至多为 $r$，故对全部特征的最小值也至多为 $r$。
下界由引理 \ref{lem:attain} 给出。综合得该有限实例的 $M_{\rm cut}=67/24$。这段计算只检验实例，不参与任何渐近结果的证明。

\paragraph{仍未解决的问题}
上述归约用于素数模数。一般合数的非单位层在精确优化相位时不能随意舍去。
在素数模数上，\eqref{eq:g1}、\eqref{eq:g2} 夹住临界值的下侧，\eqref{eq:graphthreshold}、\eqref{eq:loggain} 给出上侧。
忽略对数因子，临界值的幂指数仍介于 $\max(1-c,1/2)$ 与 $1-\beta(c)$ 之间。取 $c=2/5$ 时，\eqref{eq:strongc} 提升了常数，\eqref{eq:dichotomy} 在层数受限时缩小了指数区间。命题 \ref{prop:osc} 给出两层上界及限制层数后的精确上下极限。无条件下 $R_0$ 的增长阶及幂指数极限是否存在仍待确定。

\Needspace{6\baselineskip}
\section{有限值集与阶数变化}\label{sec:uniform}
定理 C 中 $g_d$ 记录相邻单位根的距离平方。以下分别说明固定有限值集与可变阶数下的两种应用。

\paragraph{适用于任意固定的有限值集}
在 \eqref{eq:pool} 下，若 $f$ 的取值属于固定有限集 $\Sigma\subset S^1$，则对充分小的 $\varepsilon$ 有
$h_\chi/u+B(f\ol\chi)\ll_{\Sigma,c,\beta,B_0}\varepsilon$，且 $\operatorname{ord}(\chi)\le2|\Sigma|$。
确实，写 $K=|\Sigma|$，$m=\operatorname{ord}(\chi)$。当误差足够小时，定理 A 保证
超过 $3/4$ 的 $\omega\chi(n)$ 距 $\Sigma$ 小于 $1/(10K)$。
每个圆盘在单位圆上截出的弧长除以周长至多 $1/(20K)$，
由 $2\sin(\pi x)\ge4x$ 对 $0\le x\le1/2$ 即得。
$\omega\chi$ 在一个旋转的正 $m$ 边形上均匀分布，故该比例至多
$K/m+1/20$，于是 $m\le2K$。
此时 $f\ol\chi$ 的值属于固定有限集 $\bigcup_{j\le2K}\Sigma\mu_j$，
用此集合的最小正间距代替 $\sqrt{g_d}$，由 \eqref{eq:mode} 的同一计算和命题 \ref{prop:atom} 即得。单点值集直接成立。

\paragraph{精确极值的统一性}
在补充定理 F 下，置 $D(k)=L(k)^{k/(k+1)}$，$t=N/(A_dM)$。
若 $t\le D(k)/(1+\lambda)$，则 $1/(Mg_d)=2t/N=o(1)$，
故 \eqref{eq:uniform} 给 $h_\chi\ll_c t=o(L(k))$。
附录~\ref{sec:graph} 的其余证明只用 \eqref{eq:overlap}、无短环计数以及 $t=o(N/\log N)$，
全部不再依赖 $d$。因此 F 对变化的 $d$ 同时成立，生效起点只依赖 $c,k,\lambda$。
若另限 $M\le N$，须注意当 $A_dD(k)<1+\lambda$ 时该充分区间为空。

\Needspace{6\baselineskip}
\section{极值表的结构、计数与集中}\label{sec:count}
本节设 $N$ 为充分大的素数，参数在补充定理 F 的范围内，$k,c,\lambda$ 固定。
写 $P=\pi(N^c)$，$t=N/(A_dM)$，$T=\floor t$，$\zeta=\exp(2\pi i/d)$，
$r_d=\#\{\zeta,\ol\zeta\}$（$d=2$ 时为 1，否则为 2）。
只计 $[1,X]$ 上不同的函数表，不计其延拓方法或比较相位的选法。
令 $\mathcal E$ 表示可通过逐项检验且到最近特征的分歧数恰为 $T$ 的表数。
附录~\ref{sec:uniform} 允许 $d$ 改变。重要的是 $T\le D(k)=O(N^{1/2-\delta})$，
其中 $\delta=\delta(c,k)>0$，因为 $\min(ck,1)/(k+1)<1/2$。

\Needspace{6\baselineskip}
\subsection{从错点到素数幂分解}
对 $q=p^a\le X$ 定义
\[
 C(q)=\{n\le X:p^a\parallel n\},\qquad
 w(q)=|C(q)|=\floor{X/q}-\floor{X/(pq)} .
\]
每个 $C(q)$ 只要求 $p$ 在 $n$ 中的赋值恰为 $a$。
令 $\mathcal Q$ 为所有 $\sqrt X<q\le X$ 的素数幂，令
$\mathcal Q_1=\{q\in\mathcal Q:w(q)=1\}$，$R=|\mathcal Q_1|$。
这些集合 $C(q)$ 在 $q\in\mathcal Q$ 时两两不交。

\Needspace{4\baselineskip}
\begin{prop}[极值表的结构]\label{prop:structure}
每张极值表都有唯一最近特征 $\chi$，且 $\chi^d=\bbone_N$。
该表唯一确定 $\mathcal B'\subseteq\mathcal Q$，满足
$\sum_{q\in\mathcal B'}w(q)=T$。在每个所选 $C(q)$ 上，
$f/\chi$ 恒等于 $\zeta$ 或 $\ol\zeta$，在其余位置恒为 1。
反之，若每个所选集合均赋同一个非平凡最近根，则得到极值表。
当 $2\le d\le4$ 时，各个集合的根可独立选择。
\end{prop}

\begin{proof}
附录~\ref{sec:uniform} 和 F 选出的 $\chi$ 的分歧数至多 $T$，故恰为 $T$。
不同特征的商取 1 的位置至多为 $X/2$，而 $2T<X/2$，故唯一。
当 $T=0$ 直接成立。这里还有一个不依赖相位校正的有限计数。
取 $v=f\ol\chi$，设 $v$ 有 $h\le T$ 个分歧点。若 $v(q)\ne1$，其中 $q=p^a$，
则每个 $m\le X/q$ 且 $p\nmid m$ 给出一对 $(m,qm)$，这两处至少有一处错误。
由于左端均与 $p$ 互素，右端均为 $p$ 的倍数，这 $w(q)$ 对两两不交。
故 $w(q)\le h$。又 $w(q)\ge\floor{X/q}/2$，所以
$q>X/(2h+1)>\sqrt X$。这一步对任意满足 $2h+1<\sqrt X$ 的表成立。
每个整数在标准素数幂分解中至多有一个这样的整块，
故 $v$ 恰由各错幂的 $C(q)$ 及其取值确定。

按 F 的无短环证明，存在一枚被测素数使 $I_p=0$。
对该倍率，\eqref{eq:overlap} 的相关和计算给 $2W\le N/M$，
这里 $W\le4h\le4T<X$，故相关和为非负实数。对任意通过逐项检验且与所选
$d$ 阶根值特征相差 $h\le T$ 处的表，同一无短环论证均可用于其错集，因而
\begin{equation}\label{eq:slack}
 \sum_{v(x)\ne1}\left(\frac{|v(x)-1|^2}{g_d}-1\right)\le t-h .
\end{equation}
当 $d\ge4$ 时，非平凡且不是最近根的距离平方除以 $g_d$ 至少为
$4\cos^2(\pi/d)\ge2$。故这些位置至多有 $T-h$ 个。$d=2,3$ 没有这种位置。
取 $h=T$ 即得所述必要条件。

反向给定 $\chi$ 和所选整块，只需在相应的素数幂上指定 $v$，其余置 1，
再普通乘性延拓（延拓 $\chi$ 时在 $N$ 处可另赋 1）。取 $z_p=\ol{\chi(p)}$。
按式 \eqref{eq:perm} 有 $NQ_p(z_p)=\sum_{x\in U}|v(px)-v(x)|^2$。
对每个 $p$，跨越错集边界的贡献为 $2g_d(T-I_p)$。
同色内边贡献为零，异色内边每条的贡献为 $4g_d\cos^2(\pi/d)$。
若全同色或 $d\le4$，内边总贡献不超过 $2g_d I_p$，从而通过检验。
最近特征仍唯一，其他特征至少错 $X/2-T>T$ 处。
\end{proof}

这里的“唯一”是指由给定表决定的异常素数幂集合，单独的重量和通常不决定该集合。
$ d\ge5$ 时仍可精确判别每种着色。取 $C_p=\sum_{x\in U}v(px)\ol{v(x)}$，
则可行当且仅当每个 $p$ 满足 $2X-2|C_p|\le N/M$。
因此不会把某个预设比较相位的失败误当成所有相位都失败。

\Needspace{6\baselineskip}
\subsection{精确枚举与渐近枚举}
\Needspace{4\baselineskip}
\begin{prop}[极值表数]\label{prop:enumeration}
设 $m_d=(d,N-1)$，用 $[z^T]$ 表示形式幂级数的系数。
若 $d\in\{2,3,4\}$，则精确地有
\begin{equation}\label{eq:count-exact}
 \mathcal E=m_d[z^T]\prod_{q\in\mathcal Q}(1+r_d z^{w(q)}).
\end{equation}
对任意 $d\ge2$，若 $d\le4$ 或 $T^2P=o(R)$，则
\begin{equation}\label{eq:count-asymp}
 \mathcal E=(1+o(1))\,m_d\,r_d^T\binom RT,\qquad
 R\sim N/(2\log N).
\end{equation}
这些范围内，渐近比例为 1 的极值表在 $[1,X]$ 上都可以完全乘性延拓，
并且所有分歧点都是大于 $N/2$ 的素数。
对所有 $d$，包括 $T^2P$ 较大的情形，总有
\[
 m_d\binom RT\le\mathcal E\le
 (1+o(1))m_d r_d^T\binom RT .
\]
\end{prop}

\begin{proof}
素数模单位群循环，阶整除 $d$ 的特征恰有 $m_d$ 枚。由命题 \ref{prop:structure}，
在 $d\le4$ 时，选择每一整块的贡献为 $r_d z^{w(q)}$，不选为 1。
不同选择对应不同表，故得 \eqref{eq:count-exact}。
对其余阶数，上式右边仍为上界，全同色且只用重量 1 的整块给下界。

重量 1 的素数恰为 $(X/2,X]$ 中的素数。其他素数幂至多
$O(\sqrt X)$ 个，因为平方至多 $\sqrt X$ 个，更高次幂至多 $O(X^{1/3}\log X)$ 个。
故 $R\sim N/(2\log N)$，且 $|\mathcal Q|\ll R$。
含 $j\ge1$ 个重量至少为 2 的整块时，其总重 $l\ge2j$。
每固定这 $j$ 个整块，能补入的重量 1 的整块有 $T-l$ 个，
而着色数至多 $r_d^T$。由
\[
 \binom R{T-l}\bigg/\binom RT\le \left(\frac{T}{R-T+1}\right)^l
\]
知所有这类选择占 $r_d^T\binom RT$ 的比例至多
\[
 \sum_{j\ge1}\frac{|\mathcal Q|^j}{j!}
       \left(\frac{T}{R-T+1}\right)^{2j}
 \le \exp(O(T^2/R))-1=o(1).
\]
这里 $T=O(N^{1/2-\delta})$。若 $T=0$，结论直接成立。

对其余阶数，在 $R$ 个单点中均匀选取 $T$ 个，至多有 $PR$ 个有向点对
满足 $y=px\bmod N$，其中 $p$ 被测，且 $x\ne y$。
有内部边的概率至多 $PT(T-1)/(R-1)=o(1)$。
没有内部边时，所有着色都通过，得到 \eqref{eq:count-asymp}。
另外，含某个非一次素数幂单点的比例至多 $O(T\sqrt X/R)=o(1)$。
只剩大素数时，每个改变的素数都只有自身一个倍数，完全乘性延拓可行。
\end{proof}

\paragraph{一个落在新门槛内的例子}
若 $c=2/5$ 且取 $k=2$，则 $T\ll N^{4/15}/(\log N)^{2/3}$。
因此 $T^2P/R\ll N^{-1/15}/(\log N)^{4/3}=o(1)$，
在 F 的这一整段中，对任意允许的 $d$ 均有 \eqref{eq:count-asymp}。
不能把组合数内的 $R$ 随意替换成其一阶渐近值，因为 $T$ 可能随 $N$ 增大。

\Needspace{6\baselineskip}
\subsection{全部通过检验的表集中在最外层}
令 $\mathcal A_h$ 为通过逐项检验且离最近特征恰有 $h$ 处分歧的函数表数，
计数时仍只要求存在可行的比较相位。令 $\mathcal A=\sum_{h=0}^{T}\mathcal A_h$。
记 $[z^{\le T}]$ 表示把 $z$ 的 $0$ 到 $T$ 次项的系数相加。

\Needspace{4\baselineskip}
\begin{prop}[距离分布与极值集中]\label{prop:alltables}
当 $d=2,3,4$ 时，整个距离分布恰为
\begin{equation}\label{eq:allgf}
 \sum_{h=0}^T\mathcal A_h y^h =
 m_d [z^{\le T}]\prod_{q\in\mathcal Q}
 \left(1+r_d(yz)^{w(q)}+\bbone_{d=4}(yz^2)^{w(q)}\right).
\end{equation}
对任意允许的 $d$，只要 $d\le4$ 或 $T^2P=o(R)$，便有
\[
 \mathcal A\sim\mathcal E\sim m_d r_d^T\binom RT,\qquad
 1-\frac{\mathcal E}{\mathcal A}\ll\frac{T^2}R .
\]
因此在全部通过检验的不同函数表上取均匀分布，达到极值的概率趋于 1。
在同一分布下，达到极值且全部错点都是大于 $N/2$ 的素数的概率也趋于 1。
在 $T\ge1$ 的子列上两者收敛速度不同，以上 $O(T^2/R)$ 仅针对前者。每张表只计一次，
不按其允许的比较相位集合大小加权。
\end{prop}

\begin{proof}
对每张可行表，定理 F 的证明结合附录~\ref{sec:uniform} 给出一枚 $\chi^d=\bbone_N$，其分歧数 $h\le T$。
由命题 \ref{prop:structure} 证明中的不交对论证和 \eqref{eq:slack}，
所有异常都来自 $\mathcal Q$，且 $W/g_d\le t$。
当 $d\le4$ 时，数 $v(x)-1$ 全在以负实轴为中线、开角不超过 $\pi/2$ 的扇形内。
任意两个这样的数的实内积非负。故取 $z_p=\ol{\chi(p)}$ 即有
\[
 NQ_p(z_p)=2W-2\Re\sum_{x\in U}(v(px)-1)\ol{(v(x)-1)}\le2W.
\]
于是能量限制亦充分。$d=4$ 时 $-1$ 的单位能量为 2，其余非平凡最近根均为 1。
所需能量为整数，故限制为至多 $T$。唯一最近特征和独立的素数幂取值给出 \eqref{eq:allgf}。

下面令 $d$ 任意。$T=0$ 时只有特征表，设 $T\ge1$。
对取值 $\zeta^{\pm j}$ 的异常整块取 $1\le j\le d/2$。其每点能量满足
\[
 \frac{\sin^2(\pi j/d)}{\sin^2(\pi/d)}\ge j.
\]
$j=1$ 为等式，$j=2$ 用 $4\cos^2(\pi/d)\ge2$，$j\ge3$ 用 $4j^2/\pi^2\ge j$。
设共有 $m=T-l$ 个异常整块，内有 $b$ 个重量至少为 2。则
$\sum j\le T-b$，因而 $0\le b\le l$。对每份固定支持，正整数指数的选择数
至多 $\binom{T-b}{m}$，每块又至多有 $r_d$ 种方向。取 $K=|\mathcal Q|$，
对每个给定特征，固定 $l,b$ 的表数至多为
\[
 \binom{K-R}{b}\binom R{T-l-b}r_d^{T-l}\binom{T-b}{T-l},
\]
其中不可能的组合记为零。除以 $r_d^T\binom RT$，用 $K\ll R$，所得比例至多
\[
 \frac{(CR)^b}{b!}\left(\frac{T}{R-T+1}\right)^{l+b}
 \frac{T^{l-b}}{(l-b)!}
 \le\frac{(C'T^2/R)^l}{b!(l-b)!}
\]
其中 $C,C'$ 为绝对常数。求和于 $l\ge1$ 及 $0\le b\le l$，
总比例至多 $\exp(2C'T^2/R)-1=O(T^2/R)$。
$l=0$ 强迫所有整块都是重量 1 的最近根，故恰有 $T$ 个错点。
上节在所述范围已给出这些表中可行者的渐近数目，结论随之成立。
\end{proof}

\Needspace{6\baselineskip}
\subsection{一直到首次失效之前}
\Needspace{4\baselineskip}
\begin{prop}\label{prop:wholecut}
固定 $0<c<1/2$，$N$ 为充分大的素数。附录~\ref{sec:cut} 的整数 $R_0(N,c)$
对所有阶数 $d\ge2$ 同时给出
\[
 M_{\rm cut}=\frac{N}{A_dR_0(N,c)}.
\]
在整个 $0<t<R_0$ 内，本节的结构、计数和集中结论连同各自的阶数或稀疏条件全部成立。
特别是 $0<c<1/3$ 时，即使 $d$ 随 $N$ 变化，也无须另检验 $T^2P=o(R)$。
\end{prop}
\begin{proof}
由附录~\ref{sec:cut} 的不含阶数的整层构造，$1\le R_0\le(1+o(1))N^c$。
其正性仅需对 $d=2$ 证明一次。实现最小值的整层并对每个 $d$ 都可统一赋值 $\zeta$，
因而 $t=R_0$ 时均有严格超出预测值的例子。
若 $0<t<R_0$，则 $1/(Mg_d)=2t/N=o(1)$，定理 C 给
$h_\chi\ll_c t=O_c(N^c)=o(\sqrt X)$。用命题 \ref{prop:structure} 证明中的不交对
得到错集是附录~\ref{sec:cut} 所用的整层并。
若错集非空且每个 $I_p>0$，则 \eqref{eq:overlap} 给
$R_0\le h_\chi-\min I_p\le t$，矛盾。
因此总有无重合倍率，能量余量式 \eqref{eq:slack} 及 $h_\chi\le T$ 均成立。
大素数单点的取等构造仍可用。这证明了临界值的断言，且不需要 $N$ 的起点依赖 $d$。
本节其余论证只需要以上条件及 $T=O_c(N^c)$ 所给的固定幂次余量。
最后 $T^2P/R\ll_c N^{3c-1}$，故 $c<1/3$ 时成立。
\end{proof}

\Needspace{5\baselineskip}
\begin{example}[一个可以逐项复算的计数]
取 $N=31$，$d=2$，全测 $p<31$，$M=31/16$，所以 $t=2$。
只考察离某枚特征至多两处的表。距离小于 $X/4$ 保证该特征唯一，
且它必为实特征，否则其平方的核至多有 $X/2$ 个元素。
这里 $2T+1=5<\sqrt{30}$，由不交对论证只须考虑大于 $\sqrt{30}$ 的素数幂。
重量 1 的整块来自 $16,17,19,23,25,27,29$，重量 2 的来自 $8,9,11,13$。
错 0、1、2 处的表数分别为
\[
 2,\qquad 2\cdot7=14,\qquad
 2\left(\binom72+4\right)=50 .
\]
取对应实特征的比较相位，这些表都能通过。另以有限枚举检查全部
$2^{16}=65536$ 张普通乘性符号表，未发现其他通过者。
这项有限计算不参与渐近结论的证明。
\end{example}

\Needspace{6\baselineskip}
\subsection{两个趋于一的概率及其不同速度}\label{sec:rates}
沿用命题 \ref{prop:alltables} 的条件，或命题 \ref{prop:wholecut} 的替代精度范围，
仍要求 $d\le4$ 或 $T^2P=o(R)$。在不同的可行表上取均匀分布。
这里的概率是先固定 $N,d,c,t$，再在该参数的所有可行表上均匀抽样。
以下只在 $T\ge1$ 的子列上比较首项。$T=0$ 时两项失败概率都恒为零。
写 $\theta=t-T$，定义
\[
 \lambda_*=\begin{cases}
 1/2,&d=4,\\
 1,&d=5,\quad\theta\ge(\sqrt5-1)/2,\\
 0,&\text{其余情形}.
 \end{cases}
\]

\Needspace{4\baselineskip}
\begin{prop}[两种失败概率的首项]\label{prop:rate}
令 $H$ 为所抽表的最小分歧数，$G$ 为事件“$H=T$ 且全部分歧点都是大于 $N/2$ 的素数”。则
\begin{align}
 \PP(H<T)&\sim \frac{T}{r_d(R-T+1)}
                \bigl(1+\lambda_*(T-1)\bigr),\label{eq:rateh}\\
 \PP(G^{\mathrm c})&\sim (4-2\sqrt2)\frac{T}{\sqrt X}.\label{eq:ratepr}
\end{align}
在 $H<T$ 的条件下，$H=T-1$ 的概率趋于 1。
进一步，令 $\Delta_N=\PP(H<T)$，并记
\[
 D_N=\frac{T(1+\lambda_*(T-1))}{r_d(R-T+1)},\quad
 a_N=\frac{T^2}{R},\qquad b_N=\bbone_{d>4}\frac{PT^2}{R}.
\]
则 $\Delta_N/D_N=1+O(a_N+b_N)$。误差常数可在同一允许范围内对 $\theta$ 一致选取。
\end{prop}

\begin{proof}
令 $B_*=m_d r_d^T\binom RT$。由命题 \ref{prop:alltables}，$\mathcal A\sim B_*$。
以下仅数 $H<T$ 的表。若共有 $m=T-l$ 个异常整块，其中 $b$ 个重量至少为 2，
则 $m+b\le H\le T-1$，故 $0\le b\le l-1$。仍以每块的较小转角指数 $j$ 计费。

先取 $l=1$。这时 $b=0$，恰有 $T-1$ 个单点。若均用最近根，
每个点的归一能量为 1。若有一个点改用次近根，额外能量为
$4\cos^2(\pi/d)-1$，仅当 $d\ge4$ 才有此选择。
总的额外预算为 $1+\theta<2$，所以至多一次这样的改变。$d=4$ 时额外能量为 1，
可用的次近根只有一个。$d=5$ 时额外能量为 $(1+\sqrt5)/2$，
恰在题设分界处起可用，两种方向都允许。$d\ge6$ 时额外能量至少为 2。
故每个给定支持至多有 $r_d^{T-1}(1+\lambda_*(T-1))$ 种着色。
当 $d\le4$ 时全部可行。否则，均匀选取的支持以 $1-o(1)$ 的概率没有任何内部倍率边，
因为坏概率至多 $PT(T-1)/(R-1)$。在无边支持上取 $z_p=\ol{\chi(p)}$，
每个倍率均精确支付 $2W$，包括预算等号。因此 $l=1$ 的总数与
\[
 m_d\binom R{T-1} r_d^{T-1}(1+\lambda_*(T-1))
\]
渐近相等。$T=1$ 时按空支持计数。

再看 $l\ge2$。当 $\lambda_*>0$ 且 $T\ge2$，按命题 \ref{prop:alltables} 的
逐项上界，除以 $B_*$ 后其总和为 $O((T^2/R)^2)$，小于首项的量级。
若 $\lambda_*=0$，则有更强的 $\sum j\le T-b-1$。
全是最近根时由 $m+b\le T-1$ 得到。否则 $d=5$ 时某个 $j=2$
比指数本身多耗 $(\sqrt5-1)/2>\theta$。
$d\ge6$ 时，对 $j\ge2$ 的每点能量至少为 $j+1$，
其中 $j=2,3$ 直接用 $\cos(\pi/d)\ge\cos(\pi/6)$ 及
$\sin(3x)/\sin x=3-4\sin^2x$，$j\ge4$ 用 $4j^2/\pi^2\ge j+1$。
故式 \eqref{eq:allgf} 后计数论证中的指数选择数可由 $\binom{T-b-1}{T-l}$ 控制。
与原组合数之比为 $(l-b)/(T-b)$。为避免在 $b$ 接近 $T$ 时失去一致性，
直接以 $T^{l-b-1}/(l-b-1)!$ 估算，除以 $B_*$ 后总和至多
\[
 \frac1T\sum_{l\ge2}\sum_{0\le b<l}
 \frac{(C T^2/R)^l}{b!(l-b-1)!}
 =O(T^3/R^2)=o(T/R).
\]
为明确误差，所有 $l\ge1$ 的表至多有 $O(B_*a_N)$ 张，而 $l=0$ 层中
至少 $(1-O(b_N))B_*$ 张可行，故 $\mathcal A/B_*=1+O(a_N+b_N)$。
上面 $l=1$ 的计数对 $B_*D_N$ 的相对误差至多 $O(b_N)$。
若 $l\ge2$，则当 $\lambda_*>0$ 时 $D_N\gg a_N$，总余项除以 $B_*D_N$ 后
为 $O(a_N)$。当 $\lambda_*=0$ 时，用 $D_N\gg T/R$ 和改进的和式得到相同结论。
这些上界都不依赖 $\theta$ 与分界的距离。相除即证 \eqref{eq:rateh} 和条件概率的结论。
特别地，命题 \ref{prop:alltables} 的上界 $O(T^2/R)$
在 $d=4,\ T\to\infty$ 时一般不能改为 $O(T/R)$。

最后，令 $B$ 为重量 1 且不是素数的整块数。
对充分大的 $X$，平方 $p^2$ 为单点当且仅当 $p^2>X/2$（限于 $\mathcal Q$ 内）。
更高次幂至多 $O(X^{1/3}\log X)$ 个。由素数定理，
\[
 B\sim(2-\sqrt2)\frac{\sqrt X}{\log X},\qquad
 \frac{TB}{R}\sim(4-2\sqrt2)\frac{T}{\sqrt X}=o(1).
\]
在均匀的 $T$ 元单点支持中，命中这些特殊点的次数期望是 $TB/R$，
二阶阶乘矩是 $T(T-1)B(B-1)/(R(R-1))$，故命中概率与 $TB/R$ 渐近相等。
对 $d>4$ 还需证明可行性在这一稀有事件上仍不损失首项。
固定其中一个被选中的特殊点。与它相接的有向边至多 $2P$ 条，
其余边至多 $PR$ 条，故条件下包含内部边的概率
$\ll PT/R+PT^2/R=o(1)$，对所定点一致。对 $B$ 个点加总，
同时命中特殊点和内部边的比例为 $o(TB/R)$。
$d\le4$ 时本来就不限制最近根的着色。
因此在 $l=0$ 的表中，命中特殊点且可行的数量与 $B_*TB/R$ 渐近相等。
$l\ge1$ 的总数为 $O(B_*T^2/R)=o(B_*TB/R)$，
因为 $T=O(N^{1/2-\delta})$ 且 $B\asymp\sqrt X/\log X$。
除以 $\mathcal A$ 得 \eqref{eq:ratepr}。
\end{proof}

\begin{proof}[定理 E$'$ 的证明]
定理 F 及附录~\ref{sec:uniform} 给出精确极值。因 $T=o(X)$，每张可行表均有 $h_\chi\le T<X/4$ 的特征。
任意两枚不同特征至少相差 $X/2$ 处，故最近特征唯一。命题 \ref{prop:structure}、\ref{prop:enumeration}
和 \ref{prop:alltables} 给出计数和集中。命题 \ref{prop:rate} 给出两项首项，其中 $X=N-1$。
\end{proof}

\paragraph{五次根分界的含义}
取 $d=5$，$\alpha=(\sqrt5-1)/2$。保持整数 $T\ge2$，让 $t=T+\theta$
从小值一侧趋于 $T+\alpha$。要求分界点及其左邻域都在上述允许范围内。
记 $\Delta_-$ 为 $\Delta_N$ 的左极限，$\Delta_+$ 为该点值。
这是对两个不同可行表集合各自重新归一后的概率。有限表数保证左极限存在，
检验中的非严格不等式把等号归给右侧。由一致余项，
\[
 \frac{\Delta_+}{\Delta_-}=T(1+O(a_N+b_N)),\qquad
 \Delta_+-\Delta_-\sim\frac{T(T-1)}{2(R-T+1)} .
\]
故充分大时跳幅为正，但绝对跳幅趋于零。相反，第二项失败概率在两侧之比趋于 1。
当 $T=1$ 时，唯一的非极值表类型是特征本身，极值表只能改成最近根，
所以在同一允许区间内没有这次跳变。这里使用实参数 $M$，
只观察整数 $M$ 时未必能命中分界。

\Needspace{5\baselineskip}
\begin{example}[小模数的完整分布与局限]
取 $N=13$，$d=5$，全测 $p<13$。考察 $t=2+\alpha$ 的左极限和等号。
每个倍率令 $C_p=\sum_{x\in U}f(px)\ol{f(x)}$。
可行等价于每个 $4|C_p|^2\ge(19-\sqrt5)^2=366-38\sqrt5$，
左极限则将全部不等号改为严格大于。取 $n_i$ 为倍率比值为 $\zeta^i$ 的位置数，
$c_j=\sum_{i\bmod 5}n_i n_{i+j}$，则
\[
 4|C_p|^2=4c_0-2(c_1+c_2)+2(c_1-c_2)\sqrt5.
\]
故只需整数运算即可判定。穷举全部 $5^8$ 张普通乘性表，按最小分歧数分组得到
\[
\begin{array}{c|rrrr|r}
 &H=0&H=1&H=2&H>2&\text{合计}\\ \hline
 \text{左极限}&1&8&28&498&535\\
 \text{等号}&1&16&28&498&543
\end{array}
\]
例如以 $\zeta$ 为底，$1,\ldots,12$ 的指数依次为
$(0,3,1,1,1,4,2,3,3,4,1,2)$ 时满足普通乘性，
且最小的 $4|C_p|^2$ 为 $166+62\sqrt5>366-38\sqrt5$。
非平凡五次根不是十二次根，故它与最近特征相差 11 处。
此例能检验单错层的分界，却也直接反驳省略充分大前提的 $H\le T$。
不能只取前三列作为这里的全部样本。
\end{example}

\Needspace{5\baselineskip}
\begin{example}[不能混用两种概率]
取素数模、$d=2$、$M=N/8$，则 $T=1$。对充分大的 $N$，
主峰特征的每一种选择恰有一张零错表与 $R$ 张单错表。因此
\[
 \PP(H<T)=\frac1{1+R},\qquad
 \PP(G^{\mathrm c})=\frac{1+B}{1+R}.
\]
第二项除以第一项为 $1+B\to\infty$。这不反驳两个成功概率趋于 1，
但排除了将 $O(T^2/R)$ 一并用在第二种失败概率上的解读。
\end{example}

\Needspace{5\baselineskip}
\begin{example}[高阶着色不能自由互换]
取 $N=101,d=6,c=2/5$，令 $t=2$。只在 $89,97$ 处赋非平凡值，
其他位置取 1。两个位置都是单点大素数层。
同取 $\zeta$ 时所有检验都通过。若分别取 $\zeta,\ol\zeta$，
则在倍率 3 上 $97\mapsto89$。此时 $W=2$，唯一内边给出的交叉项为
$(\zeta-1)^2=-\zeta$，故即使允许优化相位仍有
\[
 101\min_z Q_3(z)=200-2|98-\zeta|=200-2\sqrt{9507}>4=A_dt.
\]
该表不通过。这解释了高阶计数中为什么需要另行控制内部边。
\end{example}

\clearpage
\phantomsection
\addcontentsline{toc}{section}{研究方法与复算说明}
\section*{研究方法与复算说明}
\paragraph{计算材料}
随文程序复算若干有限例子，包括模 $67$ 的二元临界值、小模数的层覆盖和模 $13$ 的五次根分布。
所用输入、计数口径和输出见补充材料。有限计算仅用于相应实例。渐近结论的证明不依赖抽样或计算外推。
\paragraph{生成式人工智能的使用}
本研究在命题探索、证明构造、反例搜索、程序编写、文献检索、内部复核和文字修订中广泛使用了 OpenAI ChatGPT 和 Codex。
大部分初稿及证明文字由这些工具生成。本文为预印本，尚未经独立同行评审或全篇形式化验证。
\medskip
\noindent\textbf{Methodology.}
OpenAI ChatGPT and Codex were used extensively to develop statements and proofs, search for counterexamples and references, write verification code, and draft, check and revise the manuscript. Most of the original text, including proofs, was AI-generated. The finite checks concern specific examples. This preprint has not undergone independent peer review or full formal verification.
\medskip

\phantomsection

\clearpage

\end{document}